\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\RequirePackage{amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\usepackage{xstring}
\usepackage{needspace}
\newcommand{\rev}{b5cbc3c0e73993255439ec056340ebfb9579d3b13ea1fdcf9a8f969eebc92ac1}
\newcommand{\revB}{e2a4a4df1c982e626f9e6fb4eab022cff705eeebaf223891bc205cd679c8243b}

\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Zq}[1]{\mathbb Z/#1}
\newcommand{\nset}[1]{[#1]}
\newcommand{\tm}{\mathbin{\dot{-}}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\card}[1]{\lvert #1\rvert}

\newcommand{\iv}[1]{[#1]}
\newcommand{\pset}[1]{\mathcal P(#1)}
\newcommand{\Tab}[1]{\R^{\mathcal P(#1)}}
\newcommand{\pre}[2]{#1^{-1}(#2)}
\newcommand{\ds}{\sqcup}
\DeclareMathOperator{\inl}{inl}
\DeclareMathOperator{\inr}{inr}
\newcommand{\bd}{\partial}

\DeclareMathOperator{\cut}{cut}
\newcommand{\gen}[2]{H_{#1,#2}}
\DeclareMathOperator{\glue}{glue}
\DeclareMathOperator{\reshape}{reshape}
\newcommand{\ent}[2]{S_{#1}(#2)}
\DeclareMathOperator{\ghzA}{ghz}
\DeclareMathOperator{\mdsA}{mds}
\newcommand{\MI}[3]{I_{#1}(#2{:}#3)}
\newcommand{\TI}[4]{I_{3,#1}(#2{:}#3{:}#4)}

\newcommand{\Vfive}{V_5}
\newcommand{\Lfive}{L_5}
\newcommand{\sitefive}{\sigma_5}
\newcommand{\plfive}{p_5}
\newcommand{\stfive}{\Psi_5}
\newcommand{\hfive}{h_5}
\newcommand{\wfive}{w_5}
\newcommand{\Hfive}{H_5}
\newcommand{\lfive}{\ell_5}
\newcommand{\rfive}{r_5}
\newcommand{\Vfour}{V_4}
\newcommand{\Lfour}{L_4}
\newcommand{\sitefour}{\sigma_4}
\newcommand{\plfour}{p_4}
\newcommand{\stfour}{\Psi_4}
\newcommand{\hfour}{h_4}
\newcommand{\wfour}{w_4}
\newcommand{\Hfour}{H_4}
\newcommand{\plbdy}{p_{\partial}}
\newcommand{\stbdy}{\Psi_{\partial}}
\newcommand{\ineqL}{\mathcal L}

\DeclareMathOperator{\ind}{ind}
\DeclareMathOperator{\sepr}{sep}
\newcommand{\push}[2]{{#1}_{*}#2}
\DeclareMathOperator{\mincut}{mincut}
\DeclareMathOperator{\starW}{star}
\DeclareMathOperator{\starT}{st}
\DeclareMathOperator{\sds}{sd}
\newcommand{\cs}[2]{\psi_{#1,#2}}
\newcommand{\ci}[2]{M_{#1,#2}}
\newcommand{\cin}[2]{c^{\mathrm{in}}_{#1}(#2)}
\newcommand{\cout}[2]{c^{\mathrm{out}}_{#1}(#2)}
\DeclareMathOperator{\ghzC}{GHZ}
\DeclareMathOperator{\mdsC}{MDS}
\newcommand{\cfive}[1]{Q_{#1}}
\newcommand{\Pfive}{P_5}
\newcommand{\afive}{\alpha_5}
\newcommand{\GP}[4]{G_{#1,#2;#3,#4}}
\newcommand{\Pfour}{P_4}
\newcommand{\afour}{\alpha_4}
\newcommand{\Ptail}{P_{\partial}^{\prime}}
\newcommand{\Pbdy}{P_{\partial}}
\newcommand{\abdy}{\alpha_{\partial}}
\newcommand{\eG}[1]{e_{\mathrm G}(#1)}
\newcommand{\spl}[1]{\operatorname{sp}(#1)}
\newcommand{\efive}[2]{e_{#1}(#2)}
\newcommand{\regs}[2]{\operatorname{reg}_{#1}(#2)}
\newcommand{\lent}[2]{\varepsilon_{#1}(#2)}
\newcommand{\hN}{\bar h_5}
\newcommand{\gfour}{g_4}
\newcommand{\gbdy}{g_{\partial}}
\DeclareMathOperator{\idx}{idx}
\DeclareMathOperator{\ofidx}{site}
\newcommand{\sabove}[1]{\delta_{#1}}
\newcommand{\mrg}[2]{\mu_{#1,#2}}
\newcommand{\mrep}[1]{\rho_{#1}}
\newcommand{\mtab}[2]{m_{#1,#2}}

\DeclareMathOperator{\cutl}{cl}
\newcommand{\Efive}{E_5}
\newcommand{\Efour}{E_4}
\newcommand{\bfive}{b_5}
\newcommand{\bfour}{b_4}
\DeclareMathOperator{\enc}{enc}
\newcommand{\gtab}[1]{\gamma_{#1}}
\newcommand{\gval}[1]{v(#1)}

\newcommand{\F}{\mathbb F}
\newcommand{\usp}[1]{\psi_{#1}}
\newcommand{\Ccode}{\mathcal R}
\newcommand{\ptc}{\mathcal T}
\newcommand{\dc}{d}
\newcommand{\dcs}[1]{\hat d(#1)}
\newcommand{\glc}[1]{\Gamma(#1)}
\newcommand{\vflat}[1]{#1^{\flat}}
\newcommand{\untc}[1]{u(#1)}
\DeclareMathOperator{\rowc}{row}
\DeclareMathOperator{\sidx}{sidx}
\newcommand{\Gb}{G_{\mathrm b}}
\newcommand{\Gl}{G_{\mathrm l}}
\newcommand{\rb}{r_{\mathrm b}}
\newcommand{\rl}{r_{\mathrm l}}
\newcommand{\wout}{\zeta}
\newcommand{\win}{\nu}
\newcommand{\winp}[1]{\nu_{#1}}
\newcommand{\breg}[1]{\beta_{#1}}
\newcommand{\bpl}[1]{\pi_{#1}}
\newcommand{\bcode}[1]{B_{#1}}
\newcommand{\kC}{\kappa_{\mathcal R}}
\newcommand{\pC}{p_{\mathcal R}}
\newcommand{\PC}{P_{\mathcal R}}
\newcommand{\aC}{\alpha_{\mathcal R}}
\newcommand{\oexp}[1]{o(#1)}
\newcommand{\Eexp}[1]{E_{\mathcal R}(#1)}

\title{In the graph model, holographic entropy inequalities satisfied by every bulk grouping can
fail on the boundary}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{In the graph model, inequalities satisfied by every bulk grouping can fail
on the boundary}

\hypersetup{
  pdftitle={In the graph model, holographic entropy inequalities satisfied by every bulk grouping can fail on the boundary},
  pdfauthor={Yifeng Li},
  pdfsubject={In the graph model, a bulk state on finitely many sites, with entropy function h, and a graph with nonnegative edge weights whose vertices are the sites and the boundary labels define a boundary table, which assigns to a set S of labels the minimum over sets W of sites of h(W) plus the weight of the edge cut of the union of W and S. For five parties and a purifier we give a state of 76 qutrits on seven sites, a tensor product of a GHZ state and eighteen copies of the state (1/3) sum over x, y in Z/3 of |x, y, x+y, x+2y>, such that every grouping of the sites into the six labels satisfies every five-party holographic entropy inequality, and a graph with weights 40 and 1/10 whose boundary table violates a known five-party holographic entropy inequality, the two sides being 982/5 and 984/5 for entropies in base 3. Of the eight inequalities in Hern\'andez-Cuenca's table for five parties and their images under the permutations of the labels, only those whose coefficients agree with those of this one once every set containing a fixed label is replaced by its complement fail on the boundary table, and every image of the second and third, the instances -I3(A:B:C) >= 0 and -I3(A:BC:DE) >= 0 of monogamy of mutual information, holds strictly. Ten times this boundary table is the base-3 entropy table of the uniform superposition over a linear code over F\_3 of dimension 323 on 666 three-level registers assigned to the six labels, on which the two sides are 1964 and 1968. Ten is the least positive integer n for which n times the boundary table has integer values, and every state of qutrits whose one-party entropies in base 3 are those of ten times this table has at least 666 qutrits. For four parties and a purifier, a tensor product of qubit GHZ states on five sites satisfies, under every grouping of the sites into the five labels, an inequality L >= 0 that is a nonnegative combination of instances of subadditivity and of monogamy of mutual information, while, for entropies in base 2, L equals -1 on the boundary table of a graph, and four times this table is the entropy table of a product of qubit GHZ states; the grouping of the bulk by letters violates monogamy of mutual information. In the graph model this refutes the first two conjectures of Akers, Hern\'andez-Cuenca and Rath on the transfer of holographic entropy inequalities from bulk to boundary, and their third conjecture in the reading in which its range of numbers of parties is nonempty. The results are formalised in Lean 4 with Mathlib.},
  pdfkeywords={holographic entropy cone, holographic entropy inequalities, generalised entropy, minimal cuts, graph model, quantum extremal surfaces, linear codes, formal verification}
}

\setlist[enumerate]{align=left}

\begin{document}
\maketitle

\begin{abstract}
In the graph model, a bulk state on finitely many sites, with entropy function $h$, and a graph
with nonnegative edge weights whose vertices are the sites and the boundary labels define a
boundary table, which assigns to a set $S$ of labels the minimum over sets $W$ of sites of $h(W)$
plus the weight of the edge cut of $W\cup S$. For five parties and a purifier we give a state of
$76$ qutrits on seven sites, a tensor product of a GHZ state and eighteen copies of the state
$\frac13\sum_{x,y\in\Zq3}\lvert x,y,x+y,x+2y\rangle$, such that every grouping of the sites into
the six labels satisfies every five-party holographic entropy inequality, and a graph with
weights $40$ and $1/10$ whose boundary table violates a known five-party holographic entropy
inequality, the two sides being $982/5$ and $984/5$ for entropies in base $3$. Of the eight
inequalities in Hern\'andez-Cuenca's table for five parties and their images under the
permutations of the labels, only those whose coefficients agree with those of this one once every
set containing a fixed label is replaced by its complement fail on the boundary table, and every image of the second and third, the instances $-I_3(A{:}B{:}C)\ge0$ and
$-I_3(A{:}BC{:}DE)\ge0$ of monogamy of mutual information, holds strictly.
Ten times this boundary table is the base-$3$ entropy table of the uniform superposition over a
linear code over $\F_3$ of dimension $323$ on $666$ three-level registers assigned to the six
labels, on which the two sides are $1964$ and $1968$. Ten is the least positive integer $n$ for
which $n$ times the boundary table has integer values, and every state of qutrits whose one-party
entropies in base $3$ are those of ten times this table has at least $666$ qutrits. For four parties
and a purifier, a tensor product of qubit GHZ states on five sites satisfies, under every
grouping of the sites into the five labels, an inequality $\ineqL\ge0$ that is a nonnegative
combination of instances of subadditivity and of monogamy of mutual information, while, for
entropies in base $2$, $\ineqL$ equals $-1$ on the boundary table of a graph, and four times this
table is the entropy table of a product of qubit GHZ states; the grouping of the bulk by
letters violates monogamy of mutual information. In the graph model this refutes the
first two conjectures of Akers, Hern\'andez-Cuenca and Rath on the transfer of holographic entropy
inequalities from bulk to boundary, and their third conjecture in the reading in which its range
of numbers of parties is nonempty. The results are formalised in Lean~4 with Mathlib.
\end{abstract}


\section{Introduction}\label{sec:intro}

Let $L$ be a finite set. In the graph model of Bao, Nezami, Ooguri, Stoica, Sully and Walter, a
graph with nonnegative edge weights, some of whose vertices are boundary vertices coloured by the
elements of $L$, assigns to each $S\subseteq L$ the least total weight of the edges leaving a set of
vertices that contains exactly the boundary vertices with colours in $S$
\cite[Definition~2, p.~11]{BaoEtAl2015}. Bao et al.\ define the holographic entropy cone as the
set of vectors of entropies of boundary regions computed from minimal surfaces, as the regions and
the bulk manifold vary, show that it is a convex cone, and prove that the graph model gives the
same cone \cite[Definition~1, p.~5, and Theorem~5, p.~16]{BaoEtAl2015}; one colour stands for a
purifier, so that $n$ regions correspond to $n+1$ colours. The linear inequalities that hold on
this cone are the holographic entropy inequalities. Besides subadditivity they include the
monogamy of mutual information of Hayden, Headrick and Maloney
\cite[Section~3.1, eq.~(3.1), p.~7]{HaydenHeadrickMaloney2013}, which fails for some quantum
states: Bao et al.\ note that the GHZ state of four parties violates it
\cite[p.~9]{BaoEtAl2015}. For at most four regions Bao et al.\ state that the cone is cut out by
strong subadditivity and monogamy of mutual information \cite[Section~2.2, p.~7]{BaoEtAl2015}.
Their proof by contraction derives an inequality from a map $\{0,1\}^l\to\{0,1\}^r$ that does
not increase the weighted Hamming distances and sends the occurrence vector of each colour on the
left to its occurrence vector on the right \cite[Theorem~8, p.~20]{BaoEtAl2015}, and with it they
prove five inequalities for five regions \cite[Section~4.3, pp.~26--27]{BaoEtAl2015}.
Hern\'andez-Cuenca completed the description of the five-region cone: it has $372$ facets, in $8$
orbits under the permutations of the six colours, and they are liftings of inequalities for at
most three regions and the five inequalities of Bao et al.\
\cite[Section~3.1, pp.~3--4, and Table~1]{HernandezCuenca2019}. Page numbers in citations are
the printed page numbers of the arXiv version listed in the bibliography, where one is listed.

Beyond leading order the entropy of a boundary region receives a contribution from the bulk
fields. Faulkner, Lewkowycz and Maldacena showed that the first quantum correction is essentially
the entanglement entropy of the bulk fields in the region bounded by the minimal surface
\cite[p.~2, eqs.~(1.2) and~(1.3)]{FaulknerLewkowyczMaldacena2013}, and Engelhardt and Wall
proposed that at all orders the entropy is the generalised entropy, area plus bulk entropy, of a
quantum extremal surface, the one of least generalised entropy being selected when there are
several, at least when their generalised entropies differ by a large amount
\cite[Section~3, eq.~(3.1), p.~12]{EngelhardtWall2015}. Akers, Hern\'andez-Cuenca and
Rath write this prescription as $S_{\mathrm{gen}}(R)=A(\gamma_R)/4G+S_{\mathrm{bulk}}(\sigma_R)$
and $S_{\mathrm{QES}}(R)=\min\operatorname{ext}_{\gamma_R}S_{\mathrm{gen}}(R)$, where $\sigma_R$
is a homology region with boundary $\gamma_R\cup R$
\cite[Section~1, eqs.~(1.3) and~(1.4), p.~2]{AkersHernandezCuencaRath2021}. For random tensor
networks, Hayden, Nezami, Qi, Thomas, Walter and Yang identify a variational expression of the same
shape, a minimum over cuts of the size of the cut times $\log D$, with a uniform bond dimension
$D$, plus the entropy of the bulk state in the region cut off, in the asymptotic multipartite
entanglement of assistance \cite[Section~8, eqs.~(8.4) and~(8.5), p.~40]{HaydenEtAl2016}; their
earlier calculation at large $D$ concerns the second R\'enyi entropy
\cite[Section~3.2, eq.~(3.3), p.~12]{HaydenEtAl2016}. Akers, Hern\'andez-Cuenca and Rath
describe in words a discrete version for hypergraphs, taking a form analogous to their
eq.~(1.4), in which the area term is the total weight of a minimal cut and the bulk entropy can be
realised in a random tensor network by dangling legs at every node \cite[Section~5, pp.~20--21]{AkersHernandezCuencaRath2021}.

Whether holographic entropy inequalities survive these corrections depends on the bulk state.
Hayden, Headrick and Maloney suspected that monogamy of mutual information need not persist once
bulk quantum effects become important \cite[Section~6.2, p.~18]{HaydenHeadrickMaloney2013}.
Akers, Engelhardt, Penington and Usatyuk showed, with a GHZ state of four parties placed in three
small distant entanglement wedges and their complement, that monogamy of mutual information of the
bulk fields is necessary for monogamy of mutual information on the boundary to hold in general,
and asked whether every inequality satisfied by the leading-order holographic entropy cone
continues to hold with quantum corrections whenever the bulk fields satisfy the same inequality
\cite[Section~4.3, pp.~34--36]{AkersEngelhardtPeningtonUsatyuk2020}. Akers, Hern\'andez-Cuenca and
Rath state as their Theorem~2, for the prescription $S_{\mathrm{QES}}$, that if the bulk entropies satisfy all
holographic entropy inequalities, then so do the boundary entropies
\cite[Theorem~2, p.~16]{AkersHernandezCuencaRath2021}; the hypothesis concerns the inequalities
for every number of parties, and the proof starts from a contraction map that proves the boundary
inequality and uses a bulk inequality with in general many more parties
\cite[Section~3.2, pp.~15--16]{AkersHernandezCuencaRath2021}, a contraction map being sufficient
for an inequality to hold by their Theorem~1 \cite[Theorem~1, p.~13]{AkersHernandezCuencaRath2021}.
Grimaldi, Headrick, Hubeny and Shteyner give a three-party holographic entropy inequality with
unit coefficients that admits no integral contraction map
\cite[Section~3, p.~8]{GrimaldiHeadrickHubenyShteyner2026}, and prove that every holographic
entropy inequality admits a real contraction map and every rational one a fractional contraction
map \cite[Theorem~3 and Corollary~1, p.~14]{GrimaldiHeadrickHubenyShteyner2026}.
Hippel\"ainen states that a balanced seven-party and a superbalanced six-party holographic entropy
inequality are valid and have no contraction map in his sense, while twice the first has one on the
full cube and twice the second on its realisable domain \cite[Theorem~1.1(a),(b),
p.~2]{Hippelainen2026}. Akers, Hern\'andez-Cuenca and Rath also proved that boundary
monogamy of mutual information can fail when the bulk entropies satisfy only subadditivity and
strong subadditivity \cite[Proposition~1, p.~17]{AkersHernandezCuencaRath2021}, and that it holds
when the bulk entropies satisfy monogamy of mutual information for arbitrary subregions
\cite[Proposition~2, p.~18]{AkersHernandezCuencaRath2021}; for hypergraphs they state that, by the
argument of their Theorem~2, the bulk hypergraph cone implies the boundary hypergraph cone
\cite[Section~5, p.~21]{AkersHernandezCuencaRath2021}. They then proposed three conjectures,
ordered from strong to weak \cite[Section~5, p.~20]{AkersHernandezCuencaRath2021}:
\begin{enumerate}[label=(C\arabic*)]
\item if a given $n$-party inequality no stronger than the holographic entropy inequalities is
satisfied in the bulk, then the same $n$-party inequality is satisfied on the boundary;
\item if the complete set of $n$-party holographic entropy inequalities is satisfied in the bulk,
then every $n$-party holographic entropy inequality is satisfied on the boundary;
\item if the complete set of $k$-party holographic entropy inequalities is satisfied in the bulk,
then there is some $n_k$ such that every $n$-party holographic entropy inequality is satisfied on
the boundary for all $k\le n\le n_k$.
\end{enumerate}
They remark that (C2) implies the case $n_k=k$ of (C3), and that (C3) could be weaker by having
$n_k\ge k$ \cite[p.~20]{AkersHernandezCuencaRath2021}. Their $n$-party convention uses $n$ regions and one additional purifying region
\cite[Section~4 and footnote~15, p.~23]{AkersHernandezCuencaRath2021}, represented in this paper
by $n+1$ labels.

This paper works in the graph model with a bulk entropy term (\cref{sec:defs}). The bulk is a
finite set $V$ of sites with a function $h\colon\pset V\to\R$, in the examples the entropy table
of a state of finitely many qudits placed at the sites; a function $w$ on
$(V\ds L)\times(V\ds L)$ gives the weights of the edges of the graph whose vertices are the sites and the
labels; and the
boundary table is
\[
\gen wh(S)=\min_{W\subseteq V}\bigl(\cut_w(W\ds S)+h(W)\bigr)\qquad(S\subseteq L)
\]
(\cref{def:gen}). This is a model of the kind that Akers, Hern\'andez-Cuenca and Rath describe in
words for hypergraphs, specialised to graphs: the cut weight takes the place of the area and $h(W)$
the place of the bulk entropy of the region. The minimum is taken of the sum of the two terms, so
the minimising set $W$ is not required to minimise the cut weight alone. A holographic entropy inequality on $L$ is a linear
function on tables that is nonnegative on every min-cut table (\cref{def:mincut-table,def:hei});
\cref{def:mincut-table} uses one boundary vertex for each label, where Definition~2 of Bao et al.\
allows several vertices of one colour. In this model we read ``satisfied in the bulk'' as
``satisfied by the grouping $h\circ\varphi^{-1}$ for every map $\varphi\colon V\to L$'', the
grouping assigning to $S\subseteq L$ the value of $h$ on the set of sites that $\varphi$ sends
into $S$, and ``satisfied on the boundary'' as ``satisfied by $\gen wh$''. A grouping is a map
on sites, so all systems placed at one site are sent to the same label; if the systems at one site
could be sent to different labels, the bulk state of \cref{thm:five} would give a table that
violates monogamy of mutual information (\cref{cor:qudit-grouping}). All results of the paper
are statements about this model, and nothing is claimed about holographic theories or geometries.

\subsection{Main results}\label{sec:intro-main}

The two examples are defined in \cref{def:five,def:four}. In the five-party example the bulk sites
are $a,\dots,g$ and the labels $A,\dots,F$; the bulk state $\stfive$ is the tensor product of the
GHZ state of four qutrits placed at $a,c,e,f$ and of eighteen copies of the four-qutrit state
$\frac13\sum_{x,y\in\Zq3}\lvert x,y,x+y,x+2y\rangle$ placed at the words $J_1,\dots,J_{18}$ of
\cref{def:five}, $76$ qutrits in all; $\hfive$ is its entropy table in base $3$; and the weight
$\wfive$ joins each of $a,\dots,f$ to the label of the same letter with weight $40$ and to $g$ with
weight $1/10$. The two sides $\lfive$ and $\rfive$ of the five-party inequality are given in
\cref{def:five}(g).

\begin{theorem}\label{thm:five}
Let $\hfive$, $\Hfive=\gen{\wfive}{\hfive}$, $\lfive$ and $\rfive$ be as in \cref{def:five}.
\begin{enumerate}[label=(\alph*)]
\item For every map $\varphi\colon\Vfive\to\Lfive$ the table $\hfive\circ\varphi^{-1}$ on
$\Lfive$ satisfies every holographic entropy inequality on $\Lfive$.
\item The function $t\mapsto\lfive(t)-\rfive(t)$ on $\Tab{\Lfive}$ is a holographic entropy
inequality on $\Lfive$.
\item $\lfive(\Hfive)=982/5$.
\item $\rfive(\Hfive)=984/5$.
\end{enumerate}
\end{theorem}

So every grouping of the seven sites into the six labels satisfies every five-party holographic
entropy inequality, while the boundary table violates the five-party inequality
$\lfive\ge\rfive$. The proof of (a) uses no description of the five-party cone: it shows that each
grouping $\hfive\circ\varphi^{-1}$ is itself a min-cut table on $\Lfive$
(\cref{prop:grouping-mincut}). Clause (a) concerns the groupings into six labels only; the table
$\hfive$ on the seven sites itself violates a holographic entropy inequality on $\Vfive$
(\cref{cor:seven-site}).

In the four-party example the bulk sites are $a,\dots,e$ and the labels $A,\dots,E$; the bulk
state $\stfour$ is the tensor product of five copies of the GHZ state of five qubits placed at
$a,b,c,d,e$ and three copies of the GHZ state of three qubits placed at $a,b,c$, and $\hfour$ is
its entropy table in base $2$; the weight $\wfour$ joins $a$ to $A$ with weight $13/4$ and each of
$b,c,d,e$ to the label of the same letter with weight $10$. The boundary state $\stbdy$ is the
tensor product of one GHZ state of five qubits placed at $A,B,C,D,E$, nineteen copies of the GHZ
state of four qubits placed at $B,C,D,E$ and twelve copies of the GHZ state of three qubits placed
at $A,B,C$. The function $\ineqL$ of \cref{def:four}(i) is
\[
\ineqL(t)=4\sum_{\{i,j\}}\MI tij+\sum_{i}\MI tAi-7\sum_{\{i,j,k\}}\TI tijk,
\]
the sums running over the two-element subsets, the elements and the three-element subsets of
$\{B,C,D,E\}$.

\begin{theorem}\label{thm:four}
Let $\hfour$, $\Hfour=\gen{\wfour}{\hfour}$, $\plbdy$, $\stbdy$ and $\ineqL$ be as in
\cref{def:four}.
\begin{enumerate}[label=(\alph*)]
\item The function $\ineqL$ is a holographic entropy inequality on $\Lfour$.
\item For every map $\varphi\colon\Vfour\to\Lfour$, $\ineqL(\hfour\circ\varphi^{-1})\ge0$.
\item $\ineqL(\Hfour)=-1$.
\item For every $S\subseteq\Lfour$, $4\Hfour(S)=\ent{\pre\plbdy S}{\stbdy}/\log2$.
\end{enumerate}
\end{theorem}

By (d), four times the boundary table of the four-party example is the base-$2$ entropy table of
the state $\stbdy$ of qubits placed at the labels. Clause (b) concerns $\ineqL$ only. The grouping
of $\hfour$ that sends each site to the label of its letter violates monogamy of mutual
information, with $\TI tBCD=5$ for this table $t$; it agrees with the boundary table $\Hfour$
except at $A$ and $BCDE$, and $\ineqL$ takes the value $18$ on it and $-1$ on $\Hfour$; and
$\ineqL$ is at least $4$ on every grouping by a non-constant map (\cref{cor:four-tables}). The bulk
state $\stfour$ is a product of GHZ states of five and of three qubits, and Bao, Cheng,
Hern\'andez-Cuenca and Su note that GHZ states of four or more parties violate monogamy of mutual
information \cite[Section~3.2.3, p.~20, and Figure~3, p.~13]{BaoChengHernandezCuencaSu2020}.
\Cref{thm:four} therefore concerns the transfer of the single inequality $\ineqL\ge0$.

The third theorem concerns the boundary table of the five-party example. For a finite set
$\kappa$, a linear code over $\F_3$ on $\kappa$ is an $\F_3$-linear subspace $C$ of
$\F_3^{\kappa}$, where $\F_3=\Zq3$ is identified with $\nset3$; its dimension $\dim C$ is its
dimension over $\F_3$, and the uniform superposition over $C$ is the function
$\usp C\colon\F_3^{\kappa}\to\C$ with $\usp C(x)=(\sqrt{\card C})^{-1}$ for $x\in C$ and $\usp C(x)=0$ otherwise
(\cref{def:uniform}).

\begin{theorem}\label{thm:five-state}
Let $\Hfive$, $\lfive$ and $\rfive$ be as in \cref{def:five}, and for a linear code $C$ over $\F_3$
on a finite set let $\usp C$ be the uniform superposition over $C$ (\cref{def:uniform}).
\begin{enumerate}[label=(\alph*)]
\item The function $t\mapsto\lfive(t)-\rfive(t)$ on $\Tab{\Lfive}$ is a holographic entropy
inequality on $\Lfive$.
\item There are a finite set $\kappa$, a map $p\colon\kappa\to\Lfive$ and a linear code $C$ over
$\F_3$ on $\kappa$ with $\card\kappa=666$ and $\dim C=323$ such that the table $t$ on $\Lfive$ given
by $t(S)=\ent{\pre pS}{\usp C}/\log3$ satisfies $t(S)=10\,\Hfive(S)$ for every $S\subseteq\Lfive$,
$\lfive(t)=1964$ and $\rfive(t)=1968$.
\end{enumerate}
\end{theorem}

The numbers $1964$ and $1968$ in (b) are ten times the values $982/5$ and $984/5$ of
\cref{thm:five}(c) and~(d). Ten is the least positive integer $n$ for which $n\,\Hfive$ takes
integer values, and every state of qutrits whose one-party entropies in base $3$ are those of
$10\,\Hfive$ has at least $666$ qutrits, so that the number of registers in (b) is the least
possible (\cref{cor:scale,cor:registers}). Violations of holographic entropy inequalities by entropy
tables of quantum states are known \cite[p.~9]{BaoEtAl2015}; a GHZ state of six qubits, one at
each label, already violates $\lfive\ge\rfive$, the two sides being $8$ and $9$
(\cref{cor:ghz-six}); the point of \cref{thm:five-state} is that its table is the boundary table of
\cref{thm:five}, for which every grouping of the bulk satisfies every five-party holographic entropy
inequality. The preprint of McMorrow is discussed below.

\begin{corollary}\label{cor:five-state}
There are a finite set $\kappa$, a map $p\colon\kappa\to\Lfive$ and a function
$\psi\colon\nset3^{\kappa}\to\C$ with $\sum_x\abs{\psi(x)}^2=1$ such that
$10\,\Hfive(S)=\ent{\pre pS}\psi/\log3$ for every $S\subseteq\Lfive$.
\end{corollary}

The proofs of \cref{thm:five-state,cor:five-state} are in \cref{sec:code}.

The vectors $\stfive$, $\stfour$ and $\stbdy$ are unit vectors (\cref{lem:unit}), and $\wfive$
and $\wfour$ are symmetric and nonnegative (\cref{lem:weights5,lem:weights4}). With these facts
\cref{thm:five,thm:four} give the following corollaries, the first two of which are existence statements; their
proofs are in \cref{sec:five,sec:four}.

\begin{corollary}\label{cor:five-exists}
There are finite sets $V$ and $\kappa$, a natural number $q>1$, a map $p\colon\kappa\to V$, a
function $\psi\colon\nset q^{\kappa}\to\C$ with $\sum_x\abs{\psi(x)}^2=1$, a function
$h\colon\pset V\to\R$ with $h(U)=\ent{\pre pU}\psi/\log q$ for every $U\subseteq V$, and a function
$w\colon(V\ds\Lfive)\times(V\ds\Lfive)\to\R$ with $w(u,v)=w(v,u)$ and $w(u,v)\ge0$ for all $u,v$,
such that for every map $\varphi\colon V\to\Lfive$ the table $h\circ\varphi^{-1}$ satisfies every
holographic entropy inequality on $\Lfive$, and some holographic entropy inequality $\mathcal F$ on
$\Lfive$ has $\mathcal F(\gen wh)<0$.
\end{corollary}

\begin{corollary}\label{cor:four-exists}
There are finite sets $V$ and $\kappa$, a natural number $q>1$, a map $p\colon\kappa\to V$, a
function $\psi\colon\nset q^{\kappa}\to\C$ with $\sum_x\abs{\psi(x)}^2=1$, a function
$h\colon\pset V\to\R$ with $h(U)=\ent{\pre pU}\psi/\log q$ for every $U\subseteq V$, a function
$w\colon(V\ds\Lfour)\times(V\ds\Lfour)\to\R$ with $w(u,v)=w(v,u)$ and $w(u,v)\ge0$ for all $u,v$,
and a holographic entropy inequality $\mathcal F$ on $\Lfour$ such that $\mathcal F(h\circ\varphi^{-1})\ge0$ for
every map $\varphi\colon V\to\Lfour$ and $\mathcal F(\gen wh)<0$.
\end{corollary}

\begin{corollary}\label{cor:five-gap}
$\rfive(\Hfive)-\lfive(\Hfive)=2/5$.
\end{corollary}

\begin{corollary}\label{cor:four-strict}
$\ineqL(\Hfour)<0$.
\end{corollary}

The next three statements describe the five-party boundary table, the five-party bulk table on its
seven sites, and min-cut tables in general. For $S\subseteq\Lfive$ we write
$\sitefive(S)=\{\sitefive(X):X\in S\}\subseteq\{a,\dots,f\}$.

\begin{corollary}\label{cor:two-choice}
For every $S\subseteq\Lfive$,
\[
\Hfive(S)=\min\Bigl(\hfive\bigl(\sitefive(S)\bigr)+\frac{\card S}{10},\
\hfive\bigl(\sitefive(S)\cup\{g\}\bigr)+\frac{6-\card S}{10}\Bigr).
\]
\end{corollary}

\begin{proof}
By \cref{lem:b5}(g), $\Hfive(S)=\bfive(S)/10$, and by \cref{prop:bulk5}(d), $\hfive=\hN$. It
therefore suffices to show that
$\bfive(S)=\min\bigl(10\,\hN(\sitefive(S))+\card S,\ 10\,\hN(\sitefive(S)\cup\{g\})+6-\card S\bigr)$
for each of the $64$ sets $S$, and then to divide by $10$. Since $\sitefive$ is injective,
$\card{\sitefive(S)}=\card S\le6$, and by the expression of $\cutl(\Efive,W\ds S)$ in the proof of
\cref{lem:b5-values} the two numbers in this minimum are the values of
$\cutl(\Efive,W\ds S)+10\,\hN(W)$ at $W=\sitefive(S)$ and at $W=\sitefive(S)\cup\{g\}$. That no
other $W\subseteq\Vfive$ gives a smaller value is a finite verification over the $64$ sets $S$.
\end{proof}

\begin{corollary}\label{cor:seven-site}
For a table $t$ on $\Vfive$ let
\[
\begin{aligned}
\ell_7(t)&=2t(abc)+t(abd)+t(abe)+t(acd)+t(adeg)+t(bce)+t(bdeg),\\
r_7(t)&=t(ab)+t(ac)+t(ad)+t(bc)+t(be)+t(deg)+t(abcd)+t(abce)+t(abdeg).
\end{aligned}
\]
\begin{enumerate}[label=(\alph*)]
\item The function $t\mapsto\ell_7(t)-r_7(t)$ on $\Tab{\Vfive}$ is a holographic entropy
inequality on $\Vfive$.
\item $\ell_7(\hfive)=194$.
\item $r_7(\hfive)=195$.
\item The table $\hfive$ on $\Vfive$ does not satisfy every holographic entropy inequality on
$\Vfive$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) The function is $\R$-linear. For nonnegativity on min-cut tables we apply
\cref{lem:contraction-bits} with $L=\Vfive$, the seven sets of $\ell_7$ and the nine sets of
$r_7$ in the displayed order, and the same $c$, $c'$ and $\theta$ as in the proof of
\cref{prop:ineq5-valid}. Hypothesis (ii) does not involve $L$ and is the one verified there. The
sets of $\ell_7$ and $r_7$ arise from those of $\lfive$ and $\rfive$ by replacing each label by
its site and adding $g$ to $ADE$, $BDE$, $DE$ and $ABDE$, so hypothesis (i) for a site
$x=\sitefive(X)$ is hypothesis (i) of \cref{prop:ineq5-valid} for $X$. The site $g$ lies in the
sets $adeg$ and $bdeg$, of indices $4$ and $6$ on the left, and in $deg$ and $abdeg$, of indices
$5$ and $8$ on the right; its code is $2^4+2^6=80$, and \cref{tab:contraction} gives
$\theta(80)=288=2^5+2^8$.

(b), (c) By \cref{prop:bulk5}(d), $\hfive=\hN$, and the two sums are a finite computation from
\cref{def:h5nat}, carried out as in the proof of \cref{lem:b5-values}.

(d) By (a), (b) and (c), $\ell_7(\hfive)-r_7(\hfive)=-1<0$ for a holographic entropy inequality
on $\Vfive$.
\end{proof}

\begin{corollary}\label{cor:mincut-basic}
Let $L$ be a finite set and $t$ a min-cut table on $L$. Then $t(\emptyset)=0$, $t(L)=0$, and
$t(L\setminus S)=t(S)$ for every $S\subseteq L$.
\end{corollary}

\begin{proof}
Let $(V,w,\bd)$ be a boundary graph as in \cref{def:mincut-table}. For $W\subseteq V$, the
symmetry of $w$ gives $\cut_w(V\setminus W)=\cut_w(W)$ by \cref{def:cut}, and $V\setminus W$
contains $\bd a$ if and only if $W$ does not. If $W$ attains $t(S)$, then $V\setminus W$ is
admissible for $L\setminus S$, so $t(L\setminus S)\le t(S)$; applied to $L\setminus S$ this gives
equality. For $S=\emptyset$ the set $W=\emptyset$ is admissible with cut weight $0$, and cut
weights are nonnegative, so $t(\emptyset)=0$, and $t(L)=t(\emptyset)=0$.
\end{proof}

\subsection{The mechanism}\label{sec:intro-mechanism}

In the five-party example the edges joining $a,\dots,f$ to their labels have weight $40$ and the
edges at $g$ weight $1/10$. For every $S\subseteq\Lfive$ the minimum defining $\Hfive(S)$ is
attained at exactly one set $W\subseteq\Vfive$, and this set is $\sitefive(S)$ or
$\sitefive(S)\cup\{g\}$: the six sites $a,\dots,f$ follow their labels, and only $g$ chooses a
side, separately for each $S$ (\cref{cor:five-minimiser}).

On the side of the bulk, seven sites and six labels force a collision. By the pigeonhole
principle every map $\varphi\colon\Vfive\to\Lfive$ sends two sites $x$ and $y$ to one label, and
$\hfive\circ\varphi^{-1}$ is then a grouping of the merged table $\mtab xy$ on six labels (proof
of \cref{prop:grouping-mincut}). Each of the $21$ merged tables, multiplied by a positive
integer, is a sum of nonnegative multiples of star tables (\cref{prop:merged-stars},
\cref{tab:stars,tab:stars2}), hence a min-cut table (\cref{cor:star-sums}), and groupings of
min-cut tables are min-cut tables (\cref{prop:closure}). Without a collision this argument is
not available, and by \cref{cor:seven-site} the table $\hfive$ on its seven sites does not
satisfy every holographic entropy inequality on $\Vfive$: it violates the inequality
$\ell_7\ge r_7$, which arises from $\lfive\ge\rfive$ by replacing each label by its site and
adding $g$ to the sets $ADE$, $BDE$, $DE$ and $ABDE$, and is proved with the same contraction
table. Every grouping by a surjective map $\varphi\colon\Vfive\to\Lfive$ satisfies
$\lfive\ge\rfive$ with margin at least $1$ (\cref{cor:five-bulk-margin}).

In the four-party example every grouping $\hfour\circ\varphi^{-1}$ is the table
$5\gtab{Y_1}+3\gtab{Y_2}$, with the tables $\gtab Y$ of \cref{sec:four-integer}, $Y_1=\varphi(\Vfour)$
and $Y_2=\varphi(abc)$, and $\ineqL$ takes on it the value $5\gval{Y_1}+3\gval{Y_2}$, with the
integers $\gval Y$ of \cref{sec:four-grouping} (proof of \cref{prop:four-grouping}). The only negative
value of $v$ is $\gval{BCDE}=-4$, and when $Y_1=BCDE$ the set $Y_2$ has at least two elements, so
that $\gval{Y_2}\in\{8,12\}$ and the value is at least $5\cdot(-4)+3\cdot8=4$ (proof of
\cref{lem:comb-nonneg}). On the
boundary, by \cref{lem:b4,lem:b4-gbdy}, \cref{def:g4} and \cref{lem:ghz-values}(a),
$4\Hfour=\gbdy=\gtab{ABCDE}+19\,\gtab{BCDE}+12\,\gtab{ABC}$, in which $\gtab{BCDE}$ carries the
coefficient $19$; by the linearity of $\ineqL$, \cref{lem:ineq4-int}(a) and
\cref{lem:ghz-values}(b), $4\ineqL(\Hfour)=\gval{ABCDE}+19\,\gval{BCDE}+12\,\gval{ABC}
=0-76+72=-4$.

The linear code $\Ccode$ of the proof of \cref{thm:five-state} is defined block by block in
\cref{def:code-registers}. For every $S\subseteq\Lfive$ the number of its words that vanish on the
registers assigned to $S$ is a power of $3$ whose exponent is read from row-reduction certificates
(\cref{prop:code-count}); the identity of \cref{lem:code-exponents}, a finite verification over the
$64$ sets $S$, then gives the entropy table $10\,\Hfive$ (\cref{prop:code-table}), and
\cref{cor:code-ranks} gives the closed form of $10\,\Hfive(S)$ behind it.

\subsection{Comparison with earlier work}\label{sec:intro-earlier}

The question of the transfer of holographic entropy inequalities from the bulk to the boundary is
that of Akers, Hern\'andez-Cuenca and Rath \cite[Section~5, p.~20]{AkersHernandezCuencaRath2021},
and in the form of a single inequality it was asked before by Akers, Engelhardt, Penington and
Usatyuk \cite[Section~4.3, pp.~34--36]{AkersEngelhardtPeningtonUsatyuk2020}. In the reading of the
graph model described above, \cref{thm:four} refutes (C1) for $n=4$: by (a) the inequality
$\ineqL\ge0$ is a four-party holographic entropy inequality, by (b) it is satisfied in the bulk,
and by (c) it fails on the boundary. \Cref{thm:five} refutes (C2) for $n=5$: by (a) every
five-party holographic entropy inequality is satisfied in the bulk, and by (b), (c) and (d) the
five-party holographic entropy inequality $\lfive\ge\rfive$ fails on the boundary. Since
$\lfive\ge\rfive$ is a single inequality satisfied in the bulk, \cref{thm:five} also refutes (C1)
for $n=5$. For (C3) the range $k\le n\le n_k$ is empty when $n_k<k$. In the reading $n_k\ge k$,
which the authors' remark recalled above suggests and which is the reading used here, the range
contains $n=k$, so (C3) for $k$ implies (C2) for $n=k$; hence \cref{thm:five} refutes (C3) for
$k=5$, since for every $n_k\ge5$ the case $n=5$ fails. \Cref{thm:five,thm:four} both
answer the question of Akers, Engelhardt, Penington and Usatyuk in the negative in this
model. The positive results of Akers, Hern\'andez-Cuenca and Rath recalled above, their
Theorem~2 and Proposition~2, are stated for the prescription $S_{\mathrm{QES}}$; the hypothesis of
their Theorem~2 concerns the inequalities for every number of parties, whereas \cref{thm:five}(a)
concerns the five-party inequalities and the groupings into six labels.

In their introduction Akers, Hern\'andez-Cuenca and Rath ask what effect entropic constraints on
the bulk matter fields have on the entanglement structure of the boundary state
\cite[Section~1, p.~3]{AkersHernandezCuencaRath2021}. \Cref{thm:five-state} concerns this question
in the graph model, for the boundary table of \cref{thm:five}: ten times this table, which violates
$\lfive\ge\rfive$ although every grouping of $\hfive$ into the six labels satisfies every
five-party holographic entropy inequality, is the base-$3$ entropy table of the uniform
superposition over a linear code over $\F_3$.

The five-party inequality $\lfive\ge\rfive$ is known. It is, term by term and with the same
labels, the first of the four inequalities that Bao et al.\ list after the cyclic
inequality~(4.12) among the holographic entropy inequalities they found to be valid, and they
report that these inequalities correspond to different facets of the five-region cone
\cite[Section~4.3, p.~27]{BaoEtAl2015}. It is inequality~7 of Table~1 of Hern\'andez-Cuenca
\cite[p.~4]{HernandezCuenca2019}, who lists it among the facets and states that the last five inequalities of the table, among them this one, were proven by contraction in the work of Bao et al.\
\cite[Section~3.1, p.~3, and Table~1]{HernandezCuenca2019}; the method of proof by contraction is
that of \cite[Theorem~8, p.~20, and Section~4.1]{BaoEtAl2015}. \Cref{prop:ineq5-valid} proves its
validity by this method (\cref{thm:contraction}) with the explicit contraction table of
\cref{tab:contraction}. On the table $10\,\Hfive$, of the eight inequalities of Table~1 of
Hern\'andez-Cuenca and their images under the permutations of the six labels, only those whose
coefficients agree with those of $\lfive-\rfive$ once every set containing $F$ is replaced by its
complement fail, and every image of his two liftings of monogamy of mutual
information holds strictly (\cref{cor:five-facets}, \cref{tab:hc}).

The building blocks of the bulk states are known. The four-qutrit state
$\frac13\sum_{x,y\in\Zq3}\lvert x,y,x+y,x+2y\rangle$ is the four-qutrit factor of the
state~(R3) of Linden, Mat\'u\v{s}, Ruskai and Winter
\cite[Section~5, p.~12]{LindenMatusRuskaiWinter2013}. It is also the state with which Bao et al.\
realise the extreme ray~(2.4) of the three-region cone, the last coordinate printed there as
$i+2k$ being read as $i+2j$ \cite[p.~9]{BaoEtAl2015}. Up to the order of its first two systems it
is $3^{-1/2}\sum_{s\in\Zq3}\lvert s\rangle\otimes E(s)$, where $E(s)$ is the normalised image of
$\lvert s\rangle$ under the three-qutrit secret-sharing encoding of one qutrit of Cleve, Gottesman
and Lo \cite[eq.~(1), p.~1]{CleveGottesmanLo1999} (\cref{cor:cgl}). GHZ states are standard. Entropy formulas for stabiliser states and group states in terms
of the sizes of subgroups are developed, among others, by Fattal, Cubitt, Yamamoto, Bravyi and
Chuang \cite[eqs.~(1) and~(6), p.~2]{FattalEtAl2004}, by Hamma, Ionicioiu and Zanardi for equal
superpositions of the elements of a group of spin flips applied to a reference state
\cite[Theorem~1, p.~3]{HammaIonicioiuZanardi2005a}, with a bound and its case of equality for
more general group states \cite[Corollary~2, p.~3]{HammaIonicioiuZanardi2005b}, by Linden,
Mat\'u\v{s}, Ruskai and Winter \cite[Section~4, Corollary~10, p.~10]{LindenMatusRuskaiWinter2013}, and by
Gross and Walter \cite[Theorem~1, eq.~(9), p.~3, and Theorem~2, p.~4]{GrossWalter2013}. For uniform superpositions over linear codes the formula has been stated in terms of ranks,
dimensions of subspaces or sizes of projections by Osthus \cite[Chapter~4, eqs.~(4.9), (4.10)
and~(4.16), pp.~34--37]{Osthus2024}, by Sun \cite[Lemma~1, eq.~(84), p.~11]{Sun2025}, by Song and
Cao \cite[Supplementary Note~1.4, Lemma~1.5, p.~S3]{SongCao2026}, and by Sun, who calls these states
CSS states and calls the rank form well known \cite[p.~3]{Sun2026}. \Cref{thm:subgroup-entropy} computes the entropies of states supported uniformly on a subgroup,
which is the case needed here.
Walter and Witteveen prove that, for every number of parties, the set of min-cut functions of
weighted hypergraphs is contained in the closed convex cone generated by the entropy functions of
pure stabiliser states over any fixed prime \cite[Theorem~1, p.~2]{WalterWitteveen2021}; their
proof approximates such a function, up to rescaling, by the entropies of random stabiliser tensor
network states \cite[Lemma~3, p.~4, and proof of Theorem~1, p.~5]{WalterWitteveen2021}. The proof
of \cref{thm:five-state} does not use their theorem; it is the computation of \cref{sec:code}.

By its definition the function $\ineqL$ of the four-party example is a combination with positive
coefficients of ten instances of subadditivity, $\MI tXY\ge0$, and four instances of monogamy of
mutual information, $-\TI tXYZ\ge0$, so it is valid on min-cut tables (\cref{prop:ineq4-valid}).
In the GHZ examples of Akers, Engelhardt, Penington and Usatyuk
\cite[Section~4.3, p.~34]{AkersEngelhardtPeningtonUsatyuk2020} and of Akers, Hern\'andez-Cuenca
and Rath \cite[Proposition~1, p.~17]{AkersHernandezCuencaRath2021} the bulk violates the inequality
that fails on the boundary; in \cref{thm:four} every grouping of the bulk satisfies $\ineqL\ge0$.

McMorrow reports violations of monogamy of mutual information and of five-party holographic
entropy inequalities in networks of HaPPY pentagon codes whose bulk inputs are product states,
every violation found occurring where the min-cut bound of the network is not saturated
\cite[abstract]{McMorrow2026}. Among these inequalities is $\lfive\ge\rfive$, which the preprint
calls Q2 \cite[p.~4]{McMorrow2026}; it reports violations of Q2 \cite[Table~5, p.~6]{McMorrow2026},
and, for random product inputs, five-party violations on six intervals on which all $65$ tested
instances of monogamy of mutual information hold \cite[Table~6, p.~6]{McMorrow2026}. The boundary
quantities in that work are the entropies of the network states. The preprint does not use a
minimisation of a cut weight plus a bulk entropy and does not cite Akers, Hern\'andez-Cuenca and
Rath. Its examples therefore do not address the conjectures (C1) to (C3), which concern boundary
entropies given by a minimum of an area term plus a bulk entropy.

In the positive direction, Ag\'on, Molina-Vilaplana and Moreno show that positive and exactly
extensive bulk mutual information suffices for the corrected boundary entropies to satisfy all
holographic entropy inequalities \cite[eq.~(13), p.~3]{AgonMolinaVilaplanaMoreno2026}, using
Theorem~2 of Akers, Hern\'andez-Cuenca and Rath \cite[eq.~(11), p.~2]{AgonMolinaVilaplanaMoreno2026}.

The sign of $\TI tXYZ$ fixed after \cref{def:mutual} is that of Hayden, Headrick and Maloney
\cite[eq.~(1.5), p.~2]{HaydenHeadrickMaloney2013}. Akers, Hern\'andez-Cuenca and Rath define $I_3$ in their
eq.~(4.1c) with the opposite sign and write monogamy of mutual information as $-I_3\ge0$ in their
eq.~(4.2c) \cite[p.~17]{AkersHernandezCuencaRath2021}, so that the two equations read together
give the reverse of the usual inequality; their statements on monogamy of mutual information are
referred to here through the corresponding entropy inequalities.

\subsection{Outline of the proofs}\label{sec:intro-outline}

\Cref{sec:defs} fixes the conventions and defines the graph model, the entropies and the two
examples, and \cref{sec:objects} defines the objects used in the proofs.

\Cref{sec:mincut} treats min-cut tables. It first develops the algebra of cut weights and
push-forwards of weights (\cref{lem:cut-algebra,lem:push}) and then shows that every min-cut table
on $L$ is a table $\mincut_w$ for a
symmetric nonnegative weight $w$ on $L\ds X$ with $X$ finite (\cref{lem:normal,prop:normal-form}). In this
form min-cut tables are closed under sums, nonnegative multiples and pullback along maps of label
sets (\cref{prop:closure}), star tables are min-cut tables (\cref{lem:star}), and so is every
quotient of a sum of multiples of star tables on $\nset6$ by a real number $D\ge0$
(\cref{cor:star-sums}); boundary tables share some of these properties (\cref{cor:gen-basic}).
\Cref{sec:contraction} proves the method of proof by contraction in the
form used here (\cref{thm:contraction}), with a form in which the contraction condition is a
finite check on binary encodings (\cref{lem:contraction-bits}). It gives subadditivity and
monogamy of mutual information for min-cut tables (\cref{cor:sa-mmi}), hence \cref{thm:four}(a)
(\cref{prop:ineq4-valid}), and, with the contraction table of \cref{tab:contraction},
\cref{thm:five}(b) (\cref{prop:ineq5-valid}).

\Cref{sec:entropy} computes the entropies of a state supported uniformly on a subgroup $C$ of
$(\Zq q)^{\kappa}$: a flat spectrum lemma (\cref{lem:flat}), a cubic identity for the matrix
$\ci PK$ (\cref{prop:cubic}), and the resulting formula for $\ent K{\cs P\alpha}$ in terms of
$\card C$ and the counts $\cin PK$ and $\cout PK$ (\cref{thm:subgroup-entropy}), which is an
integer in base $q$ when these numbers are powers of $q$ (\cref{cor:integer-entropy}).
\Cref{sec:tables} applies it to the three states of \cref{def:five,def:four}, with counting in products
(\cref{lem:counting}) and the counts of the GHZ and four-qutrit blocks (\cref{lem:blocks}):
$\hfive=\hN$, $\hfour=\gfour$, and the base-$2$ entropy table of $\stbdy$ is $\gbdy$
(\cref{prop:bulk5,prop:bulk4,prop:bdy}); the three states are unit vectors (\cref{lem:unit}), and
the four-qutrit factor of $\stfive$ is compared with an encoding of Cleve, Gottesman and Lo in
\cref{cor:cgl}.

\Cref{sec:five} proves \cref{thm:five} along the lines of \cref{sec:intro-mechanism}: the
boundary table is an integer minimum divided by $10$ (\cref{lem:b5}), whose sixteen values
needed for $\lfive$ and $\rfive$ (\cref{lem:b5-values}, \cref{tab:b5}) give (c) and (d)
(\cref{cor:sides5}), and the merged tables (\cref{lem:merge}) with their star decompositions
(\cref{prop:merged-stars}, \cref{tab:stars,tab:stars2}) give (a)
(\cref{prop:grouping-mincut,prop:five-grouping}). \Cref{sec:four} proves \cref{thm:four}: four
times the boundary table is $\gbdy$ (\cref{lem:b4,lem:b4-gbdy}, \cref{tab:gbdy}), which gives
(d) (\cref{cor:realisation}) and, by a finite evaluation, (c) (\cref{prop:four-boundary}), and
the values $\gval Y$ (\cref{lem:ghz-values}, \cref{tab:ghz-values}) with
\cref{lem:comb-nonneg} give (b) (\cref{prop:four-grouping}). The last subsections of
\cref{sec:five,sec:four} prove further properties of the two examples
(\cref{cor:five-minimiser,cor:five-bulk-margin,cor:five-facets,cor:qudit-grouping,cor:ghz-six},
\cref{tab:hc}, and \cref{cor:four-tables}).

\Cref{sec:code} proves \cref{thm:five-state,cor:five-state}: counting in products over arbitrary
finite sets (\cref{lem:counting-general}), the punctured tetracode and glued codes
(\cref{lem:tetracode,lem:glued-count}), row codes with row-reduction certificates
(\cref{lem:certificate-count,lem:row-code}), the data of the code with its certificates
(\cref{def:code-words,def:code-matrices,def:code-certificates,lem:code-certificates}), the code
$\Ccode$ and its counts (\cref{def:code-registers,prop:code-count,lem:code-size}), and its entropy
table (\cref{prop:code-entropy,lem:code-exponents,prop:code-table}); \cref{app:codedata} prints
the data. Its last subsection gives the ranks behind the exponents (\cref{cor:code-ranks}), a
bound on entropies by the number of systems (\cref{lem:entropy-bound}), and the least scale and
number of registers (\cref{cor:scale,cor:registers}).

The sections state which facts are finite verifications, and
\cref{app:fivedata,app:fourdata,app:codedata} print the data needed to repeat them.

\paragraph{Formal verification.}
All numbered statements of the paper are formalised in Lean~4 with Mathlib.
\Cref{thm:five,thm:four} are the results \texttt{R0104} and \texttt{R0105}, with statements
\texttt{Statements.FivePartyBoundaryViolation} and \texttt{Statements.FourPartyBoundaryViolation},
of batch \href{https://github.com/clareLab/math/tree/\rev/batches/B0047}{\texttt{B0047}} of the
repository \cite{clarelab2026math}, published by the author, at commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}, and
\cref{thm:five-state} is the result \texttt{R0143}, with statement
\texttt{Statements.LinearCodeRealisation}, of batch
\href{https://github.com/clareLab/math/tree/\revB/batches/B0067}{\texttt{B0067}} of the same
repository, at commit \href{https://github.com/clareLab/math/tree/\revB}{\texttt{\StrLeft{\revB}{8}}}.
The Lake projects
\href{https://github.com/yifen9/math/tree/main/papers/P0014/lean}{\texttt{papers/P0014/lean}} and
\href{https://github.com/yifen9/math/tree/main/papers/P0014/lean-code}{\texttt{papers/P0014/lean-code}}
of the repository of this paper \cite{li2026math} restate these theorems from the two batches and
prove the numbered statements that the batches do not contain. \Cref{app:lean} gives the
correspondence between the numbered statements and the declarations.

\section{The graph model and the two examples}\label{sec:defs}

This section fixes the conventions of the paper and defines the graph model, the entropies of
vectors of amplitudes, and the two examples of \cref{thm:five,thm:four}. The objects used only in
the proofs are defined in \cref{sec:objects} and where they are used.

\subsection{Conventions}\label{sec:conventions}

The natural numbers $\N$ contain $0$. For $n\in\N$ we write $\nset n=\{0,1,\dots,n-1\}$.
Coordinates of words and of functions on $\nset n$ are indexed from $0$, so an element of
$X^{\nset n}$ is $y=(y_0,\dots,y_{n-1})$, and the $s$-th entry of a word or a tuple is the entry
in position $s$ counted from $0$. Finite lists displayed as $z_1,\dots,z_r$ are indexed as
displayed. For
$q\ge1$ we identify $\nset q$ with $\Zq q$, with addition and multiplication modulo $q$, and
for every $q\in\N$ sums and differences of functions into $\nset q$ are taken pointwise. A
function $x$ \emph{vanishes} on a set $Z$ of indices if $x(i)=0$ for every $i\in Z$ (a void
condition when $Z=\emptyset$), and $x|_Z$ is the restriction of $x$ to $Z$. For $a,b\in\N$ we write $a\tm b=\max(a-b,0)$. For a real number $x$ we put $x/0=0$, so that
$x/D$ is defined for every real $D$. The
cardinality of a finite set $A$ is $\card A$, and $\iv P$ is $1$ if the statement $P$ holds and
$0$ otherwise. For a map $\varphi\colon X\to Y$ and $S\subseteq Y$ we write
$\pre\varphi S=\{x\in X:\varphi(x)\in S\}$.

For sets $A$ and $B$, the disjoint union $A\ds B$ has the injections $\inl\colon A\to A\ds B$ and
$\inr\colon B\to A\ds B$, and for $S\subseteq A$ and $J\subseteq B$ we write
$S\ds J=\inl(S)\cup\inr(J)\subseteq A\ds B$. In the nested disjoint union $A\ds(B\ds C)$ the
three parts are the images of $\inl$, $\inr\circ\inl$ and $\inr\circ\inr$.

For a set $L$ we write $\pset L$ for the set of finite subsets of $L$; when $L$ is finite, as in
every application below, $\pset L$ is the set of all subsets of $L$, the empty set and $L$
included. A \emph{table} on $L$ is a function $t\colon\pset L\to\R$, and $\Tab L$ is the real
vector space of tables on $L$, with pointwise addition and scalar multiplication. For a finite set
$V$, a function $h\colon\pset V\to\R$ and a map $\varphi\colon V\to L$ to a finite set $L$, the
table $h\circ\varphi^{-1}$ on $L$ is $S\mapsto h(\pre\varphi S)$; it is the \emph{grouping} of $h$
by $\varphi$, and we also call the map $\varphi$ a grouping of the elements of $V$ into the
elements of $L$.

The elements of the label sets of the examples are capital letters and the bulk sites are small
letters. A set of letters is written as a word, so $ABC=\{A,B,C\}$ and $acef=\{a,c,e,f\}$, and a
single letter $X$ in the argument of a table stands for $\{X\}$. The minimum of a real function
over a finite nonempty set is its least value. We write $\eta(x)=-x\log x$ for $x>0$ and
$\eta(0)=0$, with the natural logarithm. For a complex matrix $M$, $M^*$ is its conjugate
transpose.

\subsection{The graph model}\label{sec:graphmodel}

\begin{definition}\label{def:cut}
Let $V$ be a finite set and $w\colon V\times V\to\R$. For $W\subseteq V$, the \emph{cut weight} of
$W$ is
\[
\cut_w(W)=\sum_{u\in W}\ \sum_{v\in V\setminus W}w(u,v).
\]
\end{definition}

\begin{definition}\label{def:graph}
Let $L$ be a set. A \emph{boundary graph} with label set $L$ is a triple $(V,w,\bd)$ of a finite set
$V$, a function $w\colon V\times V\to\R$ with $w(u,v)=w(v,u)$ and $w(u,v)\ge0$ for all
$u,v\in V$, and an injective map $\bd\colon L\to V$.
\end{definition}

\begin{definition}\label{def:mincut-table}
Let $L$ be a set. A table $t$ on $L$ is a \emph{min-cut table} if there is a boundary graph
$(V,w,\bd)$ with label set $L$ such that for every $S\in\pset L$ the number $t(S)$ is the least
element of the set
\[
\{\cut_w(W) : W\subseteq V\text{ and, for every }a\in L,\ \bd a\in W\text{ if and only if }a\in S\}.
\]
\end{definition}

\begin{definition}\label{def:hei}
Let $L$ be a set. A function $\mathcal F\colon\Tab L\to\R$ is a \emph{holographic entropy inequality}
on $L$ if $\mathcal F$ is $\R$-linear and $\mathcal F(t)\ge0$ for every min-cut table $t$ on $L$. A
table $t$ on $L$ \emph{satisfies every holographic entropy inequality} on $L$ if $\mathcal F(t)\ge0$
for every holographic entropy inequality $\mathcal F$ on $L$.
\end{definition}

No label is distinguished in these definitions. When $L$ has $n+1$ elements we also call a
holographic entropy inequality on $L$ an \emph{$n$-party} holographic entropy inequality, one of the
labels playing the role of the purifier.

\begin{definition}\label{def:gen}
Let $V$ and $L$ be finite sets, $w\colon(V\ds L)\times(V\ds L)\to\R$ and $h\colon\pset V\to\R$. The
\emph{boundary table} of $w$ and $h$ is the table $\gen wh$ on $L$ given by
\[
\gen wh(S)=\min_{W\subseteq V}\bigl(\cut_w(W\ds S)+h(W)\bigr)\qquad(S\subseteq L).
\]
\end{definition}

In \cref{def:gen} the elements of $V$ are the bulk sites and the elements of $L$ the labels; the
set $W\ds S$ is a subset of $V\ds L$, and no hypothesis on $w$ is made.

\begin{definition}\label{def:mutual}
Let $L$ be a set and $t$ a table on $L$. For $X,Y,Z\in\pset L$, the \emph{mutual information} and
the \emph{tripartite information} of $t$ are
\[
\MI tXY=t(X)+t(Y)-t(X\cup Y),
\]
\[
\TI tXYZ=t(X)+t(Y)+t(Z)-t(X\cup Y)-t(X\cup Z)-t(Y\cup Z)+t(X\cup Y\cup Z).
\]
\end{definition}

The sign of $\TI tXYZ$ is the usual one, so monogamy of mutual information for pairwise disjoint
$X$, $Y$, $Z$ is the inequality $\TI tXYZ\le0$.

\subsection{Entropies}\label{sec:entropies}

\begin{definition}\label{def:entropy}
Let $\kappa$ be a finite set, $q\in\N$, $\psi\colon\nset q^{\kappa}\to\C$ and $K\subseteq\kappa$.
\begin{enumerate}[label=(\alph*)]
\item For $u\in\nset q^K$ and $v\in\nset q^{\kappa\setminus K}$, $\glue_K(u,v)\in\nset q^{\kappa}$
is the function equal to $u$ on $K$ and to $v$ on $\kappa\setminus K$.
\item The \emph{reshape} $\reshape_K(\psi)$ is the matrix with rows indexed by $\nset q^K$, columns
indexed by $\nset q^{\kappa\setminus K}$ and entries
$\reshape_K(\psi)_{u,v}=\psi(\glue_K(u,v))$.
\item The \emph{entropy} of $\psi$ on $K$ is
\[
\ent K\psi=\sum_{j\in\nset q^K}\eta(\lambda_j),
\]
where $(\lambda_j)_{j\in\nset q^K}$ are the eigenvalues, listed with multiplicity, of the
Hermitian matrix $\reshape_K(\psi)\reshape_K(\psi)^*$.
\end{enumerate}
\end{definition}

No normalisation of $\psi$ is assumed in \cref{def:entropy}. The vectors $\psi$ to which it is
applied below are the amplitudes of states of $\card\kappa$ systems of dimension $q$, the system
$r\in\kappa$ being placed at a bulk site or a label by a placement map $p$, and the entropy of a set
$U$ of sites or labels is $\ent{\pre pU}\psi$. The vectors $\stfive$, $\stfour$ and $\stbdy$ of
\cref{def:five,def:four} are unit vectors by \cref{lem:unit}.

\begin{definition}\label{def:amps}
Let $n,q\in\N$.
\begin{enumerate}[label=(\alph*)]
\item For $y\in\nset q^{\nset n}$, $\ghzA(y)=1/\sqrt q$ if $y_i=y_j$ for all $i,j\in\nset n$, and
$\ghzA(y)=0$ otherwise.
\item For $y\in(\Zq3)^{\nset4}$, $\mdsA(y)=1/3$ if $y_2=y_0+y_1$ and $y_3=y_0+2y_1$ in $\Zq3$,
and $\mdsA(y)=0$ otherwise.
\end{enumerate}
\end{definition}

\Cref{def:amps}(a) defines a function $\ghzA$ for all $n,q\in\N$, the degenerate cases $n=0$ and
$q=0$ included. Below it is used only with $q\in\{2,3\}$ and $n\in\{3,4,5,6\}$, and for such $n$ and
$q$ it is the amplitude vector of the GHZ state of $n$ systems of dimension $q$.

\subsection{The five-party example}\label{sec:fiveexample}

\begin{definition}\label{def:five}
\begin{enumerate}[label=(\alph*)]
\item The bulk sites are $\Vfive=\{a,b,c,d,e,f,g\}$ and the labels are
$\Lfive=\{A,B,C,D,E,F\}$. The map $\sitefive\colon\Lfive\to\Vfive$ sends $A,B,C,D,E,F$ to
$a,b,c,d,e,f$ in this order.
\item The words $J_0,\dots,J_{18}$ of length $4$ over $\Vfive$ are
\[
\begin{aligned}
&J_0=acef,\ J_1=abcd,\ J_2=abce,\ J_3=abde,\ J_4=abcf,\ J_5=acdf,\ J_6=bcef,\ J_7=adef,\\
&J_8=cdef,\ J_9=acdg,\ J_{10}=abeg,\ J_{11}=bceg,\ J_{12}=bdeg,\ J_{13}=cdfg,\ J_{14}=befg,\\
&J_{15}=J_{16}=J_{17}=J_{18}=defg,
\end{aligned}
\]
and the placement $\plfive\colon\nset{19}\times\nset4\to\Vfive$ sends $(j,s)$ to the $s$-th letter
of $J_j$.
\item The bulk state is $\stfive\colon(\Zq3)^{\nset{19}\times\nset4}\to\C$,
\[
\stfive(x)=\prod_{j\in\nset{19}}f_j\bigl(x(j,\cdot)\bigr),\qquad f_0=\ghzA,\quad f_j=\mdsA\ (j\ne0),
\]
where $x(j,\cdot)\in(\Zq3)^{\nset4}$ is $s\mapsto x(j,s)$ and $\ghzA$ is taken with $n=4$ and
$q=3$.
\item The bulk table is $\hfive\colon\pset{\Vfive}\to\R$,
$\hfive(U)=\ent{\pre\plfive U}\stfive/\log3$.
\item The weight $\wfive\colon(\Vfive\ds\Lfive)\times(\Vfive\ds\Lfive)\to\R$ is given, for
$x,y\in\Vfive$ and $X,Y\in\Lfive$, by
\[
\wfive(\inl x,\inr X)=\wfive(\inr X,\inl x)=\begin{cases}40&\text{if }x=\sitefive(X),\\
0&\text{otherwise},\end{cases}
\]
$\wfive(\inl x,\inl y)=1/10$ if $x=g$ and $y\ne g$ or if $x\ne g$ and $y=g$, and
$\wfive(\inl x,\inl y)=0$ otherwise, and $\wfive(\inr X,\inr Y)=0$.
\item The boundary table is $\Hfive=\gen{\wfive}{\hfive}$, a table on $\Lfive$.
\item For a table $t$ on $\Lfive$,
\[
\begin{aligned}
\lfive(t)&=2t(ABC)+t(ABD)+t(ABE)+t(ACD)+t(ADE)+t(BCE)+t(BDE),\\
\rfive(t)&=t(AB)+t(AC)+t(AD)+t(BC)+t(BE)+t(DE)+t(ABCD)+t(ABCE)+t(ABDE).
\end{aligned}
\]
\end{enumerate}
\end{definition}

Thus $\stfive$ is the tensor product of the GHZ state of four qutrits placed at $a,c,e,f$ and of
eighteen copies of the four-qutrit state $\frac13\sum_{x,y\in\Zq3}\lvert x,y,x+y,x+2y\rangle$, the
copy $j$ placed at the letters of $J_j$ in order, and the graph of $\wfive$ joins each site
$x\in\{a,\dots,f\}$ to its label with weight $40$ and to $g$ with weight $1/10$.

\subsection{The four-party example}\label{sec:fourexample}

\begin{definition}\label{def:four}
\begin{enumerate}[label=(\alph*)]
\item The bulk sites are $\Vfour=\{a,b,c,d,e\}$ and the labels are $\Lfour=\{A,B,C,D,E\}$. The
map $\sitefour\colon\Lfour\to\Vfour$ sends $A,B,C,D,E$ to $a,b,c,d,e$ in this order.
\item The placement $\plfour\colon(\nset5\times\nset5)\ds(\nset3\times\nset3)\to\Vfour$ sends
$\inl(j,s)$ to the $s$-th letter of $abcde$ and $\inr(j,s)$ to the $s$-th letter of $abc$.
\item The bulk state is $\stfour\colon(\Zq2)^{(\nset5\times\nset5)\ds(\nset3\times\nset3)}\to\C$,
\[
\stfour(x)=\prod_{j\in\nset5}\ghzA\bigl(x(\inl(j,\cdot))\bigr)\cdot
\prod_{j\in\nset3}\ghzA\bigl(x(\inr(j,\cdot))\bigr),
\]
with $\ghzA$ taken with $q=2$ and $n=5$, respectively $n=3$.
\item The bulk table is $\hfour\colon\pset{\Vfour}\to\R$,
$\hfour(U)=\ent{\pre\plfour U}\stfour/\log2$.
\item The weight $\wfour\colon(\Vfour\ds\Lfour)\times(\Vfour\ds\Lfour)\to\R$ is given, for
$x\in\Vfour$ and $X\in\Lfour$, by
\[
\wfour(\inl x,\inr X)=\wfour(\inr X,\inl x)=\begin{cases}13/4&\text{if }x=\sitefour(X)\text{ and
}X=A,\\10&\text{if }x=\sitefour(X)\text{ and }X\ne A,\\0&\text{otherwise},\end{cases}
\]
and $\wfour(u,v)=0$ for all other pairs $(u,v)$, that is, when $u$ and $v$ are both sites or both
labels.
\item The boundary table is $\Hfour=\gen{\wfour}{\hfour}$, a table on $\Lfour$.
\item The boundary placement
$\plbdy\colon\nset5\ds\bigl((\nset{19}\times\nset4)\ds(\nset{12}\times\nset3)\bigr)\to\Lfour$ sends
$\inl s$ to the $s$-th letter of $ABCDE$, $\inr(\inl(j,s))$ to the $s$-th letter of $BCDE$ and
$\inr(\inr(j,s))$ to the $s$-th letter of $ABC$.
\item The boundary state is
$\stbdy\colon(\Zq2)^{\nset5\ds((\nset{19}\times\nset4)\ds(\nset{12}\times\nset3))}\to\C$,
\[
\stbdy(x)=\ghzA\bigl(x\circ\inl\bigr)\cdot\prod_{j\in\nset{19}}\ghzA\bigl(x(\inr(\inl(j,\cdot)))\bigr)
\cdot\prod_{j\in\nset{12}}\ghzA\bigl(x(\inr(\inr(j,\cdot)))\bigr),
\]
with $\ghzA$ taken with $q=2$ and $n=5$, $4$ and $3$ respectively.
\item For a table $t$ on $\Lfour$,
\[
\begin{aligned}
\ineqL(t)={}&4\bigl(\MI tBC+\MI tBD+\MI tBE+\MI tCD+\MI tCE+\MI tDE\bigr)\\
&+\bigl(\MI tAB+\MI tAC+\MI tAD+\MI tAE\bigr)\\
&-7\bigl(\TI tBCD+\TI tBCE+\TI tBDE+\TI tCDE\bigr).
\end{aligned}
\]
\end{enumerate}
\end{definition}

Thus $\stfour$ is the tensor product of five copies of the GHZ state of five qubits placed at
$a,b,c,d,e$ and three copies of the GHZ state of three qubits placed at $a,b,c$, and $\stbdy$ is
the tensor product of one GHZ state of five qubits placed at $A,B,C,D,E$, nineteen copies of the
GHZ state of four qubits placed at $B,C,D,E$ and twelve copies of the GHZ state of three qubits
placed at $A,B,C$. In $\ineqL$ the letters stand for singletons, the first sum runs over the six
pairs of elements of $BCDE$, the second over its four elements and the third over its four
three-element subsets.

\section{Objects of the proofs}\label{sec:objects}

This section defines the objects on which the proofs of \cref{thm:five,thm:four} are built:
indicator functions and push-forwards of weights, normal-form tables and star tables, states
supported uniformly on a subgroup, the codes of the three states of \cref{def:five,def:four}, the integer formulas
for their entropy tables, and the maps that merge two of the seven sites of the five-party
example. All further definitions are made where they are used.

\subsection{Cuts, normal forms and stars}\label{sec:objects-cuts}

\begin{definition}\label{def:ind-sep}
Let $V$ be a finite set and $W\subseteq V$. For $u,v\in V$,
\[
\ind_W(u)=\iv{u\in W},\qquad
\sepr_W(u,v)=\begin{cases}0&\text{if }u\in W\text{ if and only if }v\in W,\\1&\text{otherwise}.
\end{cases}
\]
\end{definition}

\begin{definition}\label{def:push}
Let $V$ and $V'$ be finite sets, $\pi\colon V\to V'$ and $w\colon V\times V\to\R$. The
\emph{push-forward} of $w$ along $\pi$ is $\push\pi w\colon V'\times V'\to\R$,
\[
\push\pi w(x,y)=\sum_{u\in V,\ \pi(u)=x}\ \sum_{v\in V,\ \pi(v)=y}w(u,v).
\]
\end{definition}

\begin{definition}\label{def:normal-table}
Let $L$ and $X$ be finite sets and $w\colon(L\ds X)\times(L\ds X)\to\R$. The table $\mincut_w$ on
$L$ is
\[
\mincut_w(S)=\min_{J\subseteq X}\cut_w(S\ds J)\qquad(S\subseteq L).
\]
\end{definition}

In \cref{def:normal-table} the labels come first in $L\ds X$, while in \cref{def:gen} the bulk
sites come first in $V\ds L$.

\begin{definition}\label{def:star}
\begin{enumerate}[label=(\alph*)]
\item Let $L$ be a finite set and $c\colon L\to\R$. The \emph{star weight} of $c$ is the function
$\starW_c$ on $(L\ds\{\ast\})\times(L\ds\{\ast\})$ with
$\starW_c(\inl a,\inr\ast)=\starW_c(\inr\ast,\inl a)=c(a)$ for $a\in L$, and
$\starW_c(\inl a,\inl b)=\starW_c(\inr\ast,\inr\ast)=0$ for $a,b\in L$.
\item For $w\in\N^{\nset6}$ and $T\subseteq\nset6$, the \emph{star table} is
\[
\starT_w(T)=\min\Bigl(\sum_{k\in T}w_k,\ \sum_{k\in\nset6\setminus T}w_k\Bigr)\in\N.
\]
\item For a finite list $\mathcal C=((m_1,w_1),\dots,(m_r,w_r))$ of elements of
$\N\times\N^{\nset6}$ and $T\subseteq\nset6$,
\[
\sds_{\mathcal C}(T)=\sum_{i=1}^r m_i\,\starT_{w_i}(T)\in\N.
\]
\end{enumerate}
\end{definition}

\subsection{States supported uniformly on a subgroup}\label{sec:objects-codes}

\begin{definition}\label{def:codestate}
Let $\kappa$ be a finite set, $q\ge1$, $P$ a property of elements of $(\Zq q)^{\kappa}$, $C=\{x\in
(\Zq q)^{\kappa}:P(x)\}$, $\alpha\in\R$ and $K\subseteq\kappa$.
\begin{enumerate}[label=(\alph*)]
\item The \emph{code state} $\cs P\alpha\colon(\Zq q)^{\kappa}\to\C$ is $\cs P\alpha(x)=\alpha$ if
$x\in C$ and $\cs P\alpha(x)=0$ otherwise.
\item The matrix $\ci PK$, with rows indexed by $(\Zq q)^K$ and columns indexed by
$(\Zq q)^{\kappa\setminus K}$, has the entries $(\ci PK)_{u,v}=\iv{\glue_K(u,v)\in C}$.
\item The two counts are
\[
\cin PK=\card{\{u\in(\Zq q)^K:\glue_K(u,0)\in C\}},\qquad
\cout PK=\card{\{v\in(\Zq q)^{\kappa\setminus K}:\glue_K(0,v)\in C\}}.
\]
\end{enumerate}
\end{definition}

\begin{definition}\label{def:codes}
Let $n,q\in\N$.
\begin{enumerate}[label=(\alph*)]
\item $y\in\nset q^{\nset n}$ satisfies $\ghzC(y)$ if $y_a=y_b$ for all $a,b\in\nset n$.
\item $y\in(\Zq3)^{\nset4}$ satisfies $\mdsC(y)$ if $y_2=y_0+y_1$ and $y_3=y_0+2y_1$.
\end{enumerate}
\end{definition}

\begin{definition}\label{def:code5}
For $j\in\nset{19}$, $y\in(\Zq3)^{\nset4}$ satisfies $\cfive j(y)$ if $j=0$ implies $\ghzC(y)$ and
$j\ne0$ implies $\mdsC(y)$. An element $x\in(\Zq3)^{\nset{19}\times\nset4}$ satisfies $\Pfive(x)$ if
$\cfive j(x(j,\cdot))$ holds for every $j\in\nset{19}$. We put
$\afive=(\sqrt3)^{-1}(1/3)^{18}$.
\end{definition}

\begin{definition}\label{def:code4}
\begin{enumerate}[label=(\alph*)]
\item For $a,n,b,m\in\N$, an element $x\in(\Zq2)^{(\nset a\times\nset n)\ds(\nset b\times\nset m)}$
satisfies $\GP anbm(x)$ if $\ghzC(x(\inl(j,\cdot)))$ holds for every $j\in\nset a$ and
$\ghzC(x(\inr(j,\cdot)))$ holds for every $j\in\nset b$.
\item $\Pfour=\GP5533$ and $\afour=((\sqrt2)^{-1})^8$.
\item $\Ptail=\GP{19}4{12}3$. An element
$x\in(\Zq2)^{\nset5\ds((\nset{19}\times\nset4)\ds(\nset{12}\times\nset3))}$ satisfies $\Pbdy(x)$ if
$\ghzC(x\circ\inl)$ holds, $\ghzC(x(\inr(\inl(j,\cdot))))$ holds for every $j\in\nset{19}$ and
$\ghzC(x(\inr(\inr(j,\cdot))))$ holds for every $j\in\nset{12}$. We put
$\abdy=((\sqrt2)^{-1})^{32}$.
\end{enumerate}
\end{definition}

\subsection{Integer formulas for the entropy tables}\label{sec:objects-integer}

\begin{definition}\label{def:expo}
Let $n\in\N$ and $K'\subseteq\nset n$.
\begin{enumerate}[label=(\alph*)]
\item $\eG{K'}=\iv{K'=\emptyset}$ and $\spl{K'}=\iv{K'\ne\emptyset\text{ and }\nset n\setminus
K'\ne\emptyset}$.
\item For $j\in\nset{19}$ and $K'\subseteq\nset4$, $\efive j{K'}=\eG{K'}$ if $j=0$, and
$\efive j{K'}=2-\min(\card{K'},2)$ if $j\ne0$.
\end{enumerate}
\end{definition}

\begin{definition}\label{def:h5nat}
For $U\subseteq\Vfive$ and $j\in\nset{19}$ let $\regs jU=\{s\in\nset4:\plfive(j,s)\in U\}$. For
$j\in\nset{19}$ and $k\in\N$ let
\[
\lent jk=\begin{cases}\iv{0<k<4}&\text{if }j=0,\\\min(k,4\tm k)&\text{if }j\ne0,\end{cases}
\]
and for $U\subseteq\Vfive$ let
\[
\hN(U)=\sum_{j\in\nset{19}}\lent j{\card{\regs jU}}\in\N.
\]
\end{definition}

\begin{definition}\label{def:g4}
For $U\subseteq\Vfour$ let $\regs{abcde}U=\{s\in\nset5:\text{the }s\text{-th letter of }abcde\text{ lies in
}U\}$ and $\regs{abc}U=\{s\in\nset3:\text{the }s\text{-th letter of }abc\text{ lies in }U\}$, and let
\[
\gfour(U)=5\,\spl{\regs{abcde}U}+3\,\spl{\regs{abc}U}\in\N.
\]
For $S\subseteq\Lfour$ let $\regs{ABCDE}S$, $\regs{BCDE}S$ and $\regs{ABC}S$ be the sets of
$s\in\nset5$, $s\in\nset4$ and $s\in\nset3$ such that the $s$-th letter of $ABCDE$, $BCDE$ and
$ABC$ respectively lies in $S$, and let
\[
\gbdy(S)=\spl{\regs{ABCDE}S}+19\,\spl{\regs{BCDE}S}+12\,\spl{\regs{ABC}S}\in\N.
\]
\end{definition}

\subsection{Merging two sites}\label{sec:objects-merge}

\begin{definition}\label{def:merge}
\begin{enumerate}[label=(\alph*)]
\item The map $\idx\colon\Vfive\to\nset7$ sends $a,b,c,d,e,f,g$ to $0,1,\dots,6$ in this order, and
$\ofidx\colon\nset7\to\Vfive$ sends $k$ to the $k$-th letter of $abcdefg$.
\item For $p\in\nset7$ the map $\sabove p\colon\nset6\to\nset7$ is $\sabove p(k)=k$ if $k<p$ and
$\sabove p(k)=k+1$ if $k\ge p$.
\item For $x,y\in\Vfive$ the map $\mrg xy\colon\Vfive\to\nset6$ is defined as follows. For
$v\in\Vfive$ let $u=\idx(x)$ if $v=y$ and $u=\idx(v)$ if $v\ne y$; then $\mrg xy(v)$ is the residue
modulo $6$ of $u$ if $u<\idx(y)$ and of $u\tm1$ if $u\ge\idx(y)$.
\item For $y\in\Vfive$ the map $\mrep y\colon\nset6\to\Vfive$ is
$\mrep y(k)=\ofidx(\sabove{\idx(y)}(k))$.
\item For $x,y\in\Vfive$ the \emph{merged table} is the table $\mtab xy$ on $\nset6$ given by
$\mtab xy(T)=\hfive(\pre{\mrg xy}T)$.
\end{enumerate}
\end{definition}

\section{Min-cut tables}\label{sec:mincut}

This section studies the min-cut tables of \cref{def:mincut-table}. It shows that every min-cut
table on a finite label set $L$ is a normal-form table $\mincut_w$ of \cref{def:normal-table}
(\cref{prop:normal-form}), and that the min-cut tables on $L$ contain the zero table and are
closed under nonnegative multiples, sums and groupings of the labels (\cref{prop:closure}). The
tables of stars are min-cut tables (\cref{lem:star}), hence so are the normalised sums of star
tables of \cref{def:star} (\cref{cor:star-sums}). The normal form is used in the proof by
contraction of \cref{sec:contraction}; the closure under groupings and the star sums are used in
\cref{sec:five} to show that every grouping of the bulk table of the five-party example is a
min-cut table. \Cref{sec:mincut-boundary} compares boundary tables with min-cut tables.

\subsection{Cut weights and push-forwards}\label{sec:mincut-cuts}

\begin{lemma}\label{lem:cut-algebra}
Let $V$ be a finite set, $w\colon V\times V\to\R$ and $W\subseteq V$.
\begin{enumerate}[label=(\alph*)]
\item $\displaystyle\cut_w(W)=\sum_{u\in V}\sum_{v\in V}w(u,v)\,\ind_W(u)\bigl(1-\ind_W(v)\bigr)$.
\item For an arbitrary set $V$, a finite subset $W$ of $V$ and $u,v\in V$, with $\ind_W$ and
$\sepr_W$ given by the formulas of \cref{def:ind-sep},
$\sepr_W(u,v)=\ind_W(u)\bigl(1-\ind_W(v)\bigr)+\ind_W(v)\bigl(1-\ind_W(u)\bigr)$.
\item If $w(u,v)=w(v,u)$ for all $u,v\in V$, then
$\displaystyle 2\cut_w(W)=\sum_{u\in V}\sum_{v\in V}w(u,v)\sepr_W(u,v)$.
\item For $w_1,w_2\colon V\times V\to\R$ and $c\in\R$,
$\cut_{w_1+w_2}(W)=\cut_{w_1}(W)+\cut_{w_2}(W)$ and $\cut_{cw}(W)=c\cut_w(W)$.
\end{enumerate}
\end{lemma}

\begin{proof}
For every $f\colon V\to\R$ we have
\[
\sum_{v\in V}f(v)\bigl(1-\ind_W(v)\bigr)=\sum_{v\in V\setminus W}f(v),\qquad
\sum_{u\in V}\ind_W(u)f(u)=\sum_{u\in W}f(u),\tag{$\dagger$}
\]
since we may split each sum over $V$ into the sums over $W$ and over $V\setminus W$, and the
terms over $W$ in the first sum and over $V\setminus W$ in the second sum vanish while the other
terms are $f(v)$ and $f(u)$.

(a) For fixed $u$, the inner sum is
$\sum_{v}w(u,v)\ind_W(u)(1-\ind_W(v))=\ind_W(u)\sum_{v\in V\setminus W}w(u,v)$ by the first
identity of $(\dagger)$ applied to $f=w(u,\cdot)$. Summing over $u$ and applying
the second identity of $(\dagger)$ to $f(u)=\sum_{v\in V\setminus W}w(u,v)$ gives
$\sum_{u\in W}\sum_{v\in V\setminus W}w(u,v)=\cut_w(W)$.

(b) We distinguish the four cases $u\in W$ or $u\notin W$, and $v\in W$ or $v\notin W$. If both
lie in $W$ or both lie outside, both sides are $0$; if exactly one of them lies in $W$, both sides
are $1$.

(c) By (b), the right-hand side is the sum of
$\sum_u\sum_vw(u,v)\ind_W(u)(1-\ind_W(v))$, which is $\cut_w(W)$ by (a), and of
$\sum_u\sum_vw(u,v)\ind_W(v)(1-\ind_W(u))$. In the second sum we exchange the order of summation
and use $w(u,v)=w(v,u)$; it becomes $\sum_v\sum_uw(v,u)\ind_W(v)(1-\ind_W(u))$, which is again
$\cut_w(W)$ by (a). Hence the right-hand side is $2\cut_w(W)$.

(d) Both identities follow from \cref{def:cut} by linearity of finite sums.
\end{proof}

\begin{lemma}\label{lem:push}
Let $V$ and $V'$ be finite sets, $\pi\colon V\to V'$ and $w\colon V\times V\to\R$.
\begin{enumerate}[label=(\alph*)]
\item For an arbitrary set $V'$ in place of the finite set $V'$, with $\push\pi w$ given by the
formula of \cref{def:push}: if $w(u,v)=w(v,u)$ for all $u,v\in V$, then
$\push\pi w(x,y)=\push\pi w(y,x)$ for all $x,y\in V'$.
\item For an arbitrary set $V'$ in place of the finite set $V'$, with $\push\pi w$ given by the
formula of \cref{def:push}: if $w(u,v)\ge0$ for all $u,v\in V$, then $\push\pi w(x,y)\ge0$ for
all $x,y\in V'$.
\item For every $c\colon V'\times V'\to\R$,
$\displaystyle\sum_{x\in V'}\sum_{y\in V'}\push\pi w(x,y)\,c(x,y)=\sum_{u\in V}\sum_{v\in V}
w(u,v)\,c\bigl(\pi(u),\pi(v)\bigr)$.
\item For every $W'\subseteq V'$, $\cut_{\push\pi w}(W')=\cut_w(\pre\pi{W'})$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By \cref{def:push}, $\push\pi w(x,y)$ is the sum of $w(u,v)$ over $u\in\pre\pi{\{x\}}$ and
$v\in\pre\pi{\{y\}}$. Exchanging the two sums and replacing $w(u,v)$ by $w(v,u)$ gives the sum of
$w(v,u)$ over $v\in\pre\pi{\{y\}}$ and $u\in\pre\pi{\{x\}}$, which is $\push\pi w(y,x)$.

(b) Each term of the double sum defining $\push\pi w(x,y)$ is nonnegative.

(c) Inserting \cref{def:push} and distributing $c(x,y)$, the left-hand side is the sum over
$x,y\in V'$, $u\in\pre\pi{\{x\}}$ and $v\in\pre\pi{\{y\}}$ of $w(u,v)c(x,y)$, and in each term
$c(x,y)=c(\pi(u),\pi(v))$. We exchange the sums over $y$ and over $u$; the sum over $y\in V'$ of
the sums over $v\in\pre\pi{\{y\}}$ is the sum over $v\in V$, because the fibres of $\pi$ partition
$V$; in the same way the sum over $x\in V'$ of the sums over $u\in\pre\pi{\{x\}}$ is the sum over
$u\in V$.

(d) For $u\in V$ we have $\ind_{\pre\pi{W'}}(u)=\ind_{W'}(\pi(u))$. By \cref{lem:cut-algebra}(a)
for $\push\pi w$ and $W'$, then (c) with
$c(x,y)=\ind_{W'}(x)(1-\ind_{W'}(y))$, then this identity and \cref{lem:cut-algebra}(a) for $w$
and $\pre\pi{W'}$,
\[
\cut_{\push\pi w}(W')=\sum_{u,v\in V}w(u,v)\,\ind_{W'}(\pi(u))\bigl(1-\ind_{W'}(\pi(v))\bigr)
=\cut_w(\pre\pi{W'}).\qedhere
\]
\end{proof}

\subsection{The normal form}\label{sec:mincut-normal}

\begin{lemma}\label{lem:normal}
Let $L$ and $X$ be finite sets, $w\colon(L\ds X)\times(L\ds X)\to\R$ and $S\subseteq L$.
\begin{enumerate}[label=(\alph*)]
\item $\mincut_w(S)\le\cut_w(S\ds J)$ for every $J\subseteq X$, and there is $J\subseteq X$ with
$\cut_w(S\ds J)=\mincut_w(S)$.
\item For an arbitrary set $L$, a finite set $X$, a finite subset $S$ of $L$ and a finite subset
$W$ of $L\ds X$ such that $\inl a\in W$ if and only if $a\in S$ for every $a\in L$, we have
$S\ds\{x\in X:\inr x\in W\}=W$.
\item $\mincut_w(S)$ is the least element of the set
\[
\{\cut_w(W):W\subseteq L\ds X\text{ and, for every }a\in L,\ \inl a\in W\text{ if and only if }
a\in S\}.
\]
\item If $w(u,v)=w(v,u)$ and $w(u,v)\ge0$ for all $u,v\in L\ds X$, then $(L\ds X,w,\inl)$ is a
boundary graph with label set $L$, and $\mincut_w$ is a min-cut table on $L$.
\item Let $A$ be a finite nonempty set, $f\colon A\to\R$ and $a\in\R$. If $a\le f(y)$ for every
$y\in A$ and $f(y_0)=a$ for some $y_0\in A$, then $\min_{y\in A}f(y)=a$.
\end{enumerate}
\end{lemma}

In (c) no hypothesis on $w$ is made. Clause (e) is used throughout to compute a minimum: one
exhibits a lower bound and an element at which it is attained.

\begin{proof}
(a) The minimum over the finite nonempty set $\pset X$ is at most each of its values and is
attained at some element.

(b) An element of $L\ds X$ is $\inl a$ with $a\in L$ or $\inr x$ with $x\in X$. The element
$\inl a$ lies in the left-hand side if and only if $a\in S$, which by hypothesis holds if and only
if $\inl a\in W$. The element $\inr x$ lies in the left-hand side if and only if $\inr x\in W$.

(c) The set $S\ds J$, for the set $J$ of (a) at which the minimum is attained, satisfies
$\inl a\in S\ds J$ if and only if $a\in S$, and its cut weight is $\mincut_w(S)$; so
$\mincut_w(S)$ belongs to the set. Conversely let $W$ be a subset of $L\ds X$ with the stated
property and $J=\{x\in X:\inr x\in W\}$. By (a), $\mincut_w(S)\le\cut_w(S\ds J)$, and
$S\ds J=W$ by (b); so $\mincut_w(S)\le\cut_w(W)$.

(d) The map $\inl\colon L\to L\ds X$ is injective, so $(L\ds X,w,\inl)$ is a boundary graph by
\cref{def:graph}. For this graph and every $S\in\pset L$, the set of \cref{def:mincut-table} is
the set of (c), with least element $\mincut_w(S)$.

(e) The minimum is at most $f(y_0)=a$, and it is at least $a$ because it is one of the values
$f(y)$, all of which are at least $a$.
\end{proof}

\begin{proposition}\label{prop:normal-form}
Let $L$ be a finite set and $t$ a min-cut table on $L$. There are a finite set $X$ and a function
$w\colon(L\ds X)\times(L\ds X)\to\R$ with $w(u,v)=w(v,u)$ and $w(u,v)\ge0$ for all
$u,v\in L\ds X$, such that $t=\mincut_w$.
\end{proposition}

\begin{proof}
Let $(V,w_G,\bd)$ be a boundary graph with label set $L$ that realises $t$ as in
\cref{def:mincut-table}. Define the relabelling map $r\colon V\to L\ds V$ by $r(v)=\inl a$ if
$v=\bd a$ for some $a\in L$, and $r(v)=\inr v$ if $v$ is not in the image of $\bd$. Since $\bd$
is injective, the label $a$ with $\bd a=v$ is unique when it exists, so $r$ is well defined, and
\[
r(\bd a)=\inl a\quad(a\in L),\qquad r(v)=\inr v\quad(v\notin\bd(L)).
\]
Put $X=V$ and $w=\push r{w_G}$, a function on $(L\ds V)\times(L\ds V)$. By
\cref{lem:push}(a),(b), $w$ is symmetric and nonnegative. Fix $S\subseteq L$; we show
$t(S)=\mincut_w(S)$.

First, $t(S)\le\mincut_w(S)$. It suffices that $t(S)\le\cut_w(S\ds J)$ for every $J\subseteq V$.
By \cref{lem:push}(d), $\cut_w(S\ds J)=\cut_{w_G}(\pre r{S\ds J})$. For $a\in L$ we have
$\bd a\in\pre r{S\ds J}$ if and only if $\inl a=r(\bd a)\in S\ds J$, that is, if and only if
$a\in S$. So $\pre r{S\ds J}$ is one of the sets of \cref{def:mincut-table} for $S$, and its cut
weight is at least the least element $t(S)$.

Second, $\mincut_w(S)\le t(S)$. Since $t(S)$ is the least element of the set of
\cref{def:mincut-table}, it belongs to that set: there is $W\subseteq V$ with $\bd a\in W$ if and
only if $a\in S$ for every $a\in L$, and $\cut_{w_G}(W)=t(S)$. We claim $\pre r{S\ds W}=W$, where
$W$ is regarded as a subset of $X=V$. If $v=\bd a$, then $r(v)=\inl a$ lies in $S\ds W$ if and
only if $a\in S$, that is, if and only if $v\in W$. If $v$ is not in the image of $\bd$, then
$r(v)=\inr v$ lies in $S\ds W$ if and only if $v\in W$. By \cref{lem:normal}(a) and
\cref{lem:push}(d),
\[
\mincut_w(S)\le\cut_w(S\ds W)=\cut_{w_G}(\pre r{S\ds W})=\cut_{w_G}(W)=t(S).\qedhere
\]
\end{proof}

\subsection{Closure properties}\label{sec:mincut-closure}

\begin{proposition}\label{prop:closure}
Let $L$ be a finite set.
\begin{enumerate}[label=(\alph*)]
\item The zero table is a min-cut table on $L$.
\item If $t$ is a min-cut table on $L$ and $c\in\R$ with $c\ge0$, then $ct$ is a min-cut table on
$L$.
\item If $t_1$ and $t_2$ are min-cut tables on $L$, then $t_1+t_2$ is a min-cut table on $L$.
\item If $t$ is a min-cut table on $L$, $L'$ is a finite set and $\tau\colon L\to L'$ is a map,
then the table $S'\mapsto t(\pre\tau{S'})$ on $L'$ is a min-cut table on $L'$.
\end{enumerate}
\end{proposition}

\begin{proof}
In each case we write the table as $\mincut_{w'}$ for a finite set $X'$ and a symmetric
nonnegative $w'$ on $M\ds X'$, where $M$ is the label set of the table, that is, $M=L$ in (a) to
(c) and $M=L'$ in (d), and conclude by \cref{lem:normal}(d).

(a) Take $X'=\emptyset$ and $w'=0$. Every cut weight of $w'$ is $0$, so $\mincut_0(S)=0$ for every
$S$ by \cref{lem:normal}(e), with the lower bound $0$ attained at $J=\emptyset$.

(b) By \cref{prop:normal-form}, $t=\mincut_w$ with $w$ symmetric and nonnegative on $L\ds X$. We
show $c\mincut_w=\mincut_{cw}$ by \cref{lem:normal}(e). For every $J\subseteq X$,
\cref{lem:cut-algebra}(d), \cref{lem:normal}(a) and $c\ge0$ give
$\cut_{cw}(S\ds J)=c\cut_w(S\ds J)\ge c\mincut_w(S)$; and for the set $J$ of
\cref{lem:normal}(a) at which $\cut_w(S\ds J)=\mincut_w(S)$ we get
$\cut_{cw}(S\ds J)=c\mincut_w(S)$. The function $cw$ is symmetric, and nonnegative since $c\ge0$.

(c) By \cref{prop:normal-form}, $t_k=\mincut_{w_k}$ with $w_k$ symmetric and nonnegative on
$L\ds X_k$, for $k=1,2$. Let $\iota_1\colon L\ds X_1\to L\ds(X_1\ds X_2)$ be the identity on $L$
and $\inl$ on $X_1$, that is $\iota_1(\inl a)=\inl a$ and $\iota_1(\inr x)=\inr(\inl x)$, and
define $\iota_2$ in the same way with $\inr$ in place of $\inl$. Put
$w=\push{\iota_1}{w_1}+\push{\iota_2}{w_2}$ on $L\ds(X_1\ds X_2)$; it glues the two graphs along
the common labels. For $S\subseteq L$ and $J\subseteq X_1\ds X_2$ let
$J_1=\{x\in X_1:\inl x\in J\}$ and $J_2=\{x\in X_2:\inr x\in J\}$. Then
$\pre{\iota_1}{S\ds J}=S\ds J_1$ and $\pre{\iota_2}{S\ds J}=S\ds J_2$, by checking the elements
$\inl a$ and $\inr x$ separately. By \cref{lem:cut-algebra}(d) and \cref{lem:push}(d),
\[
\cut_w(S\ds J)=\cut_{w_1}(S\ds J_1)+\cut_{w_2}(S\ds J_2)\ge\mincut_{w_1}(S)+\mincut_{w_2}(S),
\]
the inequality by \cref{lem:normal}(a). Take $J_k^\ast\subseteq X_k$ with
$\cut_{w_k}(S\ds J_k^\ast)=\mincut_{w_k}(S)$ (\cref{lem:normal}(a)) and $J=J_1^\ast\ds J_2^\ast$;
then $J_1=J_1^\ast$ and $J_2=J_2^\ast$, and equality holds. By \cref{lem:normal}(e),
$t_1+t_2=\mincut_w$. The function $w$ is symmetric and nonnegative by \cref{lem:push}(a),(b).

(d) By \cref{prop:normal-form}, $t=\mincut_w$ with $w$ symmetric and nonnegative on $L\ds X$. Let
$\tau\ds\mathrm{id}\colon L\ds X\to L'\ds X$ be $\tau$ on $L$ and the identity on $X$, and put
$w'=\push{(\tau\ds\mathrm{id})}w$. For $S'\subseteq L'$ and $J\subseteq X$ the preimage of
$S'\ds J$ under $\tau\ds\mathrm{id}$ is $\pre\tau{S'}\ds J$, again by checking $\inl a$ and
$\inr x$ separately. By \cref{lem:push}(d), $\cut_{w'}(S'\ds J)=\cut_w(\pre\tau{S'}\ds J)$ for
every $J\subseteq X$, so the two minima over $J$ in \cref{def:normal-table} are minima of the
same function, and $\mincut_w(\pre\tau{S'})=\mincut_{w'}(S')$. The function $w'$ is symmetric and
nonnegative by \cref{lem:push}(a),(b).
\end{proof}

\subsection{Stars}\label{sec:mincut-stars}

\begin{lemma}\label{lem:star}
Let $L$ be a finite set and $c\colon L\to\R$ with $c(a)\ge0$ for every $a\in L$. The table
\[
S\mapsto\min\Bigl(\sum_{a\in S}c(a),\ \sum_{a\in L\setminus S}c(a)\Bigr)
\]
on $L$ is a min-cut table on $L$.
\end{lemma}

\begin{proof}
We use the star weight $\starW_c$ on $L\ds\{\ast\}$ of \cref{def:star}(a). First, for
$S\subseteq L$ and $J\subseteq\{\ast\}$,
\[
\cut_{\starW_c}(S\ds J)=\bigl(1-\ind_J(\ast)\bigr)\sum_{a\in S}c(a)+\ind_J(\ast)\sum_{a\in
L\setminus S}c(a).\tag{$\ast$}
\]
Indeed, by \cref{lem:cut-algebra}(a) the cut weight is the sum over pairs $(u,v)$ of elements of
$L\ds\{\ast\}$ of $\starW_c(u,v)\ind_{S\ds J}(u)(1-\ind_{S\ds J}(v))$. We have
$\ind_{S\ds J}(\inl a)=\ind_S(a)$ and $\ind_{S\ds J}(\inr\ast)=\ind_J(\ast)$, and $\starW_c(u,v)=0$ unless $(u,v)$ is
$(\inl a,\inr\ast)$ or $(\inr\ast,\inl a)$ for some $a\in L$, where it is $c(a)$. The sum is therefore
\[
\sum_{a\in L}c(a)\ind_S(a)\bigl(1-\ind_J(\ast)\bigr)+\sum_{a\in L}c(a)\ind_J(\ast)\bigl(1-\ind_S(a)
\bigr),
\]
and the identities $(\dagger)$ of the proof of \cref{lem:cut-algebra} turn the two sums over $L$ into the sums over $S$ and over
$L\setminus S$.

The function $\starW_c$ is symmetric by \cref{def:star}(a), and nonnegative since $c\ge0$. By
\cref{lem:normal}(d) it suffices to show that $\mincut_{\starW_c}(S)$ is the minimum $m(S)$ of the
two sums in the statement, which we do by \cref{lem:normal}(e). Since $\ind_J(\ast)$ is $0$ or
$1$, the right-hand side of $(\ast)$ is one of the two sums, hence at least
$m(S)$. If $\sum_{a\in S}c(a)\le\sum_{a\in L\setminus S}c(a)$, then $J=\emptyset$ gives
$\cut_{\starW_c}(S\ds J)=\sum_{a\in S}c(a)=m(S)$; otherwise $J=\{\ast\}$ gives
$\sum_{a\in L\setminus S}c(a)=m(S)$.
\end{proof}

\begin{corollary}\label{cor:star-sums}
For every finite list $\mathcal C$ of elements of $\N\times\N^{\nset6}$ and every real number
$D\ge0$, the table $T\mapsto\sds_{\mathcal C}(T)/D$ on $\nset6$ is a min-cut table on $\nset6$.
\end{corollary}

Here $\sds_{\mathcal C}(T)$ is regarded as a real number, and $x/0=0$ as fixed in
\cref{sec:conventions}; \cref{sec:five} applies the corollary with $D>0$.

\begin{proof}
By induction on the list $\mathcal C$. For the empty list, $\sds_{\mathcal C}(T)=0$ and
$0/D=0$ for every $T$, so the table is the zero table, a min-cut table by
\cref{prop:closure}(a). For a list $(m,w)$ followed by a list $\mathcal C$, \cref{def:star}(c)
gives, for every $T\subseteq\nset6$,
\[
\frac{\sds_{(m,w),\mathcal C}(T)}{D}=\frac mD\,\starT_w(T)+\frac{\sds_{\mathcal C}(T)}{D},
\]
which holds also for $D=0$, both sides being $0$. The table $T\mapsto\starT_w(T)$ is a min-cut
table on $\nset6$ by \cref{lem:star} with $L=\nset6$ and $c(k)=w_k\ge0$, since by
\cref{def:star}(b) the real number $\starT_w(T)$ is the minimum of the real numbers
$\sum_{k\in T}w_k$ and $\sum_{k\in\nset6\setminus T}w_k$. Since $m/D\ge0$, the table
$T\mapsto(m/D)\starT_w(T)$ is a min-cut table by \cref{prop:closure}(b), the table
$T\mapsto\sds_{\mathcal C}(T)/D$ is one by the induction hypothesis, and their sum is one by
\cref{prop:closure}(c).
\end{proof}

\subsection{Boundary tables}\label{sec:mincut-boundary}

The following corollary compares the boundary tables of \cref{def:gen} with min-cut tables. In (c)
the set of sites is a second copy of the label set: for a finite set $L$ we take $V=L$ in
\cref{def:gen}, so that the vertices are the elements $\inl x$ (the site $x$) and $\inr x$ (the
label $x$) of $L\ds L$.

\begin{corollary}\label{cor:gen-basic}
\begin{enumerate}[label=(\alph*)]
\item Let $V$ and $L$ be finite sets, $w\colon(V\ds L)\times(V\ds L)\to\R$ with $w(u,v)=w(v,u)$
and $w(u,v)\ge0$ for all $u,v$, and $h\colon\pset V\to\R$ with $h(\emptyset)=0$, $h(W)\ge0$ and
$h(V\setminus W)=h(W)$ for every $W\subseteq V$. Then $\gen wh(\emptyset)=0$, $\gen wh(L)=0$ and
$\gen wh(L\setminus S)=\gen wh(S)$ for every $S\subseteq L$.
\item Let $V$, $L$ and $w$ be as in (a). Then the boundary table $\gen w0$ of $w$ and the zero
function $0$ on $\pset V$ is a min-cut table on $L$.
\item Let $L$ be a finite set, $h\colon\pset L\to\R$ and $M=1+2\sum_{W\subseteq L}\abs{h(W)}$, and
let $w_M\colon(L\ds L)\times(L\ds L)\to\R$ be given by $w_M(\inl x,\inr y)=w_M(\inr x,\inl y)=M$ if
$x=y$ and $0$ if $x\ne y$, and $w_M(u,v)=0$ when $u$ and $v$ both lie in $\inl(L)$ or both lie in
$\inr(L)$. Then $w_M(u,v)=w_M(v,u)$ and $w_M(u,v)\ge0$ for all $u,v$, and, with $V=L$ in
\cref{def:gen}, $\gen{w_M}h(S)=h(S)$ for every $S\subseteq L$.
\item For every $W\subseteq\Vfive$, $\hfive(\emptyset)=0$, $\hfive(W)\ge0$ and
$\hfive(\Vfive\setminus W)=\hfive(W)$; for every $W\subseteq\Vfour$, $\hfour(\emptyset)=0$,
$\hfour(W)\ge0$ and $\hfour(\Vfour\setminus W)=\hfour(W)$. Moreover $\Hfive(\emptyset)=\Hfive(\Lfive)=0$
and $\Hfive(\Lfive\setminus S)=\Hfive(S)$ for every $S\subseteq\Lfive$, and
$\Hfour(\emptyset)=\Hfour(\Lfour)=0$ and $\Hfour(\Lfour\setminus S)=\Hfour(S)$ for every
$S\subseteq\Lfour$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) Let $S\subseteq L$ and $W\subseteq V$. The complement of $W\ds S$ in $V\ds L$ is
$(V\setminus W)\ds(L\setminus S)$, and $\cut_w$ takes the same value on a set and on its
complement, by the symmetry of $w$ and \cref{def:cut}, as in the proof of \cref{cor:mincut-basic}.
Hence
$\cut_w((V\setminus W)\ds(L\setminus S))+h(V\setminus W)=\cut_w(W\ds S)+h(W)$, and the minimum
over $W$ gives $\gen wh(L\setminus S)\le\gen wh(S)$; applied to $L\setminus S$ this gives
equality. For $S=\emptyset$ the set $W=\emptyset$ gives the value $\cut_w(\emptyset)+h(\emptyset)=0$,
and every value $\cut_w(W\ds\emptyset)+h(W)$ is nonnegative since $w\ge0$ and $h\ge0$; so
$\gen wh(\emptyset)=0$, and $\gen wh(L)=\gen wh(L\setminus\emptyset)=\gen wh(\emptyset)=0$.

(b) The triple $(V\ds L,w,\inr)$ is a boundary graph with label set $L$ (\cref{def:graph}). Let
$S\subseteq L$. A set $X\subseteq V\ds L$ contains $\inr a$ if and only if $a\in S$, for every
$a\in L$, exactly when $X=W\ds S$ with $W=\{v\in V:\inl v\in X\}$. So the set of
\cref{def:mincut-table} is the set of the numbers $\cut_w(W\ds S)$, $W\subseteq V$, and its least
element is $\min_W(\cut_w(W\ds S)+0)=\gen w0(S)$.

(c) Symmetry and nonnegativity hold case by case, since $M\ge1$. Let $S\subseteq L$. Every edge of
positive weight joins $\inl x$ to $\inr x$, and both or neither of them lie in $S\ds S$, so
$\cut_{w_M}(S\ds S)=0$ and the value at $W=S$ is $h(S)$. Let $W\ne S$, and let $x$ lie in exactly
one of $W$ and $S$. Then exactly one of $\inl x$ and $\inr x$ lies in $W\ds S$, and since all
weights are nonnegative, $\cut_{w_M}(W\ds S)\ge M$. As $2\sum_{W'}\abs{h(W')}\ge\abs{h(W)}+\abs{h(S)}$,
\[
\cut_{w_M}(W\ds S)+h(W)\ge1+\abs{h(W)}+\abs{h(S)}+h(W)\ge1+\abs{h(S)}>h(S).
\]
Hence the minimum is $h(S)$.

(d) By \cref{prop:bulk5}(d), $\hfive=\hN$, a function with values in $\N$, and $\hN(\emptyset)=0$
and $\hN(\Vfive\setminus W)=\hN(W)$ for the $128$ sets $W$ is a finite verification from
\cref{def:h5nat}. By \cref{prop:bulk4}(c), $\hfour=\gfour$, and the same two facts for $\gfour$ on
the $32$ sets $W\subseteq\Vfour$ are a finite verification from \cref{def:g4}. The statements on
$\Hfive$ and $\Hfour$ then follow from (a), with \cref{lem:weights5,lem:weights4} and
\cref{def:five}(f), \cref{def:four}(f).
\end{proof}

\section{Proof by contraction and two valid inequalities}\label{sec:contraction}

This section proves that a linear inequality between values of tables holds for every min-cut
table when it admits a contraction map compatible with the labels (\cref{thm:contraction}), and
derives from it a special case (\cref{lem:contraction-bits}) in which the map is given by a
function $\theta\colon\N\to\N$ and both hypotheses are finite computations on natural numbers. It then obtains subadditivity and
monogamy of mutual information for min-cut tables (\cref{cor:sa-mmi}), and from them the
validity of the four-party inequality $\ineqL$ of \cref{def:four}(i)
(\cref{prop:ineq4-valid}), which is \cref{thm:four}(a). The validity of the five-party
inequality $\lfive\ge\rfive$ of \cref{def:five}(g) is proved by a contraction map on $\{0,1\}^7$
(\cref{prop:ineq5-valid}); this is \cref{thm:five}(b). We identify the Boolean values false and
true with $0$ and $1$.

\subsection{The contraction criterion}\label{sec:contraction-criterion}

\begin{theorem}\label{thm:contraction}
Let $L$ be a finite set, $l,r\in\N$, $I_0,\dots,I_{l-1}$ and $I'_0,\dots,I'_{r-1}$ subsets of $L$,
$(c_i)_{i\in\nset l}\in\N^{\nset l}$, $(c'_j)_{j\in\nset r}\in\N^{\nset r}$ and
$f\colon\{0,1\}^{\nset l}\to\{0,1\}^{\nset r}$. For $p\in L$ let
$\chi(p)=(\iv{p\in I_i})_{i\in\nset l}$ and $\chi'(p)=(\iv{p\in I'_j})_{j\in\nset r}$. Suppose
that
\begin{enumerate}[label=(\roman*)]
\item $f(\chi(p))=\chi'(p)$ for every $p\in L$, and
\item for all $x,x'\in\{0,1\}^{\nset l}$,
\[
\sum_{j\in\nset r}c'_j\,\iv{f(x)_j\ne f(x')_j}\le\sum_{i\in\nset l}c_i\,\iv{x_i\ne x'_i}.
\]
\end{enumerate}
Then every min-cut table $t$ on $L$ satisfies
\[
\sum_{j\in\nset r}c'_j\,t(I'_j)\le\sum_{i\in\nset l}c_i\,t(I_i).
\]
\end{theorem}

Hypothesis (ii) is required for all pairs of elements of $\{0,1\}^{\nset l}$, not only for those
that occur as $\chi(p)$.

\begin{proof}
By \cref{prop:normal-form}, $t=\mincut_w$ for a finite set $X$ and a symmetric nonnegative $w$
on $L\ds X$. For $i\in\nset l$, \cref{lem:normal}(c) gives a set $W_i\subseteq L\ds X$ such that
$\inl p\in W_i$ if and only if $p\in I_i$, for every $p\in L$, and $\cut_w(W_i)=\mincut_w(I_i)=
t(I_i)$. Label each $v\in L\ds X$ by $x(v)=(\iv{v\in W_i})_{i\in\nset l}\in\{0,1\}^{\nset l}$,
and for $j\in\nset r$ let $W'_j=\{v\in L\ds X:f(x(v))_j=1\}$.

For every $p\in L$ we have $\inl p\in W'_j$ if and only if $p\in I'_j$: the choice of the sets $W_i$ gives
$x(\inl p)=\chi(p)$, so by (i) we have $\inl p\in W'_j$ if and only if $\chi'(p)_j=1$, that is, if
and only if $p\in I'_j$. From the definitions of $W_i$, $W'_j$ and \cref{def:ind-sep},
\[
\sepr_{W'_j}(u,v)=\iv{f(x(u))_j\ne f(x(v))_j},\qquad\sepr_{W_i}(u,v)=\iv{x(u)_i\ne x(v)_i}
\qquad(u,v\in L\ds X).
\]
For any finite index set $\Lambda$, real coefficients $(e_k)_{k\in\Lambda}$ and functions
$s_k\colon(L\ds X)\times(L\ds X)\to\R$, exchanging finite sums gives
\[
\sum_{k\in\Lambda}e_k\sum_{u}\sum_{v}w(u,v)s_k(u,v)=\sum_u\sum_vw(u,v)\sum_{k\in\Lambda}e_k
s_k(u,v).
\]
Using this and \cref{lem:cut-algebra}(c) for each $W'_j$ and each $W_i$ we obtain
\[
\begin{aligned}
2\sum_{j\in\nset r}c'_j\cut_w(W'_j)&=\sum_u\sum_vw(u,v)\sum_{j\in\nset r}c'_j\,
\iv{f(x(u))_j\ne f(x(v))_j},\\
2\sum_{i\in\nset l}c_i\cut_w(W_i)&=\sum_u\sum_vw(u,v)\sum_{i\in\nset l}c_i\,\iv{x(u)_i\ne x(v)_i}.
\end{aligned}
\]
Hypothesis (ii) at $(x(u),x(v))$, read in $\R$, bounds the inner sum of the first line by the
inner sum of the second, and $w(u,v)\ge0$; so the first right-hand side is at most the second,
term by term. Since $W'_j\subseteq L\ds X$ satisfies the condition of \cref{lem:normal}(c) for $S=I'_j$, the number $\cut_w(W'_j)$ belongs to the set of \cref{lem:normal}(c), and as $c'_j\ge0$, \cref{lem:normal}(c) gives
$c'_jt(I'_j)=c'_j\mincut_w(I'_j)\le c'_j\cut_w(W'_j)$. Combining,
\[
\sum_jc'_jt(I'_j)\le\sum_jc'_j\cut_w(W'_j)\le\sum_ic_i\cut_w(W_i)=\sum_ic_it(I_i).\qedhere
\]
\end{proof}

To apply \cref{thm:contraction} with $l=7$ and $r=9$ the two hypotheses are written as finite
computations on natural numbers. For $n\in\N$ and $k\in\N$ let $\mathrm{bit}_k(n)\in\{0,1\}$ be
the $k$-th binary digit of $n$, that is, $\lfloor n/2^k\rfloor$ modulo $2$, and let $n\oplus n'$
be the bitwise exclusive or of $n,n'\in\N$, so that
$\mathrm{bit}_k(n\oplus n')=1$ if and only if $\mathrm{bit}_k(n)\ne\mathrm{bit}_k(n')$.

\begin{definition}\label{def:bits}
\begin{enumerate}[label=(\alph*)]
\item For $\varphi\colon\N\to\{0,1\}$ and $n\in\N$, $\mathrm{allBelow}(\varphi,n)\in\{0,1\}$ is
defined by $\mathrm{allBelow}(\varphi,0)=1$ and $\mathrm{allBelow}(\varphi,n+1)=\varphi(n)\wedge
\mathrm{allBelow}(\varphi,n)$.
\item For $\varphi\colon\N\to\{0,1\}$ and $n\in\N$, $\mathrm{bits}(\varphi,n)\in\N$ is defined by
$\mathrm{bits}(\varphi,0)=0$ and $\mathrm{bits}(\varphi,n+1)=2\,\mathrm{bits}(\varphi_+,n)+
\varphi(0)$, where $\varphi_+(m)=\varphi(m+1)$.
\item For $l\in\N$ and $x\in\{0,1\}^{\nset l}$, $\enc(x)=\mathrm{bits}(\varphi_x,l)$, where
$\varphi_x(m)=x_m$ for $m<l$ and $\varphi_x(m)=0$ for $m\ge l$.
\item For $c\colon\N\to\N$ and $z,n\in\N$, $\mathrm{wsum}_c(z,n)\in\N$ is defined by
$\mathrm{wsum}_c(z,0)=0$ and $\mathrm{wsum}_c(z,n+1)=\mathrm{wsum}_c(z,n)+c(n)\,
\mathrm{bit}_n(z)$.
\end{enumerate}
\end{definition}

The facts about these functions that are used are proved in the proof of
\cref{lem:contraction-bits}.

\begin{lemma}\label{lem:contraction-bits}
Let $L$ be a finite set, $l,r\in\N$, $I_0,\dots,I_{l-1}$ and $I'_0,\dots,I'_{r-1}$ subsets of $L$,
and $c,c',\theta\colon\N\to\N$. For $p\in L$ let $\chi(p)=(\iv{p\in I_i})_{i\in\nset l}$. Suppose
that
\begin{enumerate}[label=(\roman*)]
\item for every $p\in L$ and every $j\in\nset r$,
$\mathrm{bit}_j\bigl(\theta(\enc(\chi(p)))\bigr)=\iv{p\in I'_j}$, and
\item $\mathrm{allBelow}(\varphi,2^l)=1$, where for $m\in\N$, $\varphi(m)=
\mathrm{allBelow}(\varphi_m,2^l)$ and $\varphi_m(m')=\iv{\mathrm{wsum}_{c'}(\theta(m)\oplus
\theta(m'),r)\le\mathrm{wsum}_c(m\oplus m',l)}$.
\end{enumerate}
Then every min-cut table $t$ on $L$ satisfies
\[
\sum_{j\in\nset r}c'(j)\,t(I'_j)\le\sum_{i\in\nset l}c(i)\,t(I_i).
\]
\end{lemma}

\begin{proof}
We use five facts about \cref{def:bits}; (1), (2) and (5) are proved by induction on $n$, in (2)
for all $\varphi$ at once, and (3), (4) follow from (2).
\begin{enumerate}[label=(\arabic*)]
\item If $\mathrm{allBelow}(\varphi,n)=1$, then $\varphi(m)=1$ for every $m<n$. For $n=0$ there
is nothing to show; $\mathrm{allBelow}(\varphi,n+1)=1$ means $\varphi(n)=1$ and
$\mathrm{allBelow}(\varphi,n)=1$, and $m<n+1$ means $m<n$ or $m=n$.
\item $\mathrm{bit}_m(\mathrm{bits}(\varphi,n))=1$ if and only if $m<n$ and $\varphi(m)=1$. For
$n=0$ both sides are false. For $n+1$, the number $2\,\mathrm{bits}(\varphi_+,n)+\varphi(0)$ has
digit $0$ equal to $\varphi(0)$ and digit $m+1$ equal to digit $m$ of
$\mathrm{bits}(\varphi_+,n)$, which by induction is $1$ if and only if $m<n$ and
$\varphi(m+1)=1$.
\item $\mathrm{bits}(\varphi,n)<2^n$, since by (2) all its binary digits of index at least $n$
are $0$.
\item By (2) and (3), $\mathrm{bit}_i(\enc(x))=x_i$ for $i\in\nset l$, and $\enc(x)<2^l$.
\item For $\lambda\colon\N\to\N$ and $m,m',n\in\N$,
\[
\sum_{k\in\nset n}\lambda(k)\,\iv{\mathrm{bit}_k(m)\ne\mathrm{bit}_k(m')}=
\mathrm{wsum}_\lambda(m\oplus m',n).
\]
For $n=0$ both sides are $0$. Passing from $n$ to $n+1$ adds $\lambda(n)\iv{\mathrm{bit}_n(m)\ne
\mathrm{bit}_n(m')}$ on the left and $\lambda(n)\mathrm{bit}_n(m\oplus m')$ on the right, and
these are equal.
\end{enumerate}
We apply \cref{thm:contraction} with the coefficients $c_i=c(i)$ for $i\in\nset l$ and
$c'_j=c'(j)$ for $j\in\nset r$, and the map
$f(x)_j=\mathrm{bit}_j(\theta(\enc(x)))$. Hypothesis (i) of \cref{thm:contraction} is
hypothesis (i). For hypothesis (ii) of \cref{thm:contraction}, let $x,x'\in\{0,1\}^{\nset l}$.
By (5) with $\lambda=c'$, $m=\theta(\enc(x))$, $m'=\theta(\enc(x'))$ and $n=r$,
\[
\sum_{j\in\nset r}c'(j)\,\iv{f(x)_j\ne f(x')_j}=\mathrm{wsum}_{c'}\bigl(\theta(\enc(x))\oplus
\theta(\enc(x')),r\bigr),
\]
and by (5) with $\lambda=c$, $m=\enc(x)$, $m'=\enc(x')$, $n=l$, together with (4),
\[
\sum_{i\in\nset l}c(i)\,\iv{x_i\ne x'_i}=\mathrm{wsum}_c\bigl(\enc(x)\oplus\enc(x'),l\bigr).
\]
Since $\enc(x)<2^l$ by (4), fact (1) applied to hypothesis (ii) gives
$\mathrm{allBelow}(\varphi_{\enc(x)},2^l)=1$, and since $\enc(x')<2^l$, fact (1) again gives
$\varphi_{\enc(x)}(\enc(x'))=1$, which is the inequality between the two right-hand sides.
\Cref{thm:contraction} now gives the conclusion.
\end{proof}

\subsection{Subadditivity and monogamy of mutual information}\label{sec:contraction-sa-mmi}

\begin{corollary}\label{cor:sa-mmi}
Let $L$ be a finite set and $t$ a min-cut table on $L$.
\begin{enumerate}[label=(\alph*)]
\item For all $X,Y\subseteq L$, $t(X\cup Y)\le t(X)+t(Y)$.
\item For all pairwise disjoint $X,Y,Z\subseteq L$,
\[
t(X)+t(Y)+t(Z)+t(X\cup Y\cup Z)\le t(X\cup Y)+t(Y\cup Z)+t(X\cup Z).
\]
\end{enumerate}
\end{corollary}

In the notation of \cref{def:mutual}, (a) says $\MI tXY\ge0$, and (b) says $\TI tXYZ\le0$.

\begin{proof}
(a) We apply \cref{thm:contraction} with $l=2$, $r=1$, $I_0=X$, $I_1=Y$, $I'_0=X\cup Y$, all
coefficients equal to $1$, and $f(x)_0=x_0\vee x_1$. Hypothesis (i): for $p\in L$,
$f(\chi(p))_0=\iv{p\in X}\vee\iv{p\in Y}=\iv{p\in X\cup Y}$, in each of the four cases of
membership of $p$ in $X$ and in $Y$. Hypothesis (ii) is a finite statement about the $16$ pairs
$(x,x')$; it holds because if $x_0\vee x_1\ne x'_0\vee x'_1$ then $x\ne x'$, so the left-hand
side, which is at most $1$, is at most the number of $i$ with $x_i\ne x'_i$. The conclusion is
$t(X\cup Y)\le t(X)+t(Y)$.

(b) We apply \cref{thm:contraction} with $l=3$, $r=4$,
$(I_0,I_1,I_2)=(X\cup Y,Y\cup Z,X\cup Z)$, $(I'_0,I'_1,I'_2,I'_3)=(X,Y,Z,X\cup Y\cup Z)$, all
coefficients equal to $1$, and the map $f\colon\{0,1\}^{\nset3}\to\{0,1\}^{\nset4}$,
\[
f(x)=\bigl(x_0\wedge x_2\wedge\neg x_1,\ x_0\wedge x_1\wedge\neg x_2,\ x_1\wedge x_2\wedge\neg x_0,
\ x_0\vee x_1\vee x_2\bigr).
\]
Hypothesis (i): since $X,Y,Z$ are pairwise disjoint, a label $p$ lies in at most one of them.
If $p\in X$, then $\chi(p)=(1,0,1)$ and $f(\chi(p))=(1,0,0,1)$; if $p\in Y$, then
$\chi(p)=(1,1,0)$ and $f(\chi(p))=(0,1,0,1)$; if $p\in Z$, then $\chi(p)=(0,1,1)$ and
$f(\chi(p))=(0,0,1,1)$; if $p$ lies in none of them, then $\chi(p)=(0,0,0)$ and
$f(\chi(p))=(0,0,0,0)$. In each case $f(\chi(p))=\chi'(p)$. This is the only use of the
disjointness. Hypothesis (ii) is a finite statement about the $64$ pairs $(x,x')$, which says
that $f$ does not increase the Hamming distance. The values of $f$ are
\[
f(0,0,0)=(0,0,0,0),\quad f(1,1,1)=(0,0,0,1),\quad f(x)=(0,0,0,1)\text{ if }x_0+x_1+x_2=1,
\]
\[
f(1,1,0)=(0,1,0,1),\qquad f(1,0,1)=(1,0,0,1),\qquad f(0,1,1)=(0,0,1,1).
\]
A reader can redo this check by sorting $x$ by $k=x_0+x_1+x_2$. The vectors with $k=1$ and the
vector with $k=3$ have the same image $(0,0,0,1)$. Two distinct vectors with $k=2$ have distance
$2$, and so have their images. A vector with $k=2$ and a vector with $k\in\{1,3\}$ have distance
at least $1$, and their images have distance $1$. The vector $(0,0,0)$ has distance $k$ from a
vector with $k$ entries $1$, and the images have distance $1$, $2$, $1$ for $k=1,2,3$. The
conclusion of
\cref{thm:contraction} is the inequality of (b), the set $X\cup Y\cup Z$ being $(X\cup Y)\cup Z$.
\end{proof}

\subsection{The two inequalities}\label{sec:contraction-ineqs}

\begin{proposition}\label{prop:ineq4-valid}
The function $\ineqL$ of \cref{def:four}(i) is a holographic entropy inequality on $\Lfour$.
\end{proposition}

\begin{proof}
The function $\ineqL$ is $\R$-linear, since each mutual information and each tripartite
information of \cref{def:mutual} is a linear combination of values of $t$. Let $t$ be a min-cut
table on $\Lfour$. By \cref{def:four}(i),
\[
\ineqL(t)=4\sum_{\{X,Y\}}\MI tXY+\sum_{X\in BCDE}\MI tAX+7\sum_{\{X,Y,Z\}}\bigl(-\TI tXYZ\bigr),
\]
the first sum running over the six two-element subsets of $BCDE$ and the last over its four
three-element subsets. Each of the ten mutual informations is nonnegative by
\cref{cor:sa-mmi}(a) applied to two singletons, and each of the four terms $-\TI tXYZ$ is
nonnegative by \cref{cor:sa-mmi}(b) applied to three distinct singletons, which are pairwise
disjoint. Hence $\ineqL(t)\ge0$.
\end{proof}

Thus $\ineqL$ is a nonnegative combination of ten instances of subadditivity and four instances
of monogamy of mutual information; \cref{prop:ineq4-valid} makes no claim that it is a facet
inequality.

\needspace{8\baselineskip}
\begin{proposition}\label{prop:ineq5-valid}
The function $t\mapsto\lfive(t)-\rfive(t)$, with $\lfive$ and $\rfive$ as in
\cref{def:five}(g), is a holographic entropy inequality on $\Lfive$.
\end{proposition}

\begin{proof}
The function is $\R$-linear, since $\lfive$ and $\rfive$ are linear combinations of values of
$t$. For nonnegativity we apply \cref{lem:contraction-bits} with $L=\Lfive$, $l=7$, $r=9$,
\[
\begin{aligned}
(I_0,\dots,I_6)&=(ABC,ABD,ABE,ACD,ADE,BCE,BDE),\\
(I'_0,\dots,I'_8)&=(AB,AC,AD,BC,BE,DE,ABCD,ABCE,ABDE),
\end{aligned}
\]
$c(i)=2$ if $i=0$ and $c(i)=1$ otherwise, $c'(j)=1$ for every $j$, and $\theta(m)$ equal to the
entry of index $m$ of the list of $128$ natural numbers printed in \cref{tab:contraction} for
$m<128$, and $\theta(m)=0$ for $m\ge128$. Thus, for $x\in\{0,1\}^{\nset7}$, bit $i$ of $\enc(x)$
refers to the set $I_i$, and bit $j$ of $\theta(\enc(x))$ to the set $I'_j$.

Hypothesis (i) of \cref{lem:contraction-bits} consists of the $6\times9$ identities
$\mathrm{bit}_j(\theta(\enc(\chi(p))))=\iv{p\in I'_j}$, a finite verification. The codes of the
six labels are $\enc(\chi(A))=31$, $\enc(\chi(B))=103$, $\enc(\chi(C))=41$,
$\enc(\chi(D))=90$, $\enc(\chi(E))=116$ and $\enc(\chi(F))=0$, and the corresponding entries of
\cref{tab:contraction} are
\[
\theta(31)=455,\quad\theta(103)=473,\quad\theta(41)=202,\quad\theta(90)=356,\quad
\theta(116)=432,\quad\theta(0)=0.
\]
For instance $A$ lies in $I_0,\dots,I_4$ and not in $I_5,I_6$, so $\enc(\chi(A))=2^5-1=31$, and
$455=2^0+2^1+2^2+2^6+2^7+2^8$ has the digits $1$ exactly at the indices of
$AB,AC,AD,ABCD,ABCE,ABDE$, the sets $I'_j$ that contain $A$; likewise $473$, $202$, $356$ and
$432$ have the digits $1$ at the indices $0,3,4,6,7,8$, at $1,3,6,7$, at $2,5,6,8$ and at
$4,5,7,8$, the indices of the sets $I'_j$ that contain $B$, $C$, $D$ and $E$ respectively, and
$F$ lies in no $I_i$ and no $I'_j$. Unfolding the recursion of \cref{def:bits}(a) over all $m,m'<128$ and using fact (5) of the proof
of \cref{lem:contraction-bits} with $\lambda=c'$, $n=9$ and with $\lambda=c$, $n=7$,
hypothesis (ii) is the conjunction, over all $m,m'<128$, of the statements that the number of
$j\in\nset9$ with $\mathrm{bit}_j(\theta(m))\ne\mathrm{bit}_j(\theta(m'))$ is at most
$2\iv{\mathrm{bit}_0(m)\ne\mathrm{bit}_0(m')}+\sum_{i=1}^6\iv{\mathrm{bit}_i(m)\ne
\mathrm{bit}_i(m')}$; this is a finite verification over the $128^2=16384$ pairs $(m,m')$ of
the entries of \cref{tab:contraction}.

\Cref{lem:contraction-bits} gives, for every min-cut table $t$ on $\Lfive$,
\[
\sum_{j\in\nset9}t(I'_j)\le2t(ABC)+t(ABD)+t(ABE)+t(ACD)+t(ADE)+t(BCE)+t(BDE),
\]
that is, $\rfive(t)\le\lfive(t)$ by \cref{def:five}(g).
\end{proof}

The inequality $\lfive\ge\rfive$ is used in \cref{sec:five}; its two sides at the boundary table
$\Hfive$ are \cref{thm:five}(c),(d).

\section{Entropies of subgroup states}\label{sec:entropy}

This section computes the entropy $\ent K\psi$ of \cref{def:entropy} for the code states of
\cref{def:codestate} whose support $C$ is a subgroup of $(\Zq q)^{\kappa}$ and whose amplitude
$\alpha$ satisfies $\alpha^2\card C=1$. The matrix
$\rho=\reshape_K(\psi)\reshape_K(\psi)^*$ of such a state satisfies $\rho\rho=\nu\rho$ for
a real number $\nu$ (by \cref{prop:cubic}), so all its nonzero eigenvalues are equal
(\cref{lem:flat}), and its entropy is a difference of logarithms of three cardinalities
(\cref{thm:subgroup-entropy}). When the three cardinalities are powers of $q$ the
entropy divided by $\log q$ is an integer combination of the exponents
(\cref{cor:integer-entropy}); this is the form in which \cref{sec:tables} evaluates the entropy
tables of $\stfive$, $\stfour$ and $\stbdy$.

\subsection{Flat spectra}\label{sec:entropy-flat}

\begin{lemma}\label{lem:flat}
Let $I$ be a finite set and let $\rho$ be an $I\times I$ complex matrix.
\begin{enumerate}[label=(\alph*)]
\item Let $\nu\in\R$ with $\rho\rho=\nu\rho$, let $v\in\C^I$ with $v\ne0$ and let
$\mu\in\R$ with $\rho v=\mu v$. Then $\mu=0$ or $\mu=\nu$.
\item Let $\rho$ be Hermitian, with eigenvalues $(\lambda_i)_{i\in I}$ listed with multiplicity,
and let $\nu\in\R$ with $\rho\rho=\nu\rho$ and $\operatorname{tr}\rho=1$. Then
\[
\sum_{i\in I}\eta(\lambda_i)=-\log\nu.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Applying $\rho$ to $\rho v=\mu v$ gives $(\rho\rho)v=\mu\rho v=\mu^2v$, and the hypothesis
$\rho\rho=\nu\rho$ gives $(\rho\rho)v=\nu\rho v=\nu\mu v$. Hence
$(\mu^2-\nu\mu)v=0$, and since $v\ne0$ the complex number $\mu^2-\nu\mu=\mu(\mu-\nu)$
vanishes. As $\mu$ and $\nu$ are real, $\mu=0$ or $\mu=\nu$.

(b) By the spectral theorem for Hermitian matrices there is an orthonormal basis
$(v_i)_{i\in I}$ of $\C^I$ with $\rho v_i=\lambda_iv_i$, and $\operatorname{tr}\rho=\sum_i\lambda_i$.
Each $v_i$ is nonzero, so by (a) every $\lambda_i$ is $0$ or $\nu$, and
$\sum_i\lambda_i=\operatorname{tr}\rho=1$. In particular some $\lambda_i$ is nonzero, hence equal to
$\nu$; if $m\ge1$ is the number of indices $i$ with $\lambda_i=\nu$, then $m\nu=1$, so
$\nu>0$ and every $\lambda_i$ is nonnegative. For every $i$ we have
$\eta(\lambda_i)=-\lambda_i\log\nu$: if $\lambda_i=0$ both sides vanish, and if
$\lambda_i=\nu$ this is the definition of $\eta(\nu)$. Summing over $i$,
\[
\sum_{i\in I}\eta(\lambda_i)=-\log\nu\sum_{i\in I}\lambda_i=-\log\nu.\qedhere
\]
\end{proof}

\subsection{Gluing and subgroups}\label{sec:entropy-glue}

The map $\glue_K$ of \cref{def:entropy}(a) is given by the same formula for every set $\kappa$,
finite or not, and every finite $K\subseteq\kappa$; the first two parts of the next lemma hold in
this generality, and its last two parts do not use $\glue_K$.

\begin{lemma}\label{lem:glue}
Let $\kappa$ be a set, $q\in\N$ and $K\subseteq\kappa$ finite.
\begin{enumerate}[label=(\alph*)]
\item For all $u,u'\in\nset q^K$ and $v,v'\in\nset q^{\kappa\setminus K}$,
\[
\glue_K(u+u',v+v')=\glue_K(u,v)+\glue_K(u',v'),\qquad
\glue_K(u-u',v-v')=\glue_K(u,v)-\glue_K(u',v').
\]
\item Let $q\ge1$. Then $\glue_K(0,0)=0$. If $x\in\nset q^{\kappa}$ vanishes on $K$, then
$\glue_K(0,x|_{\kappa\setminus K})=x$; if $x$ vanishes on $\kappa\setminus K$, then
$\glue_K(x|_K,0)=x$.
\item Let $q\ge1$ and let $P$ be a property of elements of $\nset q^{\kappa}$ such that $P(0)$
holds and $P(x-y)$ holds whenever $P(x)$ and $P(y)$ hold. For all $x,y\in\nset q^{\kappa}$, if
$P(x)$ and $P(y)$ hold, then $P(x+y)$ holds.
\item Under the hypotheses of (c), for every $x\in\nset q^{\kappa}$ with $P(x)$ and every
$y\in\nset q^{\kappa}$, $P(x+y)$ holds if and only if $P(y)$ holds.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) and (b) are identities of functions on $\kappa$; we compare the values at $i\in\kappa$. If
$i\in K$, the value of $\glue_K(u,v)$ at $i$ is $u(i)$, and if $i\notin K$ it is $v(i)$. Hence at
$i\in K$ both sides of the first identity of (a) take the value $u(i)+u'(i)$, and at $i\notin K$
the value $v(i)+v'(i)$; the second identity is the same with $-$. In (b), $\glue_K(0,0)$ takes the
value $0$ everywhere. If $x$ vanishes on $K$, then $\glue_K(0,x|_{\kappa\setminus K})$ takes the
value $0=x(i)$ at $i\in K$ and $x(i)$ at $i\notin K$; the last statement is symmetric.

(c) By hypothesis $P(0-y)$ holds, since $P(0)$ and $P(y)$ hold, and then $P(x-(0-y))$ holds,
since $P(x)$ and $P(0-y)$ hold. As $x-(0-y)=x+y$, $P(x+y)$ holds.

(d) If $P(y)$ holds, then $P(x+y)$ holds by (c). Conversely, if $P(x+y)$ holds, then
$P((x+y)-x)$ holds by hypothesis, and $(x+y)-x=y$.
\end{proof}

When $P(0)$ holds and $P(x-y)$ holds whenever $P(x)$ and $P(y)$ hold, as in
\cref{lem:glue}(c), we call $C=\{x:P(x)\}$ a \emph{subgroup} of $(\Zq q)^{\kappa}$; the word is
used only in this sense.

\subsection{The cubic identity}\label{sec:entropy-cubic}

\begin{proposition}\label{prop:cubic}
Let $\kappa$ be a finite set, $q\ge1$, $P$ a property of elements of $(\Zq q)^{\kappa}$ such that
$P(0)$ holds and $P(x-y)$ holds whenever $P(x)$ and $P(y)$ hold, $C=\{x:P(x)\}$, and
$K\subseteq\kappa$. Write $M=\ci PK$.
\begin{enumerate}[label=(\alph*)]
\item For all $u\in(\Zq q)^K$ and $v'\in(\Zq q)^{\kappa\setminus K}$,
\[
\begin{aligned}
&\sum_{u''\in(\Zq q)^K}\ \sum_{v\in(\Zq q)^{\kappa\setminus K}}
\iv{\glue_K(u,v)\in C}\,\iv{\glue_K(u'',v)\in C}\,\iv{\glue_K(u'',v')\in C}\\
&\qquad=\cin PK\,\cout PK\,\iv{\glue_K(u,v')\in C}.
\end{aligned}
\]
\item $MM^*M=\cin PK\,\cout PK\,M$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Write $x_0=\glue_K(u,v')$. Suppose first that $x_0\in C$. The map $a\mapsto u+a$ is a
bijection of $(\Zq q)^K$, so we may substitute $u''=u+a$ in the outer sum; for fixed $a$, the map
$b\mapsto v'+b$ is a bijection of $(\Zq q)^{\kappa\setminus K}$, and we substitute $v=v'+b$ in
the inner sum. By \cref{lem:glue}(a),
\[
\begin{gathered}
\glue_K(u,v'+b)=x_0+\glue_K(0,b),\qquad
\glue_K(u+a,v')=x_0+\glue_K(a,0),\\
\glue_K(u+a,v'+b)=x_0+\bigl(\glue_K(a,0)+\glue_K(0,b)\bigr),
\end{gathered}
\]
and since $x_0\in C$, \cref{lem:glue}(d) turns the three factors of the summand into
$\iv{\glue_K(0,b)\in C}$, $\iv{\glue_K(a,0)+\glue_K(0,b)\in C}$ and $\iv{\glue_K(a,0)\in C}$. We
claim that their product is $\iv{\glue_K(a,0)\in C}\,\iv{\glue_K(0,b)\in C}$. If $\glue_K(a,0)$
and $\glue_K(0,b)$ both lie in $C$, then so does their sum, by \cref{lem:glue}(c), and the product
is $1$; if $\glue_K(a,0)\in C$ and $\glue_K(0,b)\notin C$, the first factor is $0$; if
$\glue_K(a,0)\notin C$, the third factor is $0$. Therefore
\[
\sum_{u''}\sum_v(\cdots)=\sum_{a\in(\Zq q)^K}\iv{\glue_K(a,0)\in C}\cdot
\sum_{b\in(\Zq q)^{\kappa\setminus K}}\iv{\glue_K(0,b)\in C}=\cin PK\,\cout PK,
\]
by \cref{def:codestate}(c), which is the right-hand side since $\iv{x_0\in C}=1$.

Suppose now that $x_0\notin C$; then the right-hand side is $0$, and we show that every summand
vanishes. Otherwise $\glue_K(u,v)$, $\glue_K(u'',v)$ and $\glue_K(u'',v')$ all lie in $C$ for some
$u''$ and $v$. By \cref{lem:glue}(a),
\[
x_0=\glue_K\bigl((u-u'')+u'',(v-v)+v'\bigr)=\bigl(\glue_K(u,v)-\glue_K(u'',v)\bigr)+\glue_K(u'',v'),
\]
and the right-hand side lies in $C$ by the closure of $C$ under subtraction and by
\cref{lem:glue}(c), a contradiction.

(b) The entries of $M$ are $0$ and $1$, so $(M^*)_{v,u''}=M_{u'',v}$. The entry of $MM^*M$ at
$(u,v')$ is therefore
\[
\sum_{u''}\Bigl(\sum_vM_{u,v}M_{u'',v}\Bigr)M_{u'',v'}
=\sum_{u''}\sum_v\iv{\glue_K(u,v)\in C}\,\iv{\glue_K(u'',v)\in C}\,\iv{\glue_K(u'',v')\in C},
\]
which by (a) equals $\cin PK\,\cout PK\,M_{u,v'}$.
\end{proof}

\subsection{Entropy of a subgroup state}\label{sec:entropy-subgroup}

\begin{theorem}\label{thm:subgroup-entropy}
Let $\kappa$ be a finite set, $q\ge1$, $P$ a property of elements of $(\Zq q)^{\kappa}$,
$C=\{x:P(x)\}$ and $K\subseteq\kappa$.
\begin{enumerate}[label=(\alph*)]
\item $\cout PK=\card{\{x\in C:x\text{ vanishes on }K\}}$ and
$\cin PK=\card{\{x\in C:x\text{ vanishes on }\kappa\setminus K\}}$.
\item If $P(0)$ holds, then $\cin PK\ge1$ and $\cout PK\ge1$.
\item Suppose that $P(0)$ holds and that $P(x-y)$ holds whenever $P(x)$ and $P(y)$ hold, and let
$\alpha\in\R$ with $\alpha^2\card C=1$. Then
\[
\ent K{\cs P\alpha}=\log\card C-\log\cin PK-\log\cout PK.
\]
\end{enumerate}
\end{theorem}

\begin{proof}
(a) The map $b\mapsto\glue_K(0,b)$ sends $\{b:\glue_K(0,b)\in C\}$ into the set of elements of $C$
that vanish on $K$, since $\glue_K(0,b)$ takes the value $0$ on $K$. The map
$x\mapsto x|_{\kappa\setminus K}$ is inverse to it: the restriction of $\glue_K(0,b)$ to
$\kappa\setminus K$ is $b$, and $\glue_K(0,x|_{\kappa\setminus K})=x$ for every $x$ vanishing on
$K$ by \cref{lem:glue}(b); in particular $x|_{\kappa\setminus K}$ lies in
$\{b:\glue_K(0,b)\in C\}$ when $x\in C$. So the two sets have the same number of elements, which is
the first identity. The second is the same argument with $a\mapsto\glue_K(a,0)$, the restriction
$x\mapsto x|_K$ and the last statement of \cref{lem:glue}(b).

(b) By \cref{lem:glue}(b), $\glue_K(0,0)=0\in C$, so $0$ is counted in both $\cin PK$ and
$\cout PK$.

(c) Write $M=\ci PK$, $R=\reshape_K(\cs P\alpha)$ and $c=\cin PK\,\cout PK$. We proceed in five
steps.

First, $R=\alpha M$: the entry of $R$ at $(u,v)$ is $\cs P\alpha(\glue_K(u,v))$, which is $\alpha$
if $\glue_K(u,v)\in C$ and $0$ otherwise (\cref{def:entropy}(b), \cref{def:codestate}(a),(b)).

Second, $RR^*=\alpha^2MM^*$, because $\alpha$ is real, so $\bar\alpha=\alpha$.

Third, $(RR^*)(RR^*)=\alpha^2c\,RR^*$. Indeed, by \cref{prop:cubic}(b),
$(MM^*)(MM^*)=(MM^*M)M^*=c\,MM^*$, and hence
$(\alpha^2MM^*)(\alpha^2MM^*)=\alpha^4c\,MM^*=\alpha^2c\,(\alpha^2MM^*)$.

Fourth, $\operatorname{tr}(MM^*)=\card C$. Indeed, $(MM^*)_{u,u}=\sum_vM_{u,v}\overline{M_{u,v}}
=\sum_v\iv{\glue_K(u,v)\in C}$, so $\operatorname{tr}(MM^*)$ is the sum of
$\iv{\glue_K(u,v)\in C}$ over all pairs $(u,v)\in(\Zq q)^K\times(\Zq q)^{\kappa\setminus K}$. The map
$(u,v)\mapsto\glue_K(u,v)$ is a bijection from these pairs onto $(\Zq q)^{\kappa}$, with inverse
$x\mapsto(x|_K,x|_{\kappa\setminus K})$, so the sum equals $\sum_{x}\iv{x\in C}=\card C$. Consequently
$\operatorname{tr}(RR^*)=\alpha^2\card C=1$.

Fifth, by the third and fourth steps the Hermitian matrix $RR^*$ satisfies the hypotheses of
\cref{lem:flat}(b) with $\nu=\alpha^2c$, so by \cref{def:entropy}(c)
\[
\ent K{\cs P\alpha}=-\log(\alpha^2c).
\]
The hypothesis $\alpha^2\card C=1$ gives $\alpha^2\ne0$ and $\card C\ne0$, so
$\log\alpha^2+\log\card C=\log1=0$, that is, $\log\alpha^2=-\log\card C$. By (b),
$\cin PK\ne0$ and $\cout PK\ne0$, so
$\log(\alpha^2c)=\log\alpha^2+\log\cin PK+\log\cout PK$. Hence
$\ent K{\cs P\alpha}=\log\card C-\log\cin PK-\log\cout PK$.
\end{proof}

\begin{corollary}\label{cor:integer-entropy}
Let $\kappa$ be a finite set, $q\in\N$ with $q>1$, $P$ a property of elements of
$(\Zq q)^{\kappa}$ such that $P(0)$ holds and $P(x-y)$ holds whenever $P(x)$ and $P(y)$ hold,
$C=\{x:P(x)\}$, $\alpha\in\R$ with $\alpha^2\card C=1$, and $K\subseteq\kappa$. Let
$E_N,E_{\mathrm{in}},E_{\mathrm{out}}\in\N$ with
\[
\card C=q^{E_N},\qquad
\card{\{x\in C:x\text{ vanishes on }\kappa\setminus K\}}=q^{E_{\mathrm{in}}},\qquad
\card{\{x\in C:x\text{ vanishes on }K\}}=q^{E_{\mathrm{out}}}.
\]
Then
\[
\frac{\ent K{\cs P\alpha}}{\log q}=E_N-E_{\mathrm{in}}-E_{\mathrm{out}},
\]
the difference on the right being taken in $\R$.
\end{corollary}

\begin{proof}
Since $q>1$, $\log q>0$. By \cref{thm:subgroup-entropy}(c) and (a), and the three hypotheses on
the cardinalities,
\[
\ent K{\cs P\alpha}=\log q^{E_N}-\log q^{E_{\mathrm{in}}}-\log q^{E_{\mathrm{out}}}
=(E_N-E_{\mathrm{in}}-E_{\mathrm{out}})\log q,
\]
and dividing by $\log q\ne0$ gives the claim.
\end{proof}

\section{The entropy tables of the states of the two examples}\label{sec:tables}

This section evaluates the entropy tables of the three states of \cref{def:five,def:four}. Each
state is a code state $\cs P\alpha$ whose support is a product of block codes, so the three
cardinalities of \cref{cor:integer-entropy} are products over the blocks
(\cref{lem:counting}), and each block contributes a power of $q$ whose exponent is given by
\cref{lem:blocks}. The results are the exact integer formulas $\hfive=\hN$
(\cref{prop:bulk5}), $\hfour=\gfour$ (\cref{prop:bulk4}) and
$\ent{\pre\plbdy S}\stbdy/\log2=\gbdy(S)$ (\cref{prop:bdy}). The first is used in
\cref{lem:b5,prop:merged-stars}, the second in \cref{lem:b4,prop:four-grouping}, and the third in
\cref{cor:realisation}. \Cref{lem:unit} shows that the three states are unit vectors, as used in
\cref{cor:five-exists,cor:four-exists}, and \cref{sec:tables-cgl} compares the four-qutrit factor of
$\stfive$ with an encoding of Cleve, Gottesman and Lo.

For a set $\iota$, $m\in\N$, a set $Z\subseteq\iota\times\nset m$ and $j\in\iota$ we write
$Z_j=\{s\in\nset m:(j,s)\in Z\}$, the \emph{slice} of $Z$ in block $j$.

\subsection{Counting in products}\label{sec:tables-counting}

\begin{lemma}\label{lem:counting}
Let $q\in\N$.
\begin{enumerate}[label=(\alph*)]
\item Let $\iota$ be a finite set, $m\in\N$, and for every $j\in\iota$ let $R_j$ be a property of
elements of $\nset q^{\nset m}$. Then
\[
\card{\{x\in\nset q^{\iota\times\nset m}:R_j(x(j,\cdot))\text{ for every }j\in\iota\}}
=\prod_{j\in\iota}\card{\{y\in\nset q^{\nset m}:R_j(y)\}}.
\]
\item Let $\alpha$ and $\beta$ be finite sets, $R_1$ a property of elements of $\nset q^{\alpha}$
and $R_2$ a property of elements of $\nset q^{\beta}$. Then
\[
\card{\{x\in\nset q^{\alpha\ds\beta}:R_1(x\circ\inl)\text{ and }R_2(x\circ\inr)\}}
=\card{\{y\in\nset q^{\alpha}:R_1(y)\}}\cdot\card{\{z\in\nset q^{\beta}:R_2(z)\}}.
\]
\item Let $q\ge1$, and let $\iota$, $m$ be as in (a), $Q_j$ a property of elements of
$\nset q^{\nset m}$ for every $j\in\iota$, and $Z\subseteq\iota\times\nset m$. Then
\[
\card{\{x:Q_j(x(j,\cdot))\text{ for every }j,\text{ and }x\text{ vanishes on }Z\}}
=\prod_{j\in\iota}\card{\{y\in\nset q^{\nset m}:Q_j(y)\text{ and }y\text{ vanishes on }Z_j\}}.
\]
\item Let $q\ge1$, and let $\alpha$, $\beta$, $R_1$, $R_2$ be as in (b) and
$Z\subseteq\alpha\ds\beta$. Then
\[
\begin{aligned}
&\card{\{x:R_1(x\circ\inl),\ R_2(x\circ\inr)\text{ and }x\text{ vanishes on }Z\}}\\
&\quad=\card{\{y:R_1(y)\text{ and }y\text{ vanishes on }\pre\inl Z\}}\cdot
\card{\{z:R_2(z)\text{ and }z\text{ vanishes on }\pre\inr Z\}}.
\end{aligned}
\]
\item Let $\alpha$ and $\beta$ be finite sets, $f\colon\alpha\to\beta$ and $P$ a property of
elements of $\beta$, and put $B=\{b\in\beta:P(b)\}$. Then $\{s\in\alpha:f(s)\in B\}=\{s\in\alpha:
P(f(s))\}$ and $\{s\in\alpha:f(s)\notin B\}=\alpha\setminus\{s\in\alpha:P(f(s))\}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The map $x\mapsto(x(j,\cdot))_{j\in\iota}$ is a bijection from the set on the left onto the
product $\prod_{j\in\iota}\{y:R_j(y)\}$, with inverse $(y_j)_j\mapsto\bigl((j,s)\mapsto
y_j(s)\bigr)$. The cardinality of a finite product of finite sets is the product of the
cardinalities.

(b) The map $x\mapsto(x\circ\inl,x\circ\inr)$ is a bijection from the set on the left onto
$\{y:R_1(y)\}\times\{z:R_2(z)\}$, with inverse sending $(y,z)$ to the function equal to $y$ on
$\inl(\alpha)$ and to $z$ on $\inr(\beta)$.

(c) A function $x$ vanishes on $Z$ if and only if $x(j,\cdot)$ vanishes on $Z_j$ for every
$j\in\iota$. So the set on the left is the set of (a) for the properties
$R_j(y)$: $Q_j(y)$ and $y$ vanishes on $Z_j$; sets defined by equivalent properties have the
same cardinality, and (a) gives the claim.

(d) A function $x$ vanishes on $Z$ if and only if $x\circ\inl$ vanishes on $\pre\inl Z$ and
$x\circ\inr$ vanishes on $\pre\inr Z$. So the set on the left is the set of (b) for the properties
$R_1(y)$ and $y$ vanishes on $\pre\inl Z$, and $R_2(z)$ and $z$ vanishes on $\pre\inr Z$, and (b)
gives the claim.

(e) For $s\in\alpha$, $f(s)\in B$ holds if and only if $P(f(s))$ holds.
\end{proof}

\subsection{The block codes}\label{sec:tables-blocks}

\begin{lemma}\label{lem:blocks}
Let $n,q\in\N$.
\begin{enumerate}[label=(\alph*)]
\item For all $y,z\in\nset q^{\nset n}$ with $\ghzC(y)$ and $\ghzC(z)$, $\ghzC(y-z)$ holds; if
$q\ge1$, $\ghzC(0)$ holds. $\mdsC(0)$ holds, and for all $y,z\in(\Zq3)^{\nset4}$ with $\mdsC(y)$ and
$\mdsC(z)$, $\mdsC(y-z)$ holds.
\item $\eG\emptyset=1$. For $(n,q)\in\{(4,3),(5,2),(4,2),(3,2)\}$ and every $K'\subseteq\nset n$,
\[
\card{\{y\in\nset q^{\nset n}:\ghzC(y)\text{ and }y\text{ vanishes on }K'\}}=q^{\eG{K'}}.
\]
\item For every $K'\subseteq\nset4$,
\[
\card{\{y\in(\Zq3)^{\nset4}:\mdsC(y)\text{ and }y\text{ vanishes on }K'\}}
=3^{2-\min(\card{K'},2)}.
\]
\item If $n\ge1$, then for every $K'\subseteq\nset n$,
$1-\eG{\nset n\setminus K'}-\eG{K'}=\spl{K'}$.
\item For every $j\in\nset{19}$ and every $K'\subseteq\nset4$,
$\efive j\emptyset-\efive j{\nset4\setminus K'}-\efive j{K'}=\lent j{\card{K'}}$.
\item For every $y\in\nset q^{\nset n}$, $\ghzA(y)=1/\sqrt q$ if $\ghzC(y)$ holds and
$\ghzA(y)=0$ otherwise. For every finite set $\iota$ and every family $(y_j)_{j\in\iota}$ of
elements of $\nset q^{\nset n}$,
\[
\prod_{j\in\iota}\ghzA(y_j)=\begin{cases}(1/\sqrt q)^{\card\iota}&\text{if }\ghzC(y_j)\text{ holds
for every }j\in\iota,\\0&\text{otherwise.}\end{cases}
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) If $y_a=y_b$ and $z_a=z_b$, then $(y-z)_a=y_a-z_a=y_b-z_b=(y-z)_b$. All entries of $0$ are
equal. $\mdsC(0)$ holds since $0=0+0$ and $0=0+2\cdot0$. The last statement is a finite
verification over the $81^2$ pairs $(y,z)$; it can be redone from the identities
$(y-z)_2=y_2-z_2=(y_0-z_0)+(y_1-z_1)$ and $(y-z)_3=y_3-z_3=(y_0-z_0)+2(y_1-z_1)$ in $\Zq3$, which
hold when $\mdsC(y)$ and $\mdsC(z)$ hold.

(b) $\eG\emptyset=1$ by \cref{def:expo}(a). The four identities are finite verifications over all
$K'\subseteq\nset n$ and all $y\in\nset q^{\nset n}$. To redo them, note that the elements $y$ with
$\ghzC(y)$ are the $q$ constant vectors. If $K'=\emptyset$, all $q=q^1$ of them are counted; if
$K'\ne\emptyset$, only the zero vector is counted, and $1=q^0$.

(c) This is a finite verification over the $16$ sets $K'$ and the $81$ vectors $y$. To redo it,
note that the elements $y$ with $\mdsC(y)$ are the nine vectors $(s,t,s+t,s+2t)$ with
$s,t\in\Zq3$, so the count is the number of $(s,t)\in(\Zq3)^2$ at which the linear forms indexed by
$K'$ among $s$, $t$, $s+t$, $s+2t$ vanish. The right-hand side is $9,3,1,1,1$ for
$\card{K'}=0,1,2,3,4$. For $\card{K'}=0$ all nine vectors are counted. Each of the four forms has a
nonzero coefficient vector, $(1,0)$, $(0,1)$, $(1,1)$ and $(1,2)$, so it vanishes at exactly
$3$ points of $(\Zq3)^2$. Any two of these coefficient vectors are linearly independent over the
field $\Zq3$, their determinants being $1,1,2,-1,-1,1$, so two of the forms vanish together only at
$(0,0)$; the same holds for three or four forms, which contain two, and $(0,0)$ is a common
zero of all four forms.

(d) If $K'=\emptyset$, then $\nset n\setminus K'=\nset n$ is nonempty since $n\ge1$, so the left
side is $1-0-1=0=\spl{K'}$. If $K'\ne\emptyset$ and $\nset n\setminus K'=\emptyset$, the left side
is $1-1-0=0=\spl{K'}$. If both are nonempty, the left side is $1-0-0=1=\spl{K'}$.

(e) This is a finite verification over the $19\cdot16$ pairs $(j,K')$. Both sides depend only on
whether $j=0$ and on $k=\card{K'}$, and $\card{(\nset4\setminus K')}=4-k$. For $j=0$,
$\efive0{K'}=\iv{k=0}$ and $\efive0{\nset4\setminus K'}=\iv{k=4}$, so the left side is
$1-\iv{k=4}-\iv{k=0}=\iv{0<k<4}=\lent0k$. For $j\ne0$, the left side is
$2-(2-\min(4-k,2))-(2-\min(k,2))=\min(k,2)+\min(4-k,2)-2$, which takes the values $0,1,2,1,0$ for
$k=0,1,2,3,4$, as does $\lent jk=\min(k,4\tm k)$.

(f) By \cref{def:amps}(a), $\ghzA(y)=1/\sqrt q$ if $y_i=y_j$ for all $i,j\in\nset n$ and
$\ghzA(y)=0$ otherwise, and by \cref{def:codes}(a) this condition is $\ghzC(y)$, which is the first
statement. Hence the product is $(1/\sqrt q)^{\card\iota}$ if $\ghzC(y_j)$ holds for every $j$; if
$\ghzC(y_j)$ fails for some $j$, the factor $\ghzA(y_j)$ is $0$, and so is the product.
\end{proof}

\subsection{The bulk table of the five-party example}\label{sec:tables-five}

\begin{proposition}\label{prop:bulk5}
\begin{enumerate}[label=(\alph*)]
\item $\Pfive(0)$ holds, $\Pfive(x-y)$ holds whenever $\Pfive(x)$ and $\Pfive(y)$ hold, and
$\stfive=\cs{\Pfive}{\afive}$.
\item For every $j\in\nset{19}$ and $K'\subseteq\nset4$,
$\card{\{y\in(\Zq3)^{\nset4}:\cfive j(y)\text{ and }y\text{ vanishes on }K'\}}=3^{\efive j{K'}}$.
For every $Z\subseteq\nset{19}\times\nset4$,
\[
\card{\{x\in(\Zq3)^{\nset{19}\times\nset4}:\Pfive(x)\text{ and }x\text{ vanishes on }Z\}}
=3^{\sum_{j\in\nset{19}}\efive j{Z_j}}.
\]
\item $\sum_{j\in\nset{19}}\efive j\emptyset=37$,
$\card{\{x:\Pfive(x)\}}=3^{37}$ and $\afive^2\cdot3^{37}=1$.
\item For every $U\subseteq\Vfive$, $\hfive(U)=\hN(U)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) For every $j$, $(x-y)(j,\cdot)=x(j,\cdot)-y(j,\cdot)$ and $0(j,\cdot)=0$, and $\cfive j$ is
$\ghzC$ for $j=0$ and $\mdsC$ for $j\ne0$; so the first two statements follow block by block from
\cref{lem:blocks}(a). For the third, fix $x$ and write $y_j=x(j,\cdot)$. For $j=0$,
$\ghzA(y_0)=(1/\sqrt3)\iv{\cfive0(y_0)}$ by \cref{lem:blocks}(f); for $j\ne0$,
$\mdsA(y_j)=\frac13\iv{\cfive j(y_j)}$, since the conditions of \cref{def:amps}(b) and
\cref{def:codes}(b) coincide. Hence
\[
\stfive(x)=\prod_{j\in\nset{19}}c_j\iv{\cfive j(y_j)}
=\Bigl(\prod_{j\in\nset{19}}c_j\Bigr)\iv{\Pfive(x)}
=\frac1{\sqrt3}\Bigl(\frac13\Bigr)^{18}\iv{\Pfive(x)}=\afive\iv{\Pfive(x)},
\]
with $c_0=1/\sqrt3$ and $c_j=1/3$ for $j\ne0$, and the right-hand side is $\cs\Pfive\afive(x)$.

(b) For $j=0$, $\cfive0(y)$ holds if and only if $\ghzC(y)$ holds, and the count is
$3^{\eG{K'}}=3^{\efive0{K'}}$ by \cref{lem:blocks}(b) with $(n,q)=(4,3)$. For $j\ne0$, $\cfive j(y)$
holds if and only if $\mdsC(y)$ holds, and the count is $3^{2-\min(\card{K'},2)}=3^{\efive j{K'}}$ by
\cref{lem:blocks}(c). By \cref{def:code5} and \cref{lem:counting}(c) with $\iota=\nset{19}$,
$m=4$ and $Q_j=\cfive j$, the second count is
$\prod_j3^{\efive j{Z_j}}=3^{\sum_j\efive j{Z_j}}$.

(c) $\efive0\emptyset=\eG\emptyset=1$ and $\efive j\emptyset=2-\min(0,2)=2$ for the $18$ indices
$j\ne0$, so the sum is $1+36=37$; this is also a finite verification. By (b) with $Z=\emptyset$,
all slices are empty and $\card{\{x:\Pfive(x)\}}=3^{37}$. Finally
$\afive^2=\frac13\cdot\bigl(\frac13\bigr)^{36}=3^{-37}$.

(d) Let $K=\pre\plfive U=\{(j,s):\plfive(j,s)\in U\}$, so that $\hfive(U)=\ent K\stfive/\log3$ and
$\stfive=\cs\Pfive\afive$ by (a). By \cref{lem:counting}(e), applied to $s\mapsto(j,s)$, the slice
$K_j$ is $\{s:\plfive(j,s)\in U\}=\regs jU$ and the slice of the complement
$(\nset{19}\times\nset4)\setminus K$ is $\nset4\setminus\regs jU$. By (b) the number of
$x$ with $\Pfive(x)$ that vanish on the complement of $K$ is $3^{E_{\mathrm{in}}}$ with
$E_{\mathrm{in}}=\sum_j\efive j{\nset4\setminus\regs jU}$, and the number vanishing on $K$ is
$3^{E_{\mathrm{out}}}$ with $E_{\mathrm{out}}=\sum_j\efive j{\regs jU}$. By (a) and (c) the
hypotheses of \cref{cor:integer-entropy} hold with $q=3$, $P=\Pfive$, $\alpha=\afive$ and
$E_N=37$, so
\[
\hfive(U)=37-\sum_{j}\efive j{\nset4\setminus\regs jU}-\sum_j\efive j{\regs jU}
=\sum_{j\in\nset{19}}\bigl(\efive j\emptyset-\efive j{\nset4\setminus\regs jU}
-\efive j{\regs jU}\bigr),
\]
where the second equality uses $37=\sum_j\efive j\emptyset$ from (c). By \cref{lem:blocks}(e) the
$j$-th term is $\lent j{\card{\regs jU}}$, and the sum is $\hN(U)$ by \cref{def:h5nat}.
\end{proof}

\subsection{The bulk table of the four-party example}\label{sec:tables-four}

For $Z\subseteq(\nset a\times\nset n)\ds(\nset b\times\nset m)$ and $j$ in $\nset a$, respectively
$\nset b$, we write $Z^{\mathrm l}_j=\{s\in\nset n:\inl(j,s)\in Z\}$ and
$Z^{\mathrm r}_j=\{s\in\nset m:\inr(j,s)\in Z\}$.

\begin{proposition}\label{prop:bulk4}
\begin{enumerate}[label=(\alph*)]
\item Let $a,n,b,m\in\N$. Then $\GP anbm(0)$ holds, and $\GP anbm(x-y)$ holds whenever
$\GP anbm(x)$ and $\GP anbm(y)$ hold. Suppose that
$\card{\{y\in(\Zq2)^{\nset n}:\ghzC(y)\text{ and }y\text{ vanishes on }K'\}}=2^{\eG{K'}}$ for every
$K'\subseteq\nset n$, and that the same holds with $m$ in place of $n$. Then for every
$Z\subseteq(\nset a\times\nset n)\ds(\nset b\times\nset m)$,
\[
\card{\{x:\GP anbm(x)\text{ and }x\text{ vanishes on }Z\}}
=2^{\sum_{j\in\nset a}\eG{Z^{\mathrm l}_j}+\sum_{j\in\nset b}\eG{Z^{\mathrm r}_j}}.
\]
\item $\stfour=\cs\Pfour\afour$ and $\card{\{x:\Pfour(x)\}}=2^8$. For every $k\in\N$,
$\bigl(((\sqrt2)^{-1})^k\bigr)^2\cdot2^k=1$.
\item For every $U\subseteq\Vfour$, $\hfour(U)=\gfour(U)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) The first two statements follow block by block from \cref{lem:blocks}(a), as in the proof of
\cref{prop:bulk5}(a). By \cref{def:code4}(a), $\GP anbm(x)$ is the conjunction of
$R_1(x\circ\inl)$ and $R_2(x\circ\inr)$, where $R_1(y)$ says that $\ghzC(y(j,\cdot))$ holds for every
$j\in\nset a$ and $R_2(z)$ says that $\ghzC(z(j,\cdot))$ holds for every $j\in\nset b$. By
\cref{lem:counting}(d) the count is the product of
$\card{\{y:R_1(y)\text{ and }y\text{ vanishes on }\pre\inl Z\}}$ and
$\card{\{z:R_2(z)\text{ and }z\text{ vanishes on }\pre\inr Z\}}$. The slices of $\pre\inl Z$ are the
sets $Z^{\mathrm l}_j$, so by \cref{lem:counting}(c) and the hypothesis on $n$ the first factor is
$\prod_{j\in\nset a}2^{\eG{Z^{\mathrm l}_j}}$; likewise the second factor is
$\prod_{j\in\nset b}2^{\eG{Z^{\mathrm r}_j}}$. The product of the two is the claimed power of $2$.

(b) By \cref{lem:blocks}(f) with $q=2$,
$\prod_{j\in\nset5}\ghzA(x(\inl(j,\cdot)))=(1/\sqrt2)^5$ if $\ghzC(x(\inl(j,\cdot)))$ holds for
every $j$, and $0$ otherwise, and similarly for the three blocks $\inr(j,\cdot)$ with $(1/\sqrt2)^3$.
Hence $\stfour(x)=(1/\sqrt2)^8=\afour$ if $\Pfour(x)$ holds, and $\stfour(x)=0$ otherwise, which is
$\cs\Pfour\afour(x)$. The hypotheses of (a) hold for $(n,m)=(5,3)$ by \cref{lem:blocks}(b), and (a)
with $Z=\emptyset$ gives $\card{\{x:\Pfour(x)\}}=2^{5\eG\emptyset+3\eG\emptyset}=2^8$. Finally
$((\sqrt2)^{-1})^2=1/2$, so $\bigl(((\sqrt2)^{-1})^k\bigr)^2\cdot2^k=(1/2)^k2^k=1$.

(c) Let $K=\pre\plfour U$, so that $\hfour(U)=\ent K\stfour/\log2$. Since $\plfour(\inl(j,s))$ is the
$s$-th letter of $abcde$ and $\plfour(\inr(j,s))$ the $s$-th letter of $abc$, for every $j$,
\cref{lem:counting}(e) gives $K^{\mathrm l}_j=\regs{abcde}U$ and $K^{\mathrm r}_j=\regs{abc}U$, and
for the complement $Z$ of $K$, $Z^{\mathrm l}_j=\nset5\setminus\regs{abcde}U$ and
$Z^{\mathrm r}_j=\nset3\setminus\regs{abc}U$. By (a), with its hypotheses from
\cref{lem:blocks}(b), the numbers of $x$ with $\Pfour(x)$ that vanish on the complement of $K$ and on $K$ are
$2^{E_{\mathrm{in}}}$ and $2^{E_{\mathrm{out}}}$ with
\[
E_{\mathrm{in}}=5\,\eG{\nset5\setminus\regs{abcde}U}+3\,\eG{\nset3\setminus\regs{abc}U},\qquad
E_{\mathrm{out}}=5\,\eG{\regs{abcde}U}+3\,\eG{\regs{abc}U}.
\]
By (a) and (b), with $k=8$, the hypotheses of \cref{cor:integer-entropy} hold with $q=2$,
$P=\Pfour$, $\alpha=\afour$ and $E_N=8$, so
\[
\hfour(U)=8-E_{\mathrm{in}}-E_{\mathrm{out}}
=5\bigl(1-\eG{\nset5\setminus\regs{abcde}U}-\eG{\regs{abcde}U}\bigr)
+3\bigl(1-\eG{\nset3\setminus\regs{abc}U}-\eG{\regs{abc}U}\bigr).
\]
By \cref{lem:blocks}(d) with $n=5$ and $n=3$ this is
$5\,\spl{\regs{abcde}U}+3\,\spl{\regs{abc}U}=\gfour(U)$.
\end{proof}

\subsection{The entropy table of the boundary state}\label{sec:tables-bdy}

Let $\kappa_\partial=\nset5\ds\bigl((\nset{19}\times\nset4)\ds(\nset{12}\times\nset3)\bigr)$ be
the index set of $\stbdy$. For $Z\subseteq\kappa_\partial$ we write
$Z^0=\{s\in\nset5:\inl s\in Z\}$, $Z^1_j=\{s\in\nset4:\inr(\inl(j,s))\in Z\}$ for $j\in\nset{19}$
and $Z^2_j=\{s\in\nset3:\inr(\inr(j,s))\in Z\}$ for $j\in\nset{12}$.

\begin{proposition}\label{prop:bdy}
\begin{enumerate}[label=(\alph*)]
\item $\Pbdy(0)$ holds, $\Pbdy(x-y)$ holds whenever $\Pbdy(x)$ and $\Pbdy(y)$ hold, and
$\stbdy=\cs\Pbdy\abdy$.
\item For every $Z\subseteq\kappa_\partial$,
\[
\card{\{x\in(\Zq2)^{\kappa_\partial}:\Pbdy(x)\text{ and }x\text{ vanishes on }Z\}}
=2^{\eG{Z^0}+\sum_{j\in\nset{19}}\eG{Z^1_j}+\sum_{j\in\nset{12}}\eG{Z^2_j}},
\]
and $\card{\{x:\Pbdy(x)\}}=2^{32}$.
\item For every $S\subseteq\Lfour$,
\[
\frac{\ent{\pre\plbdy S}\stbdy}{\log2}=\gbdy(S).
\]
\end{enumerate}
\end{proposition}

\begin{proof}
(a) The first two statements follow block by block from \cref{lem:blocks}(a). By
\cref{lem:blocks}(f) with $q=2$, $\ghzA(x\circ\inl)=(1/\sqrt2)\iv{\ghzC(x\circ\inl)}$, the product
over the $19$ blocks $\inr(\inl(j,\cdot))$ is $(1/\sqrt2)^{19}$ if all of them satisfy $\ghzC$ and
$0$ otherwise, and the product over the $12$ blocks $\inr(\inr(j,\cdot))$ is $(1/\sqrt2)^{12}$ or
$0$ in the same way. Hence $\stbdy(x)=(1/\sqrt2)^{32}=\abdy$ if $\Pbdy(x)$ holds and $\stbdy(x)=0$
otherwise.

(b) By \cref{def:code4}(c), $\Pbdy(x)$ holds if and only if $\ghzC(x\circ\inl)$ and
$\Ptail(x\circ\inr)$ hold. By \cref{lem:counting}(d) the count is the product of
$\card{\{y\in(\Zq2)^{\nset5}:\ghzC(y)\text{ and }y\text{ vanishes on }Z^0\}}$, which is
$2^{\eG{Z^0}}$ by \cref{lem:blocks}(b) with $(n,q)=(5,2)$, and of the number of $z$ with
$\Ptail(z)$ vanishing on $\pre\inr Z$. Since $\Ptail=\GP{19}4{12}3$, and the slices of
$\pre\inr Z$ in the sense of \cref{prop:bulk4} are the sets $Z^1_j$ and $Z^2_j$, the second number
is $2^{\sum_j\eG{Z^1_j}+\sum_j\eG{Z^2_j}}$ by \cref{prop:bulk4}(a), whose hypotheses for $(n,m)=(4,3)$
hold by \cref{lem:blocks}(b). Multiplying gives the first claim. With $Z=\emptyset$ all the sets
$Z^0$, $Z^1_j$, $Z^2_j$ are empty, and the exponent is $1+19+12=32$.

(c) Let $K=\pre\plbdy S$. By \cref{def:four}(g) and \cref{lem:counting}(e), $K^0=\regs{ABCDE}S$,
$K^1_j=\regs{BCDE}S$ for every $j\in\nset{19}$ and $K^2_j=\regs{ABC}S$ for every $j\in\nset{12}$, and
the corresponding sets of the complement of $K$ are $\nset5\setminus\regs{ABCDE}S$,
$\nset4\setminus\regs{BCDE}S$ and $\nset3\setminus\regs{ABC}S$. By (b) the numbers of $x$ with
$\Pbdy(x)$ that vanish on the complement of $K$ and on $K$ are $2^{E_{\mathrm{in}}}$ and $2^{E_{\mathrm{out}}}$ with
\[
\begin{aligned}
E_{\mathrm{in}}&=\eG{\nset5\setminus\regs{ABCDE}S}+19\,\eG{\nset4\setminus\regs{BCDE}S}
+12\,\eG{\nset3\setminus\regs{ABC}S},\\
E_{\mathrm{out}}&=\eG{\regs{ABCDE}S}+19\,\eG{\regs{BCDE}S}+12\,\eG{\regs{ABC}S}.
\end{aligned}
\]
By (a), (b) and \cref{prop:bulk4}(b) with $k=32$, the hypotheses of \cref{cor:integer-entropy} hold
with $q=2$, $P=\Pbdy$, $\alpha=\abdy$ and $E_N=32=1+19+12$, so
\[
\frac{\ent K\stbdy}{\log2}=\sum_{(n,c,R)}c\bigl(1-\eG{\nset n\setminus R}-\eG R\bigr),
\]
the sum running over the three triples $(5,1,\regs{ABCDE}S)$, $(4,19,\regs{BCDE}S)$ and
$(3,12,\regs{ABC}S)$. By \cref{lem:blocks}(d) with $n=5,4,3$ this is
$\spl{\regs{ABCDE}S}+19\,\spl{\regs{BCDE}S}+12\,\spl{\regs{ABC}S}=\gbdy(S)$.
\end{proof}

\subsection{Normalisation}\label{sec:tables-unit}

\begin{lemma}\label{lem:unit}
\begin{enumerate}[label=(\alph*)]
\item Let $\kappa$ be a finite set, $q\ge1$, $P$ a property of elements of $(\Zq q)^{\kappa}$,
$C=\{x:P(x)\}$ and $\alpha\in\R$. Then $\sum_{x\in(\Zq q)^{\kappa}}\abs{\cs P\alpha(x)}^2=\alpha^2\card C$.
\item $\sum_x\abs{\stfive(x)}^2=\sum_x\abs{\stfour(x)}^2=\sum_x\abs{\stbdy(x)}^2=1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For every $x$, $\abs{\cs P\alpha(x)}^2=\alpha^2\iv{x\in C}$ by \cref{def:codestate}(a), and
$\sum_x\iv{x\in C}=\card C$.

(b) By \cref{prop:bulk5}(a), $\stfive=\cs\Pfive\afive$, so by (a) and \cref{prop:bulk5}(c) the
first sum is $\afive^2\cdot3^{37}=1$. By \cref{prop:bulk4}(b), $\stfour=\cs\Pfour\afour$ with
$\card{\{x:\Pfour(x)\}}=2^8$, so by (a) the second sum is
$\afour^2\cdot2^8=\bigl(((\sqrt2)^{-1})^8\bigr)^2\cdot2^8=1$ by \cref{prop:bulk4}(b) with $k=8$. By
\cref{prop:bdy}(a),(b), $\stbdy=\cs\Pbdy\abdy$ with $\card{\{x:\Pbdy(x)\}}=2^{32}$, so by (a) the third
sum is $\abdy^2\cdot2^{32}=1$ by \cref{prop:bulk4}(b) with $k=32$.
\end{proof}

\subsection{The four-qutrit factor and an encoding of Cleve, Gottesman and Lo}\label{sec:tables-cgl}

Cleve, Gottesman and Lo encode a qutrit into three qutrits by the linear map that sends $\lvert0\rangle$,
$\lvert1\rangle$ and $\lvert2\rangle$ to $\lvert000\rangle+\lvert111\rangle+\lvert222\rangle$,
$\lvert012\rangle+\lvert120\rangle+\lvert201\rangle$ and
$\lvert021\rangle+\lvert102\rangle+\lvert210\rangle$ \cite[eq.~(1), p.~1]{CleveGottesmanLo1999}. By
\cref{cor:cgl}(a) the image of $\lvert s\rangle$ is the sum of $\lvert u,u+s,u+2s\rangle$ over
$u\in\Zq3$. Multiplied by $3^{-1/2}$, these images are the following functions: for $s\in\Zq3$ let $E(s)\colon(\Zq3)^3\to\C$ be given by
$E(s)(a,b,c)=3^{-1/2}$ if $(a,b,c)=(u,u+s,u+2s)$ for some $u\in\Zq3$, and $E(s)(a,b,c)=0$
otherwise.

\begin{corollary}\label{cor:cgl}
\begin{enumerate}[label=(\alph*)]
\item For each $s\in\Zq3$, the three basis vectors $\lvert abc\rangle$ in the image of
$\lvert s\rangle$ listed above are distinct, and they are the $\lvert u,u+s,u+2s\rangle$ with $u\in\Zq3$.
\item For every $y\in(\Zq3)^{\nset4}$, $\mdsA(y)=3^{-1/2}\,E(y_1)(y_0,y_2,y_3)$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) is a finite verification over the $3$ values of $s$ and the $27$ words. (b) The conditions $y_2=y_0+y_1$ and $y_3=y_0+2y_1$ of \cref{def:amps}(b) hold if and only if
$(y_0,y_2,y_3)=(u,u+y_1,u+2y_1)$ for some $u\in\Zq3$: take $u=y_0$, and conversely the first
coordinate gives $u=y_0$. This is also a finite verification over the $81$ elements $y$. If the
conditions hold, both sides are $1/3=3^{-1/2}\cdot3^{-1/2}$; otherwise both sides are $0$.
\end{proof}

Thus $\frac13\sum_{x,y\in\Zq3}\lvert x,y,x+y,x+2y\rangle=3^{-1/2}\sum_{s\in\Zq3}\lvert s\rangle\otimes
E(s)$, with the reference qutrit $\lvert s\rangle$ in position $1$ and the three shares in positions
$0$, $2$ and $3$.

\section{The five-party example}\label{sec:five}

This section proves \cref{thm:five} and the two corollaries \cref{cor:five-exists,cor:five-gap}.
\Cref{sec:five-boundary} writes the boundary table $\Hfive$ as a minimum of natural numbers divided
by $10$ and gives the sixteen values that enter $\lfive$ and $\rfive$; this proves
\cref{thm:five}(c) and (d). \Cref{sec:five-merge,sec:five-stars} treat the bulk: identifying two
of the seven sites gives a table on six labels, and each of the $21$ tables so obtained is a
nonnegative combination of star tables, hence a min-cut table. \Cref{sec:five-grouping} deduces
from this and the pigeonhole principle that every grouping of the bulk table $\hfive$ is a min-cut
table on $\Lfive$, which proves \cref{thm:five}(a). Part (b) of \cref{thm:five} is
\cref{prop:ineq5-valid}. \Cref{sec:five-further} proves further properties of the example. The
data used in the finite verifications of this section are printed in \cref{app:fivedata}.

\subsection{The boundary table as an integer minimum}\label{sec:five-boundary}

We first record that $\wfive$ is the weight of an undirected graph.

\begin{lemma}\label{lem:weights5}
For all $u,v\in\Vfive\ds\Lfive$ we have $\wfive(u,v)=\wfive(v,u)$ and $\wfive(u,v)\ge0$.
\end{lemma}

\begin{proof}
We go through the four kinds of pairs in \cref{def:five}(e). For $x\in\Vfive$ and $X\in\Lfive$
the values $\wfive(\inl x,\inr X)$ and $\wfive(\inr X,\inl x)$ are given by the same formula, and
they lie in $\{0,40\}$. For $x,y\in\Vfive$ the condition ``$x=g$ and $y\ne g$, or $x\ne g$ and
$y=g$'' is unchanged when $x$ and $y$ are exchanged, so $\wfive(\inl x,\inl y)=\wfive(\inl
y,\inl x)$, and this value lies in $\{0,1/10\}$. Finally $\wfive(\inr X,\inr Y)=0=\wfive(\inr
Y,\inr X)$. In every case the value is symmetric and nonnegative.
\end{proof}

To compute cut weights exactly we write weights as lists of edges with natural weights over a
common denominator.

\begin{definition}\label{def:cutList}
Let $V$ be a set.
\begin{enumerate}[label=(\alph*)]
\item For $a,b\in V$ and $c\in\R$, the \emph{edge weight} $\omega_{a,b,c}\colon V\times V\to\R$ is
\[
\omega_{a,b,c}(u,v)=c\,\iv{u=a\text{ and }v=b}+c\,\iv{u=b\text{ and }v=a}.
\]
\item For a finite list $E=((u_1,v_1,n_1),\dots,(u_r,v_r,n_r))$ of elements of $V\times V\times\N$
and $d\in\R$, the weight $w_{E,d}\colon V\times V\to\R$ is
\[
w_{E,d}=\sum_{i=1}^{r}\omega_{u_i,v_i,n_i/d},
\]
the zero function if $E$ is empty.
\item For $E$ as in (b) and a finite set $Y\subseteq V$,
\[
\cutl(E,Y)=\sum_{i=1}^{r}n_i\,\iv{\text{exactly one of }u_i,v_i\text{ lies in }Y}\in\N.
\]
\end{enumerate}
For $e\in V\times V\times\N$ and a list $E$ we write $e{:}E$ for the list whose first entry is
$e$, followed by the entries of $E$.
\end{definition}

\needspace{14\baselineskip}
\begin{definition}\label{def:b5}
\begin{enumerate}[label=(\alph*)]
\item $\Efive$ is the list of the twelve elements
\[
\begin{gathered}
(a,A,400),\ (b,B,400),\ (c,C,400),\ (d,D,400),\ (e,E,400),\ (f,F,400),\\
(g,a,1),\ (g,b,1),\ (g,c,1),\ (g,d,1),\ (g,e,1),\ (g,f,1)
\end{gathered}
\]
of $(\Vfive\ds\Lfive)\times(\Vfive\ds\Lfive)\times\N$, in this order, where a site $x$ stands
for $\inl x$ and a label $X$ for $\inr X$.
\item For $S\subseteq\Lfive$,
\[
\bfive(S)=\min_{W\subseteq\Vfive}\bigl(\cutl(\Efive,W\ds S)+10\,\hN(W)\bigr)\in\N.
\]
\end{enumerate}
\end{definition}

\begin{lemma}\label{lem:b5}
\begin{enumerate}[label=(\alph*)]
\item Let $V$ be a set. For $e=(u,v,n)\in V\times V\times\N$, every finite list $E$ of elements
of $V\times V\times\N$ and every finite $Y\subseteq V$,
\[
\cutl(e{:}E,Y)=\begin{cases}0&\text{if }u\in Y\text{ if and only if }v\in Y,\\n&\text{otherwise}
\end{cases}\;+\;\cutl(E,Y).
\]
\end{enumerate}
In (b) to (d) let $V$ be a finite set.
\begin{enumerate}[label=(\alph*),resume]
\item For $a,b\in V$ and $f\colon V\times V\to\R$,
$\sum_{u\in V}\sum_{v\in V}\iv{u=a\text{ and }v=b}\,f(u,v)=f(a,b)$.
\item For $a,b\in V$, $c\in\R$ and $Y\subseteq V$, $\cut_{\omega_{a,b,c}}(Y)=0$ if $a\in Y$ if and
only if $b\in Y$, and $\cut_{\omega_{a,b,c}}(Y)=c$ otherwise.
\item For every finite list $E$ of elements of $V\times V\times\N$, every $d\in\R$ and every
$Y\subseteq V$, $\cut_{w_{E,d}}(Y)=\cutl(E,Y)/d$.
\item Let $Z$ be a finite nonempty set, $f\colon Z\to\N$ and $d\in\R$ with $d>0$. Then
$\min_{z\in Z}\bigl(f(z)/d\bigr)=\bigl(\min_{z\in Z}f(z)\bigr)/d$.
\item $\wfive=w_{\Efive,10}$.
\item For every $S\subseteq\Lfive$, $\Hfive(S)=\bfive(S)/10$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The sum defining $\cutl(e{:}E,Y)$ in \cref{def:cutList}(c) has the term of $e$ first and then
the terms of $E$; the term of $e$ is $n$ if exactly one of $u,v$ lies in $Y$ and $0$ otherwise.

(b) In the inner sum over $v$ every term with $u\ne a$ vanishes, and for $u=a$ only the term
$v=b$ remains.

(c) By \cref{lem:cut-algebra}(a),
$\cut_{\omega}(Y)=\sum_{u\in V}\sum_{v\in V}\omega(u,v)\ind_Y(u)\bigl(1-\ind_Y(v)\bigr)$ for every
weight $\omega$ on $V$. For $\omega=\omega_{a,b,c}$ the summand is
\[
\iv{u=a\text{ and }v=b}\,c\,\ind_Y(u)\bigl(1-\ind_Y(v)\bigr)
+\iv{u=b\text{ and }v=a}\,c\,\ind_Y(u)\bigl(1-\ind_Y(v)\bigr),
\]
so by (b), applied to each of the two terms,
\[
\cut_{\omega_{a,b,c}}(Y)=c\,\ind_Y(a)\bigl(1-\ind_Y(b)\bigr)+c\,\ind_Y(b)\bigl(1-\ind_Y(a)\bigr).
\]
If $a$ and $b$ both lie in $Y$ or both lie outside $Y$, both terms vanish; if exactly one of them
lies in $Y$, the two products $\ind_Y(a)(1-\ind_Y(b))$ and $\ind_Y(b)(1-\ind_Y(a))$ are $1$ and
$0$ in some order, and the sum is $c$.

(d) Induction on the list $E$. For the empty list, $w_{E,d}=0$, so the cut weight is $0$, and
$\cutl(E,Y)/d=0/d=0$. For the list $e{:}E$ with $e=(u,v,n)$ we have
$w_{e:E,d}=\omega_{u,v,n/d}+w_{E,d}$, and the cut weight is additive in the weight
(\cref{lem:cut-algebra}(d)). Hence, by (c) and the induction hypothesis, $\cut_{w_{e:E,d}}(Y)$ equals
$0+\cutl(E,Y)/d$ if $u\in Y$ if and only if $v\in Y$, and $n/d+\cutl(E,Y)/d$ otherwise. By (a)
this is $\cutl(e{:}E,Y)/d$ in both cases.

(e) The map $\N\to\R$, $k\mapsto k/d$, is monotone, since $d>0$, and therefore satisfies
$\min(k/d,l/d)=\min(k,l)/d$ for all $k,l\in\N$. A map with this property commutes with the
minimum over the finite nonempty set $Z$.

(f) By \cref{def:cutList}(a),(b), $w_{\Efive,10}(u,v)$ is the sum of $n_i/10$ over the entries
$(u_i,v_i,n_i)$ of $\Efive$ with $(u,v)=(u_i,v_i)$ or $(u,v)=(v_i,u_i)$. The two ends of every
entry of $\Efive$ are distinct, and distinct entries have distinct sets of ends. Hence
$w_{\Efive,10}(u,v)=n_i/10$ if $\{u,v\}=\{u_i,v_i\}$ for an entry $(u_i,v_i,n_i)$ of $\Efive$, and
$w_{\Efive,10}(u,v)=0$ otherwise. Thus $w_{\Efive,10}$ takes the value $400/10=40$ on the pairs
$\{\inl x,\inr X\}$ with $x=\sitefive(X)$, the value $1/10$ on the pairs $\{\inl g,\inl x\}$ with
$x\ne g$, and the value $0$ on all other pairs. These are the values of $\wfive$ in
\cref{def:five}(e), for each of the $13\cdot13$ pairs $(u,v)$.

(g) Let $W\subseteq\Vfive$. By (f) and (d) with $d=10$, and by \cref{prop:bulk5}(d), which gives
$\hfive(W)=\hN(W)$,
\[
\cut_{\wfive}(W\ds S)+\hfive(W)=\frac{\cutl(\Efive,W\ds S)}{10}+\hN(W)
=\frac{\cutl(\Efive,W\ds S)+10\,\hN(W)}{10}.
\]
By \cref{def:gen} and \cref{def:five}(f), $\Hfive(S)$ is the minimum of the left side over the
$128$ sets $W\subseteq\Vfive$. By (e) with $Z=\pset{\Vfive}$, $d=10$ and
$f(W)=\cutl(\Efive,W\ds S)+10\,\hN(W)$, this minimum is $\bfive(S)/10$.
\end{proof}

\begin{lemma}\label{lem:b5-values}
The values of $\bfive$ on the sixteen sets that occur in $\lfive$ and $\rfive$ are
\[
\begin{aligned}
&\bfive(ABC)=213,\ \bfive(ABD)=263,\ \bfive(ABE)=253,\ \bfive(ACD)=243,\ \bfive(ADE)=263,\\
&\bfive(BCE)=263,\ \bfive(BDE)=253,\ \bfive(AB)=182,\ \bfive(AC)=182,\ \bfive(AD)=212,\\
&\bfive(BC)=192,\ \bfive(BE)=232,\ \bfive(DE)=262,\ \bfive(ABCD)=252,\ \bfive(ABCE)=242,\\
&\bfive(ABDE)=212.
\end{aligned}
\]
\end{lemma}

\begin{proof}
This is a finite verification: each value is the minimum of $128$ natural numbers, one for each
$W\subseteq\Vfive$, and each of these numbers is computed from the definitions as follows. Let
$S\subseteq\Lfive$, $W\subseteq\Vfive$ and $W_0=W\setminus\{g\}$, and let
$\sitefive(S)\subseteq\{a,\dots,f\}$ be the set of sites of the letters of $S$. In $W\ds S$ the
site $x$ lies if and only if $x\in W$ and the label $X$ lies if and only if $X\in S$. Hence by
\cref{def:cutList}(c) the six entries $(\sitefive(X),X,400)$ of $\Efive$, one for each $X\in\Lfive$, contribute $400$
for each $x\in\{a,\dots,f\}$ that lies in exactly one of $W_0$ and $\sitefive(S)$, and the six
entries $(g,x,1)$ contribute $1$ for each $x\in\{a,\dots,f\}$ such that exactly one of $g$ and
$x$ lies in $W$:
\[
\cutl(\Efive,W\ds S)=400\,\card{\bigl(W_0\setminus\sitefive(S)\bigr)\cup\bigl(\sitefive(S)\setminus
W_0\bigr)}+\begin{cases}6-\card{W_0}&\text{if }g\in W,\\\card{W_0}&\text{if }g\notin W.\end{cases}
\]
The four letters of each word $J_j$ of \cref{def:five}(b) are distinct, so $\card{\regs jW}$ in
\cref{def:h5nat} is the number of letters of $J_j$ that lie in $W$, and
$\hN(W)=\sum_{j\in\nset{19}}\lent j{\card{\regs jW}}$ is read off from the list of words. The value
$\bfive(S)$ is the least of the $128$ numbers $\cutl(\Efive,W\ds S)+10\,\hN(W)$. The sixteen
values are repeated in \cref{tab:b5}.
\end{proof}

\begin{corollary}\label{cor:sides5}
$\lfive(\Hfive)=982/5$ and $\rfive(\Hfive)=984/5$.
\end{corollary}

\begin{proof}
By \cref{lem:b5}(g), $\Hfive(S)=\bfive(S)/10$ for every $S\subseteq\Lfive$. By
\cref{def:five}(g) and \cref{lem:b5-values},
\[
\lfive(\Hfive)=\frac{2\cdot213+263+253+243+263+263+253}{10}=\frac{1964}{10}=\frac{982}5,
\]
\[
\rfive(\Hfive)=\frac{182+182+212+192+232+262+252+242+212}{10}=\frac{1968}{10}=\frac{984}5.
\qedhere
\]
\end{proof}

\subsection{Merging two sites}\label{sec:five-merge}

The maps $\mrg xy$ and $\mrep y$ of \cref{def:merge} identify the site $y$ with the site $x$ and
number the remaining six sites.

\begin{lemma}\label{lem:merge}
\begin{enumerate}[label=(\alph*)]
\item The map $\idx\colon\Vfive\to\nset7$ is injective.
\item For all $x,y,v\in\Vfive$ with $\idx(x)<\idx(y)$,
\[
\mrep y\bigl(\mrg xy(v)\bigr)=\begin{cases}x&\text{if }v=y,\\v&\text{if }v\ne y.\end{cases}
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The values $\idx(a),\dots,\idx(g)$ are $0,\dots,6$, which are pairwise distinct.

(b) Statement (b) concerns the $7^3$ triples $(x,y,v)$ and can be checked triple by triple; we give
the argument. By \cref{def:merge}(a), $\ofidx(\idx(v))=v$ for every $v\in\Vfive$. Let $u$ be as
in \cref{def:merge}(c).

If $v=y$, then $u=\idx(x)<\idx(y)\le6$, so $\mrg xy(v)$ is the residue of $u\le5$ modulo $6$,
that is $u=\idx(x)$. Since $\idx(x)<\idx(y)$, \cref{def:merge}(b) gives
$\sabove{\idx(y)}(\idx(x))=\idx(x)$, and $\mrep y(\mrg xy(v))=\ofidx(\idx(x))=x$.

If $v\ne y$, then $u=\idx(v)$, and $\idx(v)\ne\idx(y)$ by (a). If $\idx(v)<\idx(y)$, then
$\mrg xy(v)=\idx(v)$ as before, $\sabove{\idx(y)}(\idx(v))=\idx(v)$ and $\mrep
y(\mrg xy(v))=v$. If $\idx(v)>\idx(y)$, then $1\le\idx(v)\le6$, so $\mrg xy(v)$ is the residue
of $\idx(v)-1\le5$ modulo $6$, that is $\idx(v)-1$; since $\idx(v)-1\ge\idx(y)$,
\cref{def:merge}(b) gives $\sabove{\idx(y)}(\idx(v)-1)=\idx(v)$, and again $\mrep
y(\mrg xy(v))=\ofidx(\idx(v))=v$.
\end{proof}

The proof of \cref{lem:merge}(b) computes $\mrg xy(v)$ for every $v$: when $\idx(x)<\idx(y)$ the
map $\mrg xy$ sends $y$ to $\idx(x)$, every
site $v\ne y$ with $\idx(v)<\idx(y)$ to $\idx(v)$, and every site $v$ with $\idx(v)>\idx(y)$ to
$\idx(v)-1$. Thus the merged label $k\in\nset6$ stands for the $k$-th of the six sites other than
$y$, in the order $a,\dots,g$, and the label $\idx(x)$ stands for the two sites $x$ and $y$. The
merged table $\mtab xy$ of \cref{def:merge}(e) is the grouping of $\hfive$ by $\mrg xy$.

\subsection{The merged tables as star combinations}\label{sec:five-stars}

The data of the following definition are printed in \cref{tab:stars,tab:stars2}.

\begin{definition}\label{def:starDecomp}
For $x,y\in\Vfive$ the pair $(D_{x,y},\mathcal C_{x,y})$, with $D_{x,y}\in\N$ and $\mathcal
C_{x,y}$ a finite list of elements of $\N\times\N^{\nset6}$, is the pair given in
\cref{tab:stars,tab:stars2} for the $21$ pairs $(x,y)$ with $\idx(x)<\idx(y)$, and
$D_{x,y}=1$ and $\mathcal C_{x,y}$ the empty list for the other $28$ pairs.
\end{definition}

\begin{proposition}\label{prop:merged-stars}
\begin{enumerate}[label=(\alph*)]
\item For all $x,y\in\Vfive$ with $\idx(x)<\idx(y)$ and every $T\subseteq\nset6$,
\[
D_{x,y}\,\hN\bigl(\pre{\mrg xy}T\bigr)=\sds_{\mathcal C_{x,y}}(T).
\]
\item For all $x,y\in\Vfive$, $D_{x,y}>0$.
\item For all $x,y\in\Vfive$ with $\idx(x)<\idx(y)$, the merged table $\mtab xy$ is a min-cut
table on $\nset6$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) This is a finite verification of $21\cdot64$ identities between natural numbers. For a pair
$(x,y)$ and $T\subseteq\nset6$, the set $\pre{\mrg xy}T$ is the union of the classes
$\pre{\mrg xy}{\{k\}}$, $k\in T$, listed in the third column of \cref{tab:stars,tab:stars2} (see the
description after \cref{lem:merge}), and $\hN$ of it is computed as in the proof of
\cref{lem:b5-values}. The right side is
$\sum_{(n,w)}n\min\bigl(\sum_{k\in T}w_k,\sum_{k\in\nset6\setminus T}w_k\bigr)$, the sum running
over the entries $(n,w)$ of the list $\mathcal C_{x,y}$ in the fourth column of \cref{tab:stars,tab:stars2}
(\cref{def:star}(b),(c)).

(b) The $21$ denominators in \cref{tab:stars,tab:stars2} are positive, and $D_{x,y}=1$ for the other pairs.

(c) Let $\idx(x)<\idx(y)$. By (b), $D_{x,y}\ne0$. For $T\subseteq\nset6$, by \cref{def:merge}(e),
\cref{prop:bulk5}(d) and (a),
\[
\mtab xy(T)=\hfive\bigl(\pre{\mrg xy}T\bigr)=\hN\bigl(\pre{\mrg xy}T\bigr)
=\frac{\sds_{\mathcal C_{x,y}}(T)}{D_{x,y}}.
\]
By \cref{cor:star-sums}, applied to the list $\mathcal C_{x,y}$ and the real number $D_{x,y}\ge0$,
the table $T\mapsto\sds_{\mathcal C_{x,y}}(T)/D_{x,y}$ is a min-cut table on $\nset6$.
\end{proof}

\subsection{Every grouping of the bulk}\label{sec:five-grouping}

The bulk table $\hfive$ lives on seven sites and the label set $\Lfive$ has six elements, so every
grouping identifies two sites, and it is then a grouping of one of the merged tables.

\begin{proposition}\label{prop:grouping-mincut}
For every map $\varphi\colon\Vfive\to\Lfive$ the table $\hfive\circ\varphi^{-1}$, that is
$S\mapsto\hfive(\pre\varphi S)$, is a min-cut table on $\Lfive$.
\end{proposition}

\begin{proof}
We first show: if $x,y\in\Vfive$ satisfy $\idx(x)<\idx(y)$ and $\varphi(x)=\varphi(y)$, then
$\hfive\circ\varphi^{-1}$ is a min-cut table. Let $\tau=\varphi\circ\mrep y\colon\nset6\to\Lfive$.
By \cref{prop:merged-stars}(c), $\mtab xy$ is a min-cut table on $\nset6$, and by
\cref{prop:closure}(d) the table $S\mapsto\mtab xy(\pre\tau S)$ is a min-cut table on $\Lfive$.
For $S\subseteq\Lfive$, by \cref{def:merge}(e),
\[
\mtab xy\bigl(\pre\tau S\bigr)=\hfive\bigl(\{v\in\Vfive:\varphi(\mrep y(\mrg xy(v)))\in S\}\bigr).
\]
By \cref{lem:merge}(b), $\mrep y(\mrg xy(v))$ is $x$ for $v=y$ and $v$ for $v\ne y$. Since
$\varphi(x)=\varphi(y)$, in both cases $\varphi(\mrep y(\mrg xy(v)))=\varphi(v)$. Hence the set on
the right is $\pre\varphi S$, and $S\mapsto\mtab xy(\pre\tau S)$ is the table
$\hfive\circ\varphi^{-1}$.

Now let $\varphi\colon\Vfive\to\Lfive$ be arbitrary. Since $\card{\Lfive}=6<7=\card{\Vfive}$, the
pigeonhole principle gives $x,y\in\Vfive$ with $x\ne y$ and $\varphi(x)=\varphi(y)$. By
\cref{lem:merge}(a), $\idx(x)\ne\idx(y)$. If $\idx(x)<\idx(y)$, the first step applies to
$(x,y)$; if $\idx(y)<\idx(x)$, it applies to $(y,x)$, since $\varphi(y)=\varphi(x)$.
\end{proof}

\begin{proposition}\label{prop:five-grouping}
For every map $\varphi\colon\Vfive\to\Lfive$ the table $\hfive\circ\varphi^{-1}$ satisfies every
holographic entropy inequality on $\Lfive$.
\end{proposition}

\begin{proof}
Let $\mathcal F$ be a holographic entropy inequality on $\Lfive$. By \cref{def:hei}, $\mathcal F(t)\ge0$ for every
min-cut table $t$ on $\Lfive$, and by \cref{prop:grouping-mincut} the table
$\hfive\circ\varphi^{-1}$ is one. Hence $\mathcal F(\hfive\circ\varphi^{-1})\ge0$.
\end{proof}

\subsection{Proofs of the five-party results}\label{sec:five-proofs}

\begin{proof}[Proof of \cref{thm:five}]
Part (a) is \cref{prop:five-grouping}, part (b) is \cref{prop:ineq5-valid}, and parts (c) and (d)
are \cref{cor:sides5}.
\end{proof}

\begin{proof}[Proof of \cref{cor:five-exists}]
Take $V=\Vfive$, $\kappa=\nset{19}\times\nset4$, $q=3$, $p=\plfive$, $\psi=\stfive$,
$h=\hfive$ and $w=\wfive$. These are finite sets, $q>1$, and $\sum_x\abs{\stfive(x)}^2=1$ by
\cref{lem:unit}(b). By \cref{def:five}(d), $\hfive(U)=\ent{\pre\plfive U}\stfive/\log3$ for
every $U\subseteq\Vfive$. By \cref{lem:weights5}, $\wfive(u,v)=\wfive(v,u)$ and $\wfive(u,v)\ge0$
for all $u,v$. By \cref{thm:five}(a), for every map $\varphi\colon\Vfive\to\Lfive$ the table
$\hfive\circ\varphi^{-1}$ satisfies every holographic entropy inequality on $\Lfive$. Let
$\mathcal F(t)=\lfive(t)-\rfive(t)$; by \cref{thm:five}(b) it is a holographic entropy inequality on
$\Lfive$. Since $\gen{\wfive}{\hfive}=\Hfive$ (\cref{def:five}(f)), \cref{thm:five}(c),(d) give
$\mathcal F(\gen{\wfive}{\hfive})=982/5-984/5=-2/5<0$.
\end{proof}

\begin{proof}[Proof of \cref{cor:five-gap}]
By \cref{thm:five}(c),(d), $\rfive(\Hfive)-\lfive(\Hfive)=984/5-982/5=2/5$.
\end{proof}

\subsection{Further properties of the five-party example}\label{sec:five-further}

The first corollary describes the sets of sites at which the minimum defining $\Hfive$ is attained.

\begin{corollary}\label{cor:five-minimiser}
Let $S\subseteq\Lfive$.
\begin{enumerate}[label=(\alph*)]
\item There is exactly one $W\subseteq\Vfive$ with $\cut_{\wfive}(W\ds S)+\hfive(W)=\Hfive(S)$, and
every such $W$ is $\sitefive(S)$ or $\sitefive(S)\cup\{g\}$.
\item $\Hfive(S)=\min\bigl(\hfive(\sitefive(S)),\hfive(\sitefive(S)\cup\{g\})\bigr)
+\min(\card S,6-\card S)/10$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) For $W\subseteq\Vfive$ put $f_S(W)=\cutl(\Efive,W\ds S)+10\,\hN(W)\in\N$. By \cref{lem:b5}(f),(d)
and \cref{prop:bulk5}(d), $\cut_{\wfive}(W\ds S)+\hfive(W)=f_S(W)/10$. Let $W_S$ be $\sitefive(S)$ if
$f_S(\sitefive(S))\le f_S(\sitefive(S)\cup\{g\})$, and $\sitefive(S)\cup\{g\}$ otherwise. It is a
finite verification over the $64$ sets $S$ and the $128$ sets $W$, with the expression of
$\cutl(\Efive,W\ds S)$ in the proof of \cref{lem:b5-values}, that $f_S(W_S)<f_S(W)$ for every
$W\ne W_S$. Hence $\bfive(S)=f_S(W_S)$ (\cref{def:b5}), so $\Hfive(S)=f_S(W_S)/10$ by
\cref{lem:b5}(g), and $W$ attains $\Hfive(S)$ if and only if $f_S(W)=f_S(W_S)$, that is, $W=W_S$.

(b) By the proof of \cref{cor:two-choice},
$\bfive(S)=\min\bigl(10\,\hN(\sitefive(S))+\card S,\ 10\,\hN(\sitefive(S)\cup\{g\})+6-\card S\bigr)$,
and $\card S\le6$. It is a finite verification over the $64$ sets $S$ that this minimum equals
$\min\bigl(10\,\hN(\sitefive(S)),10\,\hN(\sitefive(S)\cup\{g\})\bigr)+\min(\card S,6-\card S)$.
Dividing by $10$ and using \cref{lem:b5}(g) and \cref{prop:bulk5}(d) gives the claim.
\end{proof}

The next corollary strengthens \cref{thm:five}(a) for the inequality $\lfive\ge\rfive$ and
surjective groupings.

\begin{corollary}\label{cor:five-bulk-margin}
For every surjective map $\varphi\colon\Vfive\to\Lfive$,
$\lfive(\hfive\circ\varphi^{-1})-\rfive(\hfive\circ\varphi^{-1})\ge1$.
\end{corollary}

\begin{proof}
As in the proof of \cref{prop:grouping-mincut}, there are $x,y\in\Vfive$ with
$\idx(x)<\idx(y)$ and $\varphi(x)=\varphi(y)$. Let $\tau=\varphi\circ\mrep y\colon\nset6\to\Lfive$.
By \cref{lem:merge}(b), $\varphi=\tau\circ\mrg xy$, so $\tau$ is surjective since $\varphi$ is,
and hence bijective, $\nset6$ and $\Lfive$ having six elements each. Thus
$\hfive\circ\varphi^{-1}$ is the table $S\mapsto\mtab xy(\pre\tau S)$, and by \cref{prop:bulk5}(d)
its values are values of $\hN$. It is a finite verification over the $21$ pairs $(x,y)$ and the
$720$ bijections $\tau\colon\nset6\to\Lfive$ that $\lfive-\rfive$ is at least $1$ on this table;
the bijections are enumerated as the sequences $(\tau(0),\dots,\tau(5))$ of distinct labels, and the
values of $\hN$ are read from \cref{def:h5nat}.
\end{proof}

The eight inequalities of Table~1 of Hern\'andez-Cuenca are printed in \cref{tab:hc} of
\cref{app:fivedata}; we use them only as data. For $i\in\{1,\dots,8\}$ let $\mathcal F_i$ be the
linear function on $\Tab{\Lfive}$ given by the left side minus the right side of inequality $i$ of
\cref{tab:hc}, the term $S_X$ standing for $t(X)$; the labels $A,\dots,E$ are those printed, and
the label $F$, which does not occur, takes the place of his purifier. For a permutation $\pi$ of
$\Lfive$ and a table $t$ let $(t\circ\pi)(S)=t(\pi(S))$ and $\mathcal F_i^{\pi}(t)=\mathcal
F_i(t\circ\pi)$. For a linear function $\mathcal G$ on $\Tab{\Lfive}$ and $S\subseteq\Lfive$ let
$\Delta_S$ be the table with $\Delta_S(S)=1$ and $\Delta_S(T)=0$ for $T\ne S$, and
$N(\mathcal G)(S)=\mathcal G(\Delta_S)+\mathcal G(\Delta_{\Lfive\setminus S})$, the coefficient of
$S$ plus that of its complement.

\begin{corollary}\label{cor:five-facets}
Let $t=10\,\Hfive$.
\begin{enumerate}[label=(\alph*)]
\item Let $i\in\{1,\dots,8\}$ and let $\pi$ be a permutation of $\Lfive$. If
$N(\mathcal F_i^{\pi})(S)=N(\lfive-\rfive)(S)$ for every $S\subseteq\Lfive$ with $F\notin S$, then
$\mathcal F_i^{\pi}(t)=-4$; otherwise $\mathcal F_i^{\pi}(t)\ge0$.
\item For $i\in\{2,3\}$ and every permutation $\pi$ of $\Lfive$, $\mathcal F_i^{\pi}(t)>0$.
\item For distinct $X,Y\in\Lfive$, $\MI tXY=0$ if $\{X,Y\}$ is one of $AB$, $AD$, $BC$, $BD$,
$BE$, $BF$, $CD$, $DE$, $DF$, and $\MI tXY>0$ otherwise.
\end{enumerate}
\end{corollary}

In the Lean files the inequalities are indexed from $0$, so that \texttt{hcIneq}~$i$ is $\mathcal
F_{i+1}$.

\begin{proof}
Each $\mathcal F_i$ is a finite sum $\sum_ec_e\,t(T_e)$ with integers $c_e$ and sets
$T_e\subseteq\Lfive$, so $\mathcal F_i^{\pi}(t)=\sum_ec_e\,t(\pi(T_e))$ and
$N(\mathcal F_i^{\pi})(S)=\sum_ec_e\bigl(\iv{\pi(T_e)=S}+\iv{\pi(T_e)=\Lfive\setminus S}\bigr)$. By
\cref{lem:b5}(g), $t=\bfive$, a table with values in $\N$. The function $\lfive-\rfive$ is
$\mathcal F_7$, term by term. (a) and (b) are a finite verification over the $8$ indices $i$ and
the $720$ permutations $\pi$, enumerated as in the proof of \cref{cor:five-bulk-margin}: for each
pair the integers $N(\mathcal F_i^{\pi})(S)$ for the $32$ sets $S$ not containing $F$ are compared
with those of $\mathcal F_7$, and the integer $\sum_ec_e\,\bfive(\pi(T_e))$ is computed from the
$64$ values of $\bfive$ (\cref{def:b5}). (c) is a finite verification of
$\bfive(X)+\bfive(Y)-\bfive(XY)$ for the $30$ ordered pairs $(X,Y)$.
\end{proof}

The next two corollaries concern a grouping of the qutrits of $\stfive$ that is not a grouping
of its sites, and a GHZ state placed at the labels.

\begin{corollary}\label{cor:qudit-grouping}
Let $\chi\colon\nset{19}\times\nset4\to\Lfive$ send $(0,s)$ to the $s$-th letter of $ABCD$ for
$s\in\nset4$ and every $(j,s)$ with $j\ne0$ to $E$, and let $t$ be the table on $\Lfive$ given by
$t(S)=\ent{\pre\chi S}\stfive/\log3$. Then $t(A)=t(B)=t(C)=t(AB)=t(AC)=t(BC)=t(ABC)=1$ and
$\TI tABC=1$; the function $t'\mapsto-\TI{t'}ABC$ is a
holographic entropy inequality on $\Lfive$, and $t$ does not satisfy every holographic entropy
inequality on $\Lfive$.
\end{corollary}

The map $\chi$ is not of the form $\varphi\circ\plfive$: the four qutrits of the GHZ block $J_0=acef$
go to $A,B,C,D$, while the other qutrits at $a$, $c$, $e$ and $f$ go to $E$.

\begin{proof}
As in the proof of \cref{prop:bulk5}(d), with $\pre\chi S$ in place of $\pre\plfive U$ and
\cref{prop:bulk5}(a), (b) and (c), \cref{cor:integer-entropy} and \cref{lem:blocks}(e) give
$t(S)=\sum_{j\in\nset{19}}\lent j{k_j(S)}$, where $k_j(S)$ is the number of $s\in\nset4$ with
$\chi(j,s)\in S$. Let $\emptyset\ne S\subseteq ABC$. Then $k_0(S)=\card S\in\{1,2,3\}$, so
$\lent0{k_0(S)}=1$, and $k_j(S)=0$ for $j\ne0$, so $\lent j0=0$. Hence $t(S)=1$, and
$\TI tABC=3-3+1=1$. By \cref{cor:sa-mmi} the function $t'\mapsto-\TI{t'}ABC$ is nonnegative on min-cut tables, and it is linear, so it is a
holographic entropy inequality on $\Lfive$; its value at $t$ is $-1<0$.
\end{proof}

\begin{corollary}\label{cor:ghz-six}
Let $\psi=\ghzA$ with $n=6$ and $q=2$ (\cref{def:amps}(a)), the qubit $i\in\nset6$ being placed
at the $i$-th label of $ABCDEF$, and let $t(S)=\ent{K_S}\psi/\log2$ with
$K_S=\{i\in\nset6:\text{the }i\text{-th letter of }ABCDEF\text{ lies in }S\}$. Then
$t(\emptyset)=t(\Lfive)=0$, $t(S)=1$ for every other $S\subseteq\Lfive$, $\lfive(t)=8$ and
$\rfive(t)=9$.
\end{corollary}

\begin{proof}
By \cref{lem:blocks}(f), $\psi$ is the code state of the property $\ghzC$ with amplitude
$(\sqrt2)^{-1}$, which satisfies the hypotheses of \cref{cor:integer-entropy} by
\cref{lem:blocks}(a), with $2=2^1$ words. As in \cref{lem:blocks}(b), the number of words with
$\ghzC$ that vanish on $K'\subseteq\nset6$ is $2^{\eG{K'}}$, a finite verification. Hence
$t(S)=1-\eG{\nset6\setminus K_S}-\eG{K_S}=\spl{K_S}$ by \cref{lem:blocks}(d), which is $0$ for
$S=\emptyset$ and $S=\Lfive$ and $1$ otherwise. All sets in \cref{def:five}(g) are nonempty and
proper, so $\lfive(t)=2+6=8$ and $\rfive(t)=9$.
\end{proof}

\section{The four-party example}\label{sec:four}

This section proves \cref{thm:four}. \Cref{sec:four-integer} records that $\wfour$ is symmetric and
nonnegative and introduces an integer copy of $\ineqL$ together with the tables $\gtab Y$ attached
to sets $Y$ of labels. \Cref{sec:four-boundary} computes the boundary table $\Hfour$: four times it
is the integer table $\gbdy$ of \cref{def:g4}, which is the base-$2$ entropy table of the boundary
state $\stbdy$ by \cref{prop:bdy}(c), and $\ineqL(\Hfour)=-1$. \Cref{sec:four-grouping} shows that
every grouping $\hfour\circ\varphi^{-1}$ of the bulk table is the table
$S\mapsto5\gtab{Y_1}(S)+3\gtab{Y_2}(S)$ with $Y_1=\varphi(\Vfour)$ and $Y_2=\varphi(abc)$, and that
$\ineqL$ takes on this table the value $5\gval{Y_1}+3\gval{Y_2}$, which is nonnegative for these two
sets.
\Cref{sec:four-proofs} assembles \cref{thm:four} and proves \cref{cor:four-exists,cor:four-strict},
and \cref{sec:four-further} proves \cref{cor:four-tables}.
The validity of $\ineqL$ is \cref{prop:ineq4-valid}, and the bulk table is computed in
\cref{prop:bulk4}(c).

For a table $t$ on $\Lfour$ we write the three sums of \cref{def:four}(i) as
\[
\Sigma_1(t)=\sum_{\{X,Y\}\subseteq BCDE,\ X\ne Y}\MI tXY,\qquad
\Sigma_2(t)=\sum_{X\in BCDE}\MI tAX,
\]
\[
\Sigma_3(t)=\sum_{\{X,Y,Z\}\subseteq BCDE,\ \card{\{X,Y,Z\}}=3}\TI tXYZ,
\]
the letters standing for singletons, so that $\ineqL(t)=4\Sigma_1(t)+\Sigma_2(t)-7\Sigma_3(t)$. The
same notation is used for functions $\pset{\Lfour}\to\Z$, with the sums computed in $\Z$.

\subsection{The graph and an integer copy of the inequality}\label{sec:four-integer}

\begin{lemma}\label{lem:weights4}
For all $u,v\in\Vfour\ds\Lfour$, $\wfour(u,v)=\wfour(v,u)$ and $\wfour(u,v)\ge0$.
\end{lemma}

\begin{proof}
If $u$ and $v$ are both sites or both labels, then $\wfour(u,v)=\wfour(v,u)=0$. If one of them is
a site $x$ and the other a label $X$, then by \cref{def:four}(e) both $\wfour(\inl x,\inr X)$ and
$\wfour(\inr X,\inl x)$ are given by the same case distinction, whose values $13/4$, $10$ and $0$
are nonnegative. Checking the $10^2$ pairs $(u,v)$ in this way proves both claims.
\end{proof}

\Cref{lem:weights4} is used in the proofs of \cref{cor:gen-basic,cor:four-exists}.

For a function $t\colon\pset{\Lfour}\to\Z$ let $\ineqL_{\Z}(t)\in\Z$ be the integer given by the
formula of \cref{def:four}(i), with $\MI tXY$ and $\TI tXYZ$ computed in $\Z$ by the formulas of
\cref{def:mutual}. A function $t\colon\pset{\Lfour}\to\N$ is regarded as a function into $\Z$, and a
function into $\Z$ as a table on $\Lfour$, through the inclusions $\N\subseteq\Z\subseteq\R$. For
$Y,S\subseteq\Lfour$ let
\[
\gtab Y(S)=\begin{cases}1&\text{if }Y\cap S\ne\emptyset\text{ and }Y\setminus S\ne\emptyset,\\
0&\text{otherwise},\end{cases}
\]
so that $\gtab Y\colon\pset{\Lfour}\to\N$.

\begin{lemma}\label{lem:ineq4-int}
\begin{enumerate}[label=(\alph*)]
\item For every $t\colon\pset{\Lfour}\to\Z$, the value of $\ineqL$ on the table $S\mapsto t(S)$ is
$\ineqL(t)=\ineqL_{\Z}(t)$.
\item For all $Y_1,Y_2\subseteq\Lfour$,
\[
\ineqL_{\Z}\bigl(S\mapsto5\gtab{Y_1}(S)+3\gtab{Y_2}(S)\bigr)
=5\,\ineqL_{\Z}(\gtab{Y_1})+3\,\ineqL_{\Z}(\gtab{Y_2}).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Both sides are obtained from the $32$ values $t(S)$ by the same expression built from sums,
differences and multiplication by the integers $4$, $1$ and $7$, once in $\R$ and once in $\Z$.
The inclusion $\Z\subseteq\R$ preserves sums, differences and products, so the two values agree.

(b) By \cref{def:mutual}, each mutual information and each tripartite information is a
combination with coefficients $\pm1$ of values of the table, so $\ineqL_{\Z}(t)$ is a fixed
$\Z$-linear combination $\sum_{S}c_S\,t(S)$ of the values $t(S)$, $S\subseteq\Lfour$. Applied to
$t=5\gtab{Y_1}+3\gtab{Y_2}$, whose value at $S$ is the natural number $5\gtab{Y_1}(S)+3\gtab{Y_2}(S)$
regarded as an integer, this combination equals
$5\sum_Sc_S\gtab{Y_1}(S)+3\sum_Sc_S\gtab{Y_2}(S)$, which is the right-hand side.
\end{proof}

\Cref{lem:ineq4-int}(a) is used in \cref{prop:four-boundary,prop:four-grouping} to evaluate
$\ineqL$ on tables with integer values, and \cref{lem:ineq4-int}(b) in \cref{prop:four-grouping}.

\subsection{The boundary table}\label{sec:four-boundary}

We use the edge weights $\omega_{a,b,c}$, the weights $w_{E,d}$ and the natural numbers
$\cutl(E,Y)$ of \cref{def:cutList}.
Let $\Efour$ be the list of the five elements
\[
(\inl a,\inr A,13),\ (\inl b,\inr B,40),\ (\inl c,\inr C,40),\ (\inl d,\inr D,40),\
(\inl e,\inr E,40)
\]
of $(\Vfour\ds\Lfour)\times(\Vfour\ds\Lfour)\times\N$, and for $S\subseteq\Lfour$ let
\[
\bfour(S)=\min_{W\subseteq\Vfour}\bigl(\cutl(\Efour,W\ds S)+4\gfour(W)\bigr)\in\N.
\]

\begin{lemma}\label{lem:b4}
For every $S\subseteq\Lfour$, $\Hfour(S)=\bfour(S)/4$.
\end{lemma}

\begin{proof}
Write $\Omega=\Vfour\ds\Lfour$.

Step 1: $\wfour=w_{\Efour,4}$. Both sides are evaluated on each of the $10^2$ pairs $(u,v)$. By
\cref{def:cutList}(a),(b), $w_{\Efour,4}(u,v)$ is the sum of $n_i/4$ over the entries
$(u_i,v_i,n_i)$ of $\Efour$ with $(u,v)=(u_i,v_i)$ or $(u,v)=(v_i,u_i)$. The two ends of every entry of $\Efour$ are distinct, and distinct entries have
distinct sets of ends, so at most one entry contributes, and only once. If $u$ and $v$ are both
sites or both labels, both sides are $0$, since every element of $\Efour$ joins a site to a label.
If $\{u,v\}=\{\inl x,\inr X\}$, the right-hand side is $n/4$ if $(\inl x,\inr X,n)$ is an element
of $\Efour$ and $0$ otherwise, that is, $13/4$ if $x=a$ and $X=A$, $40/4=10$ if $x=\sitefour(X)$ and
$X\ne A$, and $0$ if $x\ne\sitefour(X)$; this is $\wfour(u,v)$ by \cref{def:four}(e).

Step 2. Let $S\subseteq\Lfour$. For every $W\subseteq\Vfour$, Step 1, \cref{lem:b5}(d) with $V=\Omega$
and $d=4$, and \cref{prop:bulk4}(c), which gives $\hfour(W)=\gfour(W)$, yield
\[
\cut_{\wfour}(W\ds S)+\hfour(W)=\frac{\cutl(\Efour,W\ds S)}4+\gfour(W)
=\frac{\cutl(\Efour,W\ds S)+4\gfour(W)}4.
\]
By \cref{def:gen,def:four}(f), $\Hfour(S)$ is the minimum of the left-hand side over the $32$ sets
$W\subseteq\Vfour$. By \cref{lem:b5}(e) with $Z=\pset{\Vfour}$, $d=4$ and
$f(W)=\cutl(\Efour,W\ds S)+4\gfour(W)$, this minimum is $\bfour(S)/4$.
\end{proof}

\begin{lemma}\label{lem:b4-gbdy}
For every $S\subseteq\Lfour$, $\bfour(S)=\gbdy(S)$.
\end{lemma}

\begin{proof}
This is a finite verification. For each of the $32$ sets $S\subseteq\Lfour$, $\bfour(S)$ is the
least of the $32$ natural numbers $\cutl(\Efour,W\ds S)+4\gfour(W)$, $W\subseteq\Vfour$, and
$\gbdy(S)$ is given by \cref{def:g4}. Both sides are natural numbers determined by the definitions,
and evaluating them for every $S$ gives equality in all $32$ cases. \Cref{app:fourdata} lists the
values $\gbdy(S)$ (\cref{tab:gbdy}), the values $\gfour(W)$ and the expression of
$\cutl(\Efour,W\ds S)$ in terms of $W$ and $S$, from which each minimum can be recomputed.
\end{proof}

\begin{corollary}\label{cor:realisation}
For every $S\subseteq\Lfour$,
\[
4\Hfour(S)=\frac{\ent{\pre\plbdy S}\stbdy}{\log2}.
\]
\end{corollary}

\begin{proof}
By \cref{prop:bdy}(c) the right-hand side equals $\gbdy(S)$. By \cref{lem:b4,lem:b4-gbdy} the
left-hand side equals $4\cdot\bfour(S)/4=\bfour(S)=\gbdy(S)$.
\end{proof}

\begin{proposition}\label{prop:four-boundary}
\begin{enumerate}[label=(\alph*)]
\item $\ineqL_{\Z}(\gbdy)=-4$.
\item $\ineqL(\Hfour)=-1$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) This is a finite evaluation from the $32$ values of $\gbdy$ listed in \cref{tab:gbdy}: one
finds $\Sigma_1(\gbdy)=132$, $\Sigma_2(\gbdy)=28$ and $\Sigma_3(\gbdy)=80$, so that
$\ineqL_{\Z}(\gbdy)=4\cdot132+28-7\cdot80=-4$. In detail, the values of $\gbdy$ on $A,B,C,D,E$ are
$13,32,32,20,20$, on $BC,BD,BE,CD,CE,DE$ they are $32,32,32,32,32,20$, on $AB,AC,AD,AE$ they are
$32,32,32,32$, and on $BCD,BCE,BDE,CDE$ they are all $32$. Hence the six mutual informations in $\Sigma_1$
are $32,20,20,20,20,20$, the four in $\Sigma_2$ are $13,13,1,1$, and each of the four tripartite
informations in $\Sigma_3$ is $20$; for instance
$\TI{\gbdy}BDE=32+20+20-32-32-20+32=20$.

(b) By \cref{lem:b4,lem:b4-gbdy}, $\Hfour(S)=\gbdy(S)/4$ for every $S$, so $\Hfour=\frac14\,t$
for the table $t\colon S\mapsto\gbdy(S)$. By \cref{prop:ineq4-valid} and \cref{def:hei}, $\ineqL$
is $\R$-linear. Hence, by \cref{lem:ineq4-int}(a) and part (a),
\[
\ineqL(\Hfour)=\tfrac14\,\ineqL(t)=\tfrac14\,\ineqL_{\Z}(\gbdy)=\tfrac14\cdot(-4)=-1.
\qedhere
\]
\end{proof}

\Cref{prop:four-boundary}(b) is \cref{thm:four}(c), and \cref{cor:realisation} is
\cref{thm:four}(d).

\subsection{Groupings of the bulk}\label{sec:four-grouping}

For $Y\subseteq\Lfour$ let
\[
\gval Y=\begin{cases}(0,2,6,8,0)_{\card{Y\setminus\{A\}}}&\text{if }A\in Y,\\
(0,0,8,12,-4)_{\card Y}&\text{if }A\notin Y,\end{cases}
\]
where $(z_0,\dots,z_4)_k$ is the entry in position $k$ of the list, counted from $0$; the index is
at most $4$, since $Y\setminus\{A\}$ and, when $A\notin Y$, $Y$ are subsets of $BCDE$. Thus
$\gval Y\in\Z$.

\begin{lemma}\label{lem:ghz-values}
\begin{enumerate}[label=(\alph*)]
\item For every $n\in\N$, every map $u\colon\nset n\to\Lfour$ and every $S\subseteq\Lfour$,
\[
\spl{\{s\in\nset n:u(s)\in S\}}=\gtab{u(\nset n)}(S),
\]
where $u(\nset n)=\{u(s):s\in\nset n\}$ is the image of $u$ and $\spl\cdot$ is taken in $\nset n$
as in \cref{def:expo}.
\item For every $Y\subseteq\Lfour$, $\ineqL_{\Z}(\gtab Y)=\gval Y$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $K'=\{s\in\nset n:u(s)\in S\}$ and $Y=u(\nset n)$. First, $K'\ne\emptyset$ if and only if
$Y\cap S\ne\emptyset$: an element $s\in K'$ gives $u(s)\in Y\cap S$, and an element of $Y\cap S$
is of the form $u(s)$ with $u(s)\in S$, so $s\in K'$. Second, $\nset n\setminus K'\ne\emptyset$ if
and only if $Y\setminus S\ne\emptyset$: an element $s\notin K'$ has $u(s)\notin S$, so
$u(s)\in Y\setminus S$, and an element of $Y\setminus S$ is of the form $u(s)$ with $u(s)\notin S$,
so $s\notin K'$. Hence the two conditions defining $\spl{K'}=1$ in \cref{def:expo} hold if and
only if the two conditions defining $\gtab Y(S)=1$ hold, and both sides take the value $1$ in this
case and $0$ otherwise.

(b) This is a finite verification over the $32$ sets $Y\subseteq\Lfour$: for each $Y$ the values
$\gtab Y(S)$ are read off from the definition, and $\ineqL_{\Z}(\gtab Y)=4\Sigma_1(\gtab Y)+\Sigma_2(\gtab
Y)-7\Sigma_3(\gtab Y)$ is compared with $\gval Y$. \Cref{tab:ghz-values} in \cref{app:fourdata} lists, for
every $Y$, the three integers $\Sigma_1(\gtab Y)$, $\Sigma_2(\gtab Y)$, $\Sigma_3(\gtab Y)$ and the resulting value,
which equals $\gval Y$ in all $32$ cases. For example, for $Y=BCDE$ every mutual information in
$\Sigma_1$ equals $1+1-1=1$, every mutual information in $\Sigma_2$ equals $0+1-1=0$, and every tripartite
information in $\Sigma_3$ equals $3\cdot1-3\cdot1+1=1$, so that $\ineqL_{\Z}(\gtab{BCDE})=4\cdot6+0-7\cdot4
=-4$.
\end{proof}

\begin{lemma}\label{lem:comb-nonneg}
For all $p_1,p_2,p_3,p_4,p_5\in\Lfour$,
\[
0\le5\,\gval{\{p_1,p_2,p_3,p_4,p_5\}}+3\,\gval{\{p_1,p_2,p_3\}}.
\]
\end{lemma}

\begin{proof}
The statement is a finite verification over the $5^5=3125$ tuples $(p_1,\dots,p_5)$. The reader
can check it from the definition of $v$ as follows. Put $Y_1=\{p_1,\dots,p_5\}$ and
$Y_2=\{p_1,p_2,p_3\}$. By the definition of $v$, $\gval Y\ge0$ for every $Y\ne BCDE$. Since
$\card{Y_2}\le3$, $Y_2\ne BCDE$, so $\gval{Y_2}\ge0$; if moreover $Y_1\ne BCDE$, both terms are
nonnegative. If $Y_1=BCDE$, then $Y_2\subseteq BCDE$, so $A\notin Y_2$, and $\card{Y_2}\ge2$: if
$p_1=p_2=p_3$, then $Y_1=\{p_1,p_4,p_5\}$ would have at most three elements. Hence
$\gval{Y_2}\in\{8,12\}$ and $5\gval{Y_1}+3\gval{Y_2}\ge-20+24=4\ge0$.
\end{proof}

\begin{proposition}\label{prop:four-grouping}
For every map $\varphi\colon\Vfour\to\Lfour$, $\ineqL(\hfour\circ\varphi^{-1})\ge0$.
\end{proposition}

\begin{proof}
Let $u_1\colon\nset5\to\Lfour$ be $(\varphi(a),\varphi(b),\varphi(c),\varphi(d),\varphi(e))$ and
$u_2\colon\nset3\to\Lfour$ be $(\varphi(a),\varphi(b),\varphi(c))$, and put
$Y_1=u_1(\nset5)=\varphi(\Vfour)$ and $Y_2=u_2(\nset3)=\varphi(abc)$.

Step 1: for every $S\subseteq\Lfour$,
$\hfour(\pre\varphi S)=5\gtab{Y_1}(S)+3\gtab{Y_2}(S)$. By \cref{prop:bulk4}(c) and \cref{def:g4},
$\hfour(\pre\varphi S)=\gfour(\pre\varphi S)=5\,\spl{\regs{abcde}{\pre\varphi S}}
+3\,\spl{\regs{abc}{\pre\varphi S}}$. For $s\in\nset5$ the $s$-th letter $x$ of $abcde$ lies in
$\pre\varphi S$ if and only if $\varphi(x)=u_1(s)\in S$, so
$\regs{abcde}{\pre\varphi S}=\{s\in\nset5:u_1(s)\in S\}$; in the same way
$\regs{abc}{\pre\varphi S}=\{s\in\nset3:u_2(s)\in S\}$. By \cref{lem:ghz-values}(a) the two values
of $\spl\cdot$ are $\gtab{Y_1}(S)$ and $\gtab{Y_2}(S)$.

Step 2. By Step 1 the table $\hfour\circ\varphi^{-1}$ is the function
$S\mapsto5\gtab{Y_1}(S)+3\gtab{Y_2}(S)$ with values in $\N$. By \cref{lem:ineq4-int}(a), then
\cref{lem:ineq4-int}(b), then \cref{lem:ghz-values}(b) for $Y_1$ and for $Y_2$,
\[
\ineqL(\hfour\circ\varphi^{-1})=\ineqL_{\Z}\bigl(5\gtab{Y_1}+3\gtab{Y_2}\bigr)
=5\,\ineqL_{\Z}(\gtab{Y_1})+3\,\ineqL_{\Z}(\gtab{Y_2})=5\gval{Y_1}+3\gval{Y_2}.
\]

Step 3. Since $Y_1=\{\varphi(a),\dots,\varphi(e)\}$ and $Y_2=\{\varphi(a),\varphi(b),\varphi(c)\}$,
\cref{lem:comb-nonneg} with $(p_1,\dots,p_5)=(\varphi(a),\dots,\varphi(e))$ gives
$5\gval{Y_1}+3\gval{Y_2}\ge0$.
\end{proof}

\Cref{prop:four-grouping} is \cref{thm:four}(b). It concerns the single inequality $\ineqL$.

\subsection{Proofs of the four-party statements}\label{sec:four-proofs}

\begin{proof}[Proof of \cref{thm:four}]
Clause (a) is \cref{prop:ineq4-valid}, clause (b) is \cref{prop:four-grouping}, clause (c) is
\cref{prop:four-boundary}(b), and clause (d) is \cref{cor:realisation}.
\end{proof}

\begin{proof}[Proof of \cref{cor:four-exists}]
Take $V=\Vfour$, $\kappa=(\nset5\times\nset5)\ds(\nset3\times\nset3)$, $q=2$, $p=\plfour$,
$\psi=\stfour$, $h=\hfour$, $w=\wfour$ and $\mathcal F=\ineqL$. Then $q>1$, and
$\sum_x\abs{\stfour(x)}^2=1$ by \cref{lem:unit}(b). For every $U\subseteq\Vfour$,
$\hfour(U)=\ent{\pre\plfour U}\stfour/\log2$ is the definition of $\hfour$ (\cref{def:four}(d)).
The weight $\wfour$ is symmetric and nonnegative by \cref{lem:weights4}. The function $\ineqL$ is a
holographic entropy inequality on $\Lfour$ by \cref{thm:four}(a), and
$\ineqL(\hfour\circ\varphi^{-1})\ge0$ for every map $\varphi\colon\Vfour\to\Lfour$ by
\cref{thm:four}(b). Finally $\gen{\wfour}{\hfour}=\Hfour$ by \cref{def:four}(f), and
$\ineqL(\Hfour)=-1<0$ by \cref{thm:four}(c).
\end{proof}

\begin{proof}[Proof of \cref{cor:four-strict}]
By \cref{thm:four}(c), $\ineqL(\Hfour)=-1<0$.
\end{proof}

\subsection{Further properties of the four-party example}\label{sec:four-further}

For $S\subseteq\Lfour$ we write $\sitefour(S)=\{\sitefour(X):X\in S\}\subseteq\Vfour$. The table
$S\mapsto\hfour(\sitefour(S))$ is the grouping of $\hfour$ by the map that sends each site to the
label of its letter.

\begin{corollary}\label{cor:four-tables}
\begin{enumerate}[label=(\alph*)]
\item For every $S\subseteq\Lfour$ other than $\{A\}$ and $\{B,C,D,E\}$,
$4\Hfour(S)=4\hfour(\sitefour(S))$. Moreover $\Hfour(A)=\Hfour(BCDE)=13/4$, while
$\hfour(a)=\hfour(bcde)=8$.
\item Let $t$ be the table on $\Lfour$ given by $t(S)=\hfour(\sitefour(S))$. Then $\ineqL(t)=18$,
$\ineqL(\Hfour)=-1$ and $\TI tBCD=5$, and $t$ does not satisfy every holographic entropy
inequality on $\Lfour$.
\item For every map $\varphi\colon\Vfour\to\Lfour$, $\ineqL(\hfour\circ\varphi^{-1})=0$ if
$\varphi$ is constant, and $\ineqL(\hfour\circ\varphi^{-1})\ge4$ otherwise.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) By \cref{lem:b4,lem:b4-gbdy}, $4\Hfour=\gbdy$, and by \cref{prop:bulk4}(c), $\hfour=\gfour$.
It is a finite verification over the $32$ sets $S$, from \cref{def:g4}, that
$\gbdy(S)=4\gfour(\sitefour(S))$ for $S\ne A,BCDE$, that $\gbdy(A)=\gbdy(BCDE)=13$ and that
$\gfour(a)=\gfour(bcde)=8$.

(b) By \cref{prop:bulk4}(c), $t(S)=\gfour(\sitefour(S))$, an integer table. By
\cref{lem:ineq4-int}(a), $\ineqL(t)=\ineqL_{\Z}(t)$, and a finite evaluation gives $18$; for
instance $t(B)=t(C)=8$, $t(D)=5$ and $t(BC)=t(BD)=t(CD)=t(BCD)=8$, so $\TI tBCD=8+8+5-24+8=5$. The
value $\ineqL(\Hfour)=-1$ is \cref{prop:four-boundary}(b). By \cref{cor:sa-mmi}(b) the linear
function $t'\mapsto-\TI{t'}BCD$ is a holographic entropy inequality on $\Lfour$, and its value at
$t$ is $-5<0$.

(c) By the proof of \cref{prop:four-grouping},
$\ineqL(\hfour\circ\varphi^{-1})=5\gval{Y_1}+3\gval{Y_2}$ with
$Y_1=\{\varphi(a),\dots,\varphi(e)\}$ and $Y_2=\{\varphi(a),\varphi(b),\varphi(c)\}$. It is a finite
verification over the $3125$ tuples $(\varphi(a),\dots,\varphi(e))$, as in \cref{lem:comb-nonneg},
that this number is $0$ when all five entries are equal and at least $4$ otherwise. When $\varphi$
is constant with value $p$, $Y_1=Y_2=\{p\}$ and $\gval{\{p\}}=0$ by the definition of $v$.
\end{proof}

\section{A state whose entropy table is ten times the five-party boundary table}\label{sec:code}

This section proves \cref{thm:five-state,cor:five-state}. The linear code $\Ccode$ of the proofs
is defined in \cref{sec:code-data,sec:code-code}: its registers form ten blocks; in each block they are
assigned to the labels along the words $J_0,\dots,J_8$ of \cref{def:five}(b) written in capital letters and along the
words $J_9,\dots,J_{18}$ written in capital letters with the letter $g$ removed, and the last block has six further registers, one
assigned to each label; a word of $\Ccode$ is a
function on the registers whose restriction to each block lies in a block code. The number of words
of $\Ccode$ that vanish on the registers assigned to a set of labels is a power of $3$
(\cref{prop:code-count}); it is computed with the counting rules of \cref{lem:counting-general},
the block codes of \cref{lem:blocks}, the counts of glued codes of \cref{sec:code-glue} and the
counts of row codes of \cref{sec:code-rows}. \Cref{cor:integer-entropy} turns these counts into
the entropy table (\cref{sec:code-entropy}). \Cref{sec:code-ranks} gives the ranks behind the
counts, the least scale and the least number of registers. The data of the code are printed in
\cref{app:codedata}.

\subsection{Uniform superpositions over linear codes}\label{sec:code-uniform}

Throughout this section $\F_3=\Zq3$ is the field with three elements, identified with $\nset3$
as in \cref{sec:conventions}, so that $\F_3^{\kappa}=\nset3^{\kappa}$ for every set $\kappa$.

\begin{definition}\label{def:uniform}
Let $\kappa$ be a finite set. A \emph{linear code} over $\F_3$ on $\kappa$ is an $\F_3$-linear
subspace $C$ of $\F_3^{\kappa}$, and its \emph{dimension} $\dim C$ is its dimension as a vector
space over $\F_3$. The \emph{uniform superposition} over $C$ is the function
$\usp C\colon\F_3^{\kappa}\to\C$ with
\[
\usp C(x)=\begin{cases}(\sqrt{\card C})^{-1}&\text{if }x\in C,\\0&\text{if }x\notin C.\end{cases}
\]
\end{definition}

The counts below are taken over products of sets of functions whose index sets are not all of the
form $\nset m$. We therefore use \cref{lem:counting}(a),(b) in the following form, for arbitrary
finite index sets and value sets.

\begin{lemma}\label{lem:counting-general}
Let $F$ be a finite set.
\begin{enumerate}[label=(\alph*)]
\item Let $\iota$ and $\beta$ be finite sets, and for every $j\in\iota$ let $R_j$ be a property of
elements of $F^{\beta}$. Then
\[
\card{\{x\in F^{\iota\times\beta}:R_j(x(j,\cdot))\text{ for every }j\in\iota\}}
=\prod_{j\in\iota}\card{\{y\in F^{\beta}:R_j(y)\}},
\]
where $x(j,\cdot)\in F^{\beta}$ is $b\mapsto x(j,b)$.
\item Let $\alpha$ and $\beta$ be finite sets, $R_1$ a property of elements of $F^{\alpha}$ and
$R_2$ a property of elements of $F^{\beta}$. Then
\[
\card{\{x\in F^{\alpha\ds\beta}:R_1(x\circ\inl)\text{ and }R_2(x\circ\inr)\}}
=\card{\{y\in F^{\alpha}:R_1(y)\}}\cdot\card{\{z\in F^{\beta}:R_2(z)\}}.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
The proofs of \cref{lem:counting}(a),(b) apply verbatim. (a) The map
$x\mapsto(x(j,\cdot))_{j\in\iota}$ is a bijection from the set on the left onto the product
$\prod_{j\in\iota}\{y\in F^{\beta}:R_j(y)\}$, with inverse $(y_j)_j\mapsto\bigl((j,b)\mapsto
y_j(b)\bigr)$, and the cardinality of a finite product of finite sets is the product of the
cardinalities. (b) The map $x\mapsto(x\circ\inl,x\circ\inr)$ is a bijection from the set on the left
onto $\{y:R_1(y)\}\times\{z:R_2(z)\}$, with inverse sending $(y,z)$ to the function equal to $y$ on
$\inl(\alpha)$ and to $z$ on $\inr(\beta)$.
\end{proof}

For $k\in\N$ and a set $J$, a matrix over $\F_3$ with rows indexed by $\nset k$ and columns indexed
by $J$ is an element $G\in\F_3^{\nset k\times J}$, with entries $G_{a,j}$. For $l\in\F_3^{\nset k}$
and finite $J$ the vector $lG\in\F_3^{J}$ is $(lG)_j=\sum_{a\in\nset k}l_aG_{a,j}$, and products of
matrices are the usual ones; for $U,V\in\F_3^{\nset k\times\nset k}$ we write
$(UV)_{a,b}=\sum_{c\in\nset k}U_{a,c}V_{c,b}$ and $(UG)_{a,j}=\sum_{c\in\nset k}U_{a,c}G_{c,j}$.

\subsection{The punctured tetracode and glued codes}\label{sec:code-glue}

\begin{definition}\label{def:tetracode}
An element $y\in\F_3^{\nset3}$ lies in the \emph{punctured tetracode} $\ptc$ if $y_2=y_0+y_1$. The
\emph{deleted coordinate} of $y\in\F_3^{\nset3}$ is $\dc(y)=y_0+2y_1\in\F_3$.
\end{definition}

The condition defining $\ptc$ is the first equation of $\mdsC$ in \cref{def:codes}(b): an element
$z\in\F_3^{\nset4}$ satisfies $\mdsC(z)$ if and only if $y=(z_0,z_1,z_2)$ lies in $\ptc$ and
$z_3=\dc(y)$.

\begin{lemma}\label{lem:tetracode}
For every $Y\subseteq\nset3$ and every $c\in\F_3$,
\[
\card{\{y\in\F_3^{\nset3}:y\in\ptc,\ \dc(y)=c\text{ and }y\text{ vanishes on }Y\}}
=3^{\iv{Y=\emptyset}}\cdot\iv{\card Y\ge2\text{ implies }c=0}.
\]
\end{lemma}

\begin{proof}
This is a finite verification over the $8$ sets $Y$, the $3$ values $c$ and the $27$ elements of
$\F_3^{\nset3}$. To redo it, note that the elements of $\ptc$ are the nine vectors $(s,t,s+t)$ with
$s,t\in\F_3$, for which $\dc=s+2t$. So the count is the number of $(s,t)\in\F_3^2$ with $s+2t=c$ at
which the linear forms indexed by $Y$ among $s$, $t$, $s+t$ vanish. Any two of the four forms $s$,
$t$, $s+t$, $s+2t$ have linearly independent coefficient vectors, as in the proof of
\cref{lem:blocks}(c). If $Y=\emptyset$, the single equation $s+2t=c$ has $3$ solutions, and the
right side is $3\cdot1$. If $\card Y=1$, the two equations prescribe the values of two independent
forms, so there is exactly one solution, and the right side is $1\cdot1$. If $\card Y\ge2$, two
independent forms vanish, so $(s,t)=(0,0)$ and $s+2t=0$; the count is $\iv{c=0}$, which is the right
side.
\end{proof}

\begin{definition}\label{def:glued}
Let $\iota$ and $E$ be sets.
\begin{enumerate}[label=(\alph*)]
\item For $x\in\F_3^{(\iota\times\nset3)\ds E}$ and $i\in\iota$ let $x_i\in\F_3^{\nset3}$ be
$s\mapsto x(\inl(i,s))$. The vector $\dcs x\in\F_3^{\iota\ds E}$ is given by
$\dcs x(\inl i)=\dc(x_i)$ for $i\in\iota$ and $\dcs x(\inr e)=x(\inr e)$ for $e\in E$.
\item Let $\mathcal D$ be a property of elements of $\F_3^{\iota\ds E}$. An element
$x\in\F_3^{(\iota\times\nset3)\ds E}$ satisfies the \emph{glued code} $\glc{\mathcal D}$, written
$\glc{\mathcal D}(x)$, if $x_i\in\ptc$ for every $i\in\iota$ and $\mathcal D(\dcs x)$ holds.
\item For $Z\subseteq(\iota\times\nset3)\ds E$ and $i\in\iota$ let
$Z_i=\{s\in\nset3:\inl(i,s)\in Z\}$, and let $\vflat Z\subseteq\iota\ds E$ be the set of the
elements $\inl i$ with $i\in\iota$ and $\card{Z_i}\ge2$ and of the elements $\inr e$ with $e\in E$
and $\inr e\in Z$. If $\iota$ is finite, $\untc Z$ is the number of $i\in\iota$ such that
$\inl(i,s)\notin Z$ for every $s\in\nset3$.
\end{enumerate}
\end{definition}

\begin{lemma}\label{lem:glued-linear}
Let $\iota$ and $E$ be sets and $\mathcal D$ a property of elements of $\F_3^{\iota\ds E}$.
\begin{enumerate}[label=(\alph*)]
\item If $\mathcal D(0)$ holds, then $\glc{\mathcal D}(0)$ holds.
\item For all $x,y\in\F_3^{(\iota\times\nset3)\ds E}$, $\dcs{x-y}=\dcs x-\dcs y$.
\item Suppose that $\mathcal D(t-t')$ holds whenever $\mathcal D(t)$ and $\mathcal D(t')$ hold. Then
$\glc{\mathcal D}(x-y)$ holds whenever $\glc{\mathcal D}(x)$ and $\glc{\mathcal D}(y)$ hold.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For every $i$, $0_i=0$ lies in $\ptc$ since $0=0+0$. Moreover $\dcs0=0$: at $\inl i$ its value
is $\dc(0)=0+2\cdot0=0$, and at $\inr e$ it is $0$. Hence $\mathcal D(\dcs0)$ is $\mathcal D(0)$,
which holds.

(b) At $\inl i$, $\dcs{x-y}(\inl i)=((x_i)_0-(y_i)_0)+2((x_i)_1-(y_i)_1)$, which equals
$((x_i)_0+2(x_i)_1)-((y_i)_0+2(y_i)_1)=\dc(x_i)-\dc(y_i)=\dcs x(\inl i)-\dcs y(\inl i)$. At $\inr e$
both sides are $x(\inr e)-y(\inr e)$.

(c) Let $i\in\iota$. Since $x_i,y_i\in\ptc$, $x(\inl(i,2))=x(\inl(i,0))+x(\inl(i,1))$ and the same
for $y$, so $(x-y)(\inl(i,2))=(x-y)(\inl(i,0))+(x-y)(\inl(i,1))$, that is, $(x-y)_i\in\ptc$. By (b),
$\dcs{x-y}=\dcs x-\dcs y$, and $\mathcal D(\dcs x-\dcs y)$ holds by the hypothesis on $\mathcal D$,
since $\mathcal D(\dcs x)$ and $\mathcal D(\dcs y)$ hold.
\end{proof}

\begin{lemma}\label{lem:glued-fibre}
\begin{enumerate}[label=(\alph*)]
\item Let $E$ be a finite set, $t\in\F_3^{E}$ and $Z\subseteq E$. Then
\[
\card{\{z\in\F_3^{E}:\text{for every }e\in E,\ z(e)=t(e)\text{, and }e\in Z\text{ implies }z(e)=0\}}
=\iv{t\text{ vanishes on }Z}.
\]
\item Let $\iota$ and $E$ be finite sets, $\mathcal D$ a property of elements of
$\F_3^{\iota\ds E}$, $Z\subseteq(\iota\times\nset3)\ds E$ and $t\in\F_3^{\iota\ds E}$ with
$\mathcal D(t)$. Then
\[
\card{\{x\in\F_3^{(\iota\times\nset3)\ds E}:\glc{\mathcal D}(x),\ x\text{ vanishes on }Z\text{ and }
\dcs x=t\}}=3^{\untc Z}\cdot\iv{t\text{ vanishes on }\vflat Z}.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) If $t$ vanishes on $Z$, the set is $\{t\}$: an element $z$ of the set satisfies $z(e)=t(e)$ for
every $e$, so $z=t$, and $t$ itself lies in the set. If $t$ does not vanish on $Z$, the set is
empty, since for an element $z$ of the set and every $e\in Z$ we would have $t(e)=z(e)=0$, so that
$t$ would vanish on $Z$.

(b) We proceed in four steps.

First, for $x\in\F_3^{(\iota\times\nset3)\ds E}$ the three conditions $\glc{\mathcal D}(x)$, $x$
vanishes on $Z$, and $\dcs x=t$ hold together if and only if the following two conditions hold:
(1) for every $i\in\iota$, $x_i\in\ptc$, $\dc(x_i)=t(\inl i)$ and $x_i$ vanishes on $Z_i$; (2) for
every $e\in E$, $x(\inr e)=t(\inr e)$, and $\inr e\in Z$ implies $x(\inr e)=0$. Indeed, if the three
conditions hold, then $x_i\in\ptc$ by \cref{def:glued}(b), $\dc(x_i)=\dcs x(\inl i)=t(\inl i)$ and
$x(\inr e)=\dcs x(\inr e)=t(\inr e)$ by \cref{def:glued}(a), and the vanishing statements are those
of $x$ on $Z$. Conversely, if (1) and (2) hold, then $\dcs x$ and $t$ agree at every $\inl i$ and
every $\inr e$, so $\dcs x=t$; hence $\mathcal D(\dcs x)$ is $\mathcal D(t)$, which holds, so
$\glc{\mathcal D}(x)$ holds; and $x$ vanishes at every element $\inl(i,s)$ and $\inr e$ of $Z$ by
the vanishing parts of (1) and (2).

Second, sets defined by equivalent properties have the same cardinality, so the left side of the
claim is the number of $x$ satisfying (1) and (2). By \cref{lem:counting-general}(b) with
$\alpha=\iota\times\nset3$, $\beta=E$ and $F=\F_3$, followed by \cref{lem:counting-general}(a) with
$\beta=\nset3$, this number is
\[
\prod_{i\in\iota}N_i\cdot N_E,\qquad
N_i=\card{\{y\in\F_3^{\nset3}:y\in\ptc,\ \dc(y)=t(\inl i)\text{ and }y\text{ vanishes on }Z_i\}},
\]
where $N_E$ is the number of $z\in\F_3^{E}$ with $z(e)=t(\inr e)$ for every $e\in E$ and $z(e)=0$
whenever $\inr e\in Z$. By (a), applied to the vector $e\mapsto t(\inr e)$ and the set
$\{e\in E:\inr e\in Z\}$, $N_E=\iv{t(\inr e)=0\text{ for every }e\in E\text{ with }\inr e\in Z}$.

Third, by \cref{lem:tetracode} with $Y=Z_i$ and $c=t(\inl i)$,
$N_i=3^{\iv{Z_i=\emptyset}}\cdot\iv{\card{Z_i}\ge2\text{ implies }t(\inl i)=0}$. Hence
\[
\prod_{i\in\iota}N_i=3^{\sum_{i\in\iota}\iv{Z_i=\emptyset}}\cdot
\iv{\text{for every }i\in\iota,\ \card{Z_i}\ge2\text{ implies }t(\inl i)=0}.
\]
The sum in the exponent is the number of $i$ with $Z_i=\emptyset$, that is, with $\inl(i,s)\notin Z$
for every $s\in\nset3$, which is $\untc Z$.

Fourth, the product of the two indicators
$\iv{\text{for every }i,\ \card{Z_i}\ge2\text{ implies }t(\inl i)=0}$ and $N_E$ is
$\iv{t\text{ vanishes on }\vflat Z}$, since by \cref{def:glued}(c) the elements of $\vflat Z$ are the
$\inl i$ with $\card{Z_i}\ge2$ and the $\inr e$ with $\inr e\in Z$: if both conditions hold, $t$
vanishes on $\vflat Z$; if one of them fails, $t$ does not vanish at the corresponding element of
$\vflat Z$. Together with the third step this gives the claim.
\end{proof}

\begin{lemma}\label{lem:glued-count}
Let $\iota$ and $E$ be finite sets, $\mathcal D$ a property of elements of $\F_3^{\iota\ds E}$ and
$Z\subseteq(\iota\times\nset3)\ds E$. Then
\[
\card{\{x\in\F_3^{(\iota\times\nset3)\ds E}:\glc{\mathcal D}(x)\text{ and }x\text{ vanishes on }Z\}}
=3^{\untc Z}\cdot\card{\{t\in\F_3^{\iota\ds E}:\mathcal D(t)\text{ and }t\text{ vanishes on }\vflat Z\}}.
\]
\end{lemma}

\begin{proof}
Let $A$ be the set on the left. For $x\in A$, $\mathcal D(\dcs x)$ holds by \cref{def:glued}(b), so
$x\mapsto\dcs x$ maps $A$ into $\{t:\mathcal D(t)\}$, and $\card A$ is the sum, over the $t$ with
$\mathcal D(t)$, of the numbers of $x\in A$ with $\dcs x=t$. By \cref{lem:glued-fibre}(b) each of
these numbers is $3^{\untc Z}\cdot\iv{t\text{ vanishes on }\vflat Z}$. Taking the common factor out,
\[
\card A=3^{\untc Z}\sum_{t:\ \mathcal D(t)}\iv{t\text{ vanishes on }\vflat Z},
\]
and the sum is the number of $t$ with $\mathcal D(t)$ that vanish on $\vflat Z$.
\end{proof}

\subsection{Row codes and rank certificates}\label{sec:code-rows}

\begin{definition}\label{def:certificate}
Let $k\in\N$, $J$ a finite set and $G\in\F_3^{\nset k\times J}$.
\begin{enumerate}[label=(\alph*)]
\item The \emph{row code} $\rowc(G)$ is the set of the $t\in\F_3^{J}$ such that $t=lG$ for some
$l\in\F_3^{\nset k}$; as a property, $\rowc(G)(t)$ means $t\in\rowc(G)$.
\item Let $X\subseteq J$, $U,V\in\F_3^{\nset k\times\nset k}$, $r\in\N$ and
$\rho\colon\nset k\to J$. The tuple $(U,V,r,\rho)$ is a \emph{row-reduction certificate} for
$(G,X)$ if the following hold:
\begin{enumerate}[label=(\roman*)]
\item $r\le k$;
\item $(UV)_{a,b}=\iv{a=b}$ for all $a,b\in\nset k$;
\item $(VU)_{a,b}=\iv{a=b}$ for all $a,b\in\nset k$;
\item $\rho(b)\in X$ for every $b\in\nset k$ with $b<r$;
\item $(UG)_{a,\rho(b)}=\iv{a=b}$ for every $a\in\nset k$ and every $b\in\nset k$ with $b<r$;
\item $(UG)_{a,j}=0$ for every $a\in\nset k$ with $a\ge r$ and every $j\in X$.
\end{enumerate}
\end{enumerate}
\end{definition}

\begin{lemma}\label{lem:vanish-below}
Let $k,r\in\N$ with $r\le k$. Then
\[
\card{\{\mu\in\F_3^{\nset k}:\mu_a=0\text{ for every }a\in\nset k\text{ with }a<r\}}=3^{k-r}.
\]
\end{lemma}

\begin{proof}
The map $\mu\mapsto(\mu_a)_{a\in\nset k}$ is a bijection from the set on the left onto the product
over $a\in\nset k$ of the sets $C_a=\{c\in\F_3:a<r\text{ implies }c=0\}$. The set $C_a$ has $1$
element if $a<r$ and $3$ elements otherwise. Since $r\le k$, exactly $r$ elements $a\in\nset k$
satisfy $a<r$, and the remaining $k-r$ do not. Hence the product has $1^r\cdot3^{k-r}=3^{k-r}$
elements.
\end{proof}

\begin{lemma}\label{lem:certificate-count}
Let $k\in\N$, $J$ a finite set, $G\in\F_3^{\nset k\times J}$, $X\subseteq J$, and let $(U,V,r,\rho)$
be a row-reduction certificate for $(G,X)$. Then
\[
\card{\{l\in\F_3^{\nset k}:lG\text{ vanishes on }X\}}=3^{k-r}.
\]
\end{lemma}

\begin{proof}
By clauses (ii) and (iii) of \cref{def:certificate}(b), $UV=VU=I$, the identity matrix. Let $A$ be
the set on the left and $B$ the set of \cref{lem:vanish-below}, which has $3^{k-r}$ elements by
clause (i). We show that $l\mapsto lV$ and $\mu\mapsto\mu U$ are mutually inverse bijections between
$A$ and $B$.

Let $l\in A$ and $b\in\nset k$ with $b<r$. By clause (v), the column $\rho(b)$ of $UG$ is the $b$-th
unit vector, so $\bigl((lV)(UG)\bigr)_{\rho(b)}=\sum_{a}(lV)_a(UG)_{a,\rho(b)}=(lV)_b$. On the other
hand $(lV)(UG)=l(VU)G=lG$, and $(lG)_{\rho(b)}=0$ since $\rho(b)\in X$ by clause (iv). Hence
$(lV)_b=0$, and $lV\in B$.

Let $\mu\in B$ and $j\in X$. Then $\bigl((\mu U)G\bigr)_j=\bigl(\mu(UG)\bigr)_j=\sum_{a\in\nset k}
\mu_a(UG)_{a,j}$. The terms with $a<r$ vanish since $\mu_a=0$, and the terms with $a\ge r$ vanish by
clause (vi). Hence $\mu U\in A$.

Finally $(lV)U=l(VU)=l$ and $(\mu U)V=\mu(UV)=\mu$. So $\card A=\card B=3^{k-r}$.
\end{proof}

\begin{lemma}\label{lem:row-code}
Let $k\in\N$, $J$ a finite set and $G\in\F_3^{\nset k\times J}$.
\begin{enumerate}[label=(\alph*)]
\item $0\in\rowc(G)$, and $t-t'\in\rowc(G)$ whenever $t,t'\in\rowc(G)$.
\item Let $U,V\in\F_3^{\nset k\times\nset k}$, $r\in\N$ and $\rho\colon\nset k\to J$ be such that
$(U,V,r,\rho)$ is a row-reduction certificate for $(G,J)$ and $r=k$. Then the map
$\F_3^{\nset k}\to\F_3^{J}$, $l\mapsto lG$, is injective.
\item Suppose that the map $l\mapsto lG$ on $\F_3^{\nset k}$ is injective. Then for every
$X\subseteq J$,
\[
\card{\{t\in\F_3^{J}:t\in\rowc(G)\text{ and }t\text{ vanishes on }X\}}
=\card{\{l\in\F_3^{\nset k}:lG\text{ vanishes on }X\}}.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $0=0G$, and $lG-l'G=(l-l')G$.

(b) By \cref{lem:certificate-count} with $X=J$ and $r=k$, exactly $3^{k-k}=1$ element
$l\in\F_3^{\nset k}$ satisfies $lG=0$. Since $0G=0$, this element is $0$, so $mG=0$ implies $m=0$.
If $lG=l'G$, then $(l-l')G=lG-l'G=0$, hence $l-l'=0$ and $l=l'$.

(c) The map $l\mapsto lG$ sends the set on the right onto the set on the left: the image of an $l$
with $lG$ vanishing on $X$ lies in $\rowc(G)$ and vanishes on $X$, and every $t\in\rowc(G)$ vanishing
on $X$ is $lG$ for some $l$, which then lies in the set on the right. Since the map is injective, the
two sets have the same number of elements.
\end{proof}

\subsection{The data of the code}\label{sec:code-data}

\begin{definition}\label{def:code-words}
\begin{enumerate}[label=(\alph*)]
\item For $j\in\nset9$ and $s\in\nset4$, $\wout(j,s)\in\Lfive$ is the $s$-th letter of the $j$-th
word, counted from $0$, of the list
\[
ACEF,\ ABCD,\ ABCE,\ ABDE,\ ABCF,\ ACDF,\ BCEF,\ ADEF,\ CDEF.
\]
\item For $i\in\nset{10}$ and $s\in\nset3$, $\win(i,s)\in\Lfive$ is the $s$-th letter of the $i$-th
word, counted from $0$, of the list
\[
ACD,\ ABE,\ BCE,\ BDE,\ CDF,\ BEF,\ DEF,\ DEF,\ DEF,\ DEF.
\]
\item For a set $E$ and a map $e_0\colon E\to\Lfive$, the map
$\winp{e_0}\colon(\nset{10}\times\nset3)\ds E\to\Lfive$ is given by $\winp{e_0}(\inl(i,s))=\win(i,s)$
and $\winp{e_0}(\inr e)=e_0(e)$. We write $\winp\emptyset$ for $E=\emptyset$ and the empty map
$e_0$, and $\winp{\mathrm{id}}$ for $E=\Lfive$ and the identity map $e_0$.
\end{enumerate}
\end{definition}

The list in (a) is the list $J_0,\dots,J_8$ of \cref{def:five}(b) written in capital letters, and the
list in (b) is the list $J_9,\dots,J_{18}$ written in capital letters with the final letter $g$
omitted.

\begin{definition}\label{def:code-matrices}
\begin{enumerate}[label=(\alph*)]
\item $\Gb\in\F_3^{\nset5\times(\nset{10}\ds\emptyset)}$ is the matrix whose entry at
$(a,\inl i)$ is the $i$-th digit, counted from $0$, of row $a$ of $\Gb$ in \cref{tab:code-matrices}.
\item $\Gl\in\F_3^{\nset8\times(\nset{10}\ds\Lfive)}$ is the matrix whose entry at $(a,\inl i)$ is
the $i$-th digit of row $a$ of $\Gl$ in \cref{tab:code-matrices}, and whose entry at $(a,\inr X)$ is
the digit in position $10,11,\dots,15$ of that row for $X=A,B,\dots,F$ respectively.
\end{enumerate}
\end{definition}

\begin{definition}\label{def:code-certificates}
\begin{enumerate}[label=(\alph*)]
\item For $S\subseteq\Lfive$, $\sidx(S)=\sum_{X\in S}2^{n(X)}$, where $n(A),\dots,n(F)$ are
$0,\dots,5$.
\item A \emph{certificate entry} is a tuple $(r,\tau,\tau',\sigma)$ of a natural number $r$ and three
finite lists $\tau,\tau',\sigma$ of natural numbers. For $k,N\in\N$ and $b\in\nset k$, the digit of
$N$ in position $b$ at length $k$ is the class modulo $3$, in $\F_3=\Zq3$, of the residue
modulo $10$ of $\lfloor N/10^{\,k-1-b}\rfloor$. For $k\in\N$ and a
finite list $\tau$ of natural numbers, $M_k(\tau)\in\F_3^{\nset k\times\nset k}$ is the matrix whose
entry at $(a,b)$ is the digit in position $b$ at length $k$ of the $a$-th entry of $\tau$, counted
from $0$, the number $0$ being used in place of an $a$-th entry that $\tau$ does not have.
\item The lists $\mathcal L_{\mathrm b}$ and $\mathcal L_{\mathrm l}$ of certificate entries, each of
$64$ entries, are printed in \cref{tab:code-cert-b1,tab:code-cert-b2} and
\cref{tab:code-cert-l1,tab:code-cert-l2,tab:code-cert-l3,tab:code-cert-l4}: the entry in position
$m$, counted from $0$, is the tuple $(r,\tau,\tau',\sigma)$ printed for $m$, where a string of
decimal digits stands for the natural number with these digits, the entries of $\tau$ and $\tau'$
are written in order separated by spaces, those of $\sigma$ in order separated by commas, and $()$
is the empty list. For $S\subseteq\Lfive$, the entry of $\mathcal L_{\mathrm b}$ at $S$ is its entry
in position $\sidx(S)$, counted from $0$, and the entry $(0,(),(),())$ if the list has no such
position; the same for $\mathcal L_{\mathrm l}$.
\item Let $(r,\tau,\tau',\sigma)$ be the entry of $\mathcal L_{\mathrm b}$ at $S$. Then $\rb(S)=r$,
$U_{\mathrm b}(S)=M_5(\tau)$, $V_{\mathrm b}(S)=M_5(\tau')$, and
$\rho_{\mathrm b}(S)\colon\nset5\to\nset{10}\ds\emptyset$ sends $b$ to $\inl(m\bmod10)$, where $m$ is
the $b$-th entry of $\sigma$, counted from $0$, and $m=0$ if $\sigma$ has no $b$-th entry.
\item Let $(r,\tau,\tau',\sigma)$ be the entry of $\mathcal L_{\mathrm l}$ at $S$. Then $\rl(S)=r$,
$U_{\mathrm l}(S)=M_8(\tau)$, $V_{\mathrm l}(S)=M_8(\tau')$, and
$\rho_{\mathrm l}(S)\colon\nset8\to\nset{10}\ds\Lfive$ sends $b$ to $\inl m$ if $m<10$ and to
$\inr X_{m-10}$ if $m\ge10$, where $m$ is the $b$-th entry of $\sigma$, counted from $0$ ($m=0$ if $\sigma$ has no $b$-th
entry), $X_0,\dots,X_4$ are $A,\dots,E$, and $X_h=F$ for $h\ge5$.
\end{enumerate}
\end{definition}

The numbers $\rb(S)$ and $\rl(S)$ are printed in \cref{tab:code-ranks}.

\begin{lemma}\label{lem:code-certificates}
\begin{enumerate}[label=(\alph*)]
\item For every $S\subseteq\Lfive$, $\bigl(U_{\mathrm b}(S),V_{\mathrm b}(S),\rb(S),
\rho_{\mathrm b}(S)\bigr)$ is a row-reduction certificate for
$\bigl(\Gb,\vflat{(\pre{\winp\emptyset}S)}\bigr)$, with $\iota=\nset{10}$ and $E=\emptyset$ in
\cref{def:glued}(c).
\item For every $S\subseteq\Lfive$, $\bigl(U_{\mathrm l}(S),V_{\mathrm l}(S),\rl(S),
\rho_{\mathrm l}(S)\bigr)$ is a row-reduction certificate for
$\bigl(\Gl,\vflat{(\pre{\winp{\mathrm{id}}}S)}\bigr)$, with $\iota=\nset{10}$ and $E=\Lfive$ in
\cref{def:glued}(c).
\item $\bigl(U_{\mathrm b}(\Lfive),V_{\mathrm b}(\Lfive),\rb(\Lfive),\rho_{\mathrm b}(\Lfive)\bigr)$
is a row-reduction certificate for $(\Gb,\nset{10}\ds\emptyset)$ and $\rb(\Lfive)=5$, and
$\bigl(U_{\mathrm l}(\Lfive),V_{\mathrm l}(\Lfive),\rl(\Lfive),\rho_{\mathrm l}(\Lfive)\bigr)$ is a
row-reduction certificate for $(\Gl,\nset{10}\ds\Lfive)$ and $\rl(\Lfive)=8$.
\end{enumerate}
\end{lemma}

\begin{proof}
This is a finite verification of the six clauses of \cref{def:certificate}(b) for the $64$ sets $S$
and the two lists in (a) and (b), and for the entries at $\sidx(\Lfive)=63$ in (c); it consists of
products of matrices over $\F_3$ of sizes $5\times5$ and $5\times10$, respectively $8\times8$ and
$8\times16$. To redo it, note that by \cref{def:glued}(c) and \cref{def:code-words}(c) the set
$\vflat{(\pre{\winp\emptyset}S)}$ consists of the $\inl i$, $i\in\nset{10}$, such that
$\win(i,s)\in S$ for at least two $s\in\nset3$, and that $\vflat{(\pre{\winp{\mathrm{id}}}S)}$
consists of the same elements $\inl i$ together with the $\inr X$ for $X\in S$. The matrices are in
\cref{tab:code-matrices}, the numbers $\rb(S)$ and $\rl(S)$ in \cref{tab:code-ranks}, and the
entries $(r,\tau,\tau',\sigma)$ that define $U$, $V$ and $\rho$ in
\cref{tab:code-cert-b1,tab:code-cert-b2,tab:code-cert-l1,tab:code-cert-l2,tab:code-cert-l3,tab:code-cert-l4}.
\end{proof}

\subsection{The code and its counts}\label{sec:code-code}

\begin{definition}\label{def:code-registers}
\begin{enumerate}[label=(\alph*)]
\item For a set $E$, $\breg E=(\nset9\times\nset4)\ds\bigl((\nset{10}\times\nset3)\ds E\bigr)$. The
set of registers is $\kC=(\nset9\times\breg\emptyset)\ds\breg{\Lfive}$.
\item For a set $E$ and a map $e_0\colon E\to\Lfive$, $\bpl{e_0}\colon\breg E\to\Lfive$ is given by
$\bpl{e_0}(\inl(j,s))=\wout(j,s)$ and $\bpl{e_0}(\inr c)=\winp{e_0}(c)$. We write $\bpl\emptyset$
and $\bpl{\mathrm{id}}$ as in \cref{def:code-words}(c). The placement $\pC\colon\kC\to\Lfive$ is
given by $\pC(\inl(c,y))=\bpl\emptyset(y)$ for $c\in\nset9$, $y\in\breg\emptyset$, and
$\pC(\inr y)=\bpl{\mathrm{id}}(y)$ for $y\in\breg{\Lfive}$.
\item For $j\in\nset9$, $y\in\F_3^{\nset4}$ satisfies $O_j(y)$ if $j=0$ implies $\ghzC(y)$ and
$j\ne0$ implies $\mdsC(y)$; these are the clauses of $\cfive j$ in \cref{def:code5}, with $\ghzC$
taken for $n=4$ and $q=3$. For a finite set $E$, $k\in\N$ and
$G\in\F_3^{\nset k\times(\nset{10}\ds E)}$, an element $y\in\F_3^{\breg E}$ satisfies the
\emph{block code} $\bcode G$, written $\bcode G(y)$, if $O_j(y(\inl(j,\cdot)))$ holds for every
$j\in\nset9$ and $\glc{\rowc(G)}(y\circ\inr)$ holds, with $\iota=\nset{10}$ in \cref{def:glued}.
\item An element $x\in\F_3^{\kC}$ satisfies $\PC(x)$ if $\bcode{\Gb}(x(\inl(c,\cdot)))$ holds for
every $c\in\nset9$ and $\bcode{\Gl}(x\circ\inr)$ holds, where $x(\inl(c,\cdot))\in\F_3^{\breg\emptyset}$
is $y\mapsto x(\inl(c,y))$. We put $\Ccode=\{x\in\F_3^{\kC}:\PC(x)\}$.
\end{enumerate}
\end{definition}

So every block has $36$ outer registers, placed along the words of \cref{def:code-words}(a), and
$30$ inner registers, placed along the words of \cref{def:code-words}(b); the last block has six
further registers $\inr(\inr(\inr X))$, $X\in\Lfive$, and $\pC$ places the register
$\inr(\inr(\inr X))$ at $X$.

\begin{definition}\label{def:code-exponents}
For $S\subseteq\Lfive$ and $j\in\nset9$ let $K_j(S)=\{s\in\nset4:\wout(j,s)\in S\}$. Then
\[
\oexp S=\sum_{j\in\nset9}\xi_j(S),\qquad \xi_j(S)=\begin{cases}\eG{K_j(S)}&\text{if }j=0,\\
2-\min(\card{K_j(S)},2)&\text{if }j\ne0,\end{cases}
\]
$\bar u(S)$ is the number of $i\in\nset{10}$ such that $\win(i,s)\notin S$ for every $s\in\nset3$, and
\[
\Eexp S=9\bigl(\oexp S+(\bar u(S)+(5\tm\rb(S)))\bigr)+\bigl(\oexp S+(\bar u(S)+(8\tm\rl(S)))\bigr)\in\N.
\]
\end{definition}

\begin{lemma}\label{lem:code-linear}
\begin{enumerate}[label=(\alph*)]
\item For every $j\in\nset9$, $O_j(0)$ holds, and $O_j(y-z)$ holds whenever $O_j(y)$ and $O_j(z)$
hold.
\item Let $E$ be a finite set, $k\in\N$ and $G\in\F_3^{\nset k\times(\nset{10}\ds E)}$. Then
$\bcode G(0)$ holds, and $\bcode G(y-z)$ holds whenever $\bcode G(y)$ and $\bcode G(z)$ hold.
\item $\PC(0)$ holds, and $\PC(x-y)$ holds whenever $\PC(x)$ and $\PC(y)$ hold.
\item $\Ccode$ is an additive subgroup of $\F_3^{\kC}$, hence a linear code over $\F_3$ on $\kC$,
and $\card{\kC}=666$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By \cref{lem:blocks}(a), $\ghzC(0)$ (as $q=3\ge1$) and $\mdsC(0)$ hold, and $\ghzC$ and $\mdsC$
are closed under differences; each clause of $O_j$ is one of these.

(b) The outer quadruples of $0$ are $0$, and $O_j(0)$ holds by (a). By \cref{lem:row-code}(a),
$\rowc(G)(0)$ holds, so $\glc{\rowc(G)}(0)$ holds by \cref{lem:glued-linear}(a). For differences,
$(y-z)(\inl(j,\cdot))=y(\inl(j,\cdot))-z(\inl(j,\cdot))$ satisfies $O_j$ by (a), and
$(y-z)\circ\inr=y\circ\inr-z\circ\inr$ satisfies $\glc{\rowc(G)}$ by \cref{lem:glued-linear}(c),
whose hypothesis on $\rowc(G)$ is \cref{lem:row-code}(a).

(c) This is (b) for $(E,k,G)=(\emptyset,5,\Gb)$ on each of the nine blocks $x(\inl(c,\cdot))$ and
for $(E,k,G)=(\Lfive,8,\Gl)$ on the last block $x\circ\inr$, since restriction to a block commutes
with differences.

(d) By (c), $0\in\Ccode$, and for $x,y\in\Ccode$ also $-y=0-y\in\Ccode$ and
$x+y=x-(0-y)\in\Ccode$. So $\Ccode$ is an additive subgroup. Every additive subgroup of a vector
space over $\F_3=\Zq3$ is closed under multiplication by the scalars $0$, $1$ and $2$, since
$0x=0$, $1x=x$ and $2x=x+x$; hence $\Ccode$ is an $\F_3$-linear subspace. Finally
$\card{\breg E}=36+30+\card E$, so $\card{\kC}=9\cdot66+72=666$.
\end{proof}

\begin{lemma}\label{lem:code-outer}
For every $S\subseteq\Lfive$,
\[
\card{\{v\in\F_3^{\nset9\times\nset4}:O_j(v(j,\cdot))\text{ for every }j\in\nset9\text{, and }v
\text{ vanishes on }\pre\wout S\}}=3^{\oexp S}.
\]
\end{lemma}

\begin{proof}
An element $v$ satisfies the two conditions if and only if, for every $j\in\nset9$,
$O_j(v(j,\cdot))$ holds and $v(j,\cdot)$ vanishes on $K_j(S)$, since $(j,s)\in\pre\wout S$ if and
only if $s\in K_j(S)$. By \cref{lem:counting-general}(a) with $\iota=\nset9$, $\beta=\nset4$ and
$F=\F_3$, the left side is therefore
$\prod_{j\in\nset9}\card{\{z\in\F_3^{\nset4}:O_j(z)\text{ and }z\text{ vanishes on }K_j(S)\}}$, and
$3^{\oexp S}=\prod_{j\in\nset9}3^{\xi_j(S)}$. For $j=0$, $O_0(z)$ holds if and only if $\ghzC(z)$
holds, and the factor is $3^{\eG{K_0(S)}}=3^{\xi_0(S)}$ by \cref{lem:blocks}(b) with $(n,q)=(4,3)$.
For $j\ne0$, $O_j(z)$ holds if and only if $\mdsC(z)$ holds, and the factor is
$3^{2-\min(\card{K_j(S)},2)}=3^{\xi_j(S)}$ by \cref{lem:blocks}(c).
\end{proof}

\begin{lemma}\label{lem:code-block}
Let $E$ be a finite set, $e_0\colon E\to\Lfive$, $k\in\N$ and
$G\in\F_3^{\nset k\times(\nset{10}\ds E)}$ such that the map $l\mapsto lG$ on $\F_3^{\nset k}$ is
injective. Let $S\subseteq\Lfive$, and let $U,V\in\F_3^{\nset k\times\nset k}$, $r\in\N$ and
$\rho\colon\nset k\to\nset{10}\ds E$ be such that $(U,V,r,\rho)$ is a row-reduction certificate for
$\bigl(G,\vflat{(\pre{\winp{e_0}}S)}\bigr)$, with $\iota=\nset{10}$ in \cref{def:glued}(c). Then
\[
\card{\{y\in\F_3^{\breg E}:\bcode G(y)\text{ and }y\text{ vanishes on }\pre{\bpl{e_0}}S\}}
=3^{\oexp S+(\bar u(S)+(k\tm r))}.
\]
\end{lemma}

\begin{proof}
Write $Z=\pre{\winp{e_0}}S\subseteq(\nset{10}\times\nset3)\ds E$. By \cref{def:code-registers}(b),
$y$ vanishes on $\pre{\bpl{e_0}}S$ if and only if $y\circ\inl$ vanishes on $\pre\wout S$ and
$y\circ\inr$ vanishes on $Z$. Hence $y$ satisfies the two conditions on the left if and only if
$y\circ\inl$ satisfies the conditions of \cref{lem:code-outer} and $y\circ\inr$ satisfies
$\glc{\rowc(G)}$ and vanishes on $Z$. By \cref{lem:counting-general}(b) with
$\alpha=\nset9\times\nset4$ and $\beta=(\nset{10}\times\nset3)\ds E$, the left side is the product of
the number of the first kind, which is $3^{\oexp S}$ by \cref{lem:code-outer}, and the number
\[
N=\card{\{x\in\F_3^{(\nset{10}\times\nset3)\ds E}:\glc{\rowc(G)}(x)\text{ and }x\text{ vanishes on }Z\}}.
\]
By \cref{lem:glued-count} with $\iota=\nset{10}$ and $\mathcal D=\rowc(G)$,
$N=3^{\untc Z}\cdot\card{\{t\in\rowc(G):t\text{ vanishes on }\vflat Z\}}$. Since
$\inl(i,s)\in Z$ if and only if $\win(i,s)\in S$, $\untc Z=\bar u(S)$. By \cref{lem:row-code}(c),
which applies since $l\mapsto lG$ is injective, the number of $t\in\rowc(G)$ vanishing on $\vflat Z$
equals the number of $l\in\F_3^{\nset k}$ such that $lG$ vanishes on $\vflat Z$, and by
\cref{lem:certificate-count} this number is $3^{k-r}$, where $k-r=k\tm r$ by clause (i) of
\cref{def:certificate}(b). Multiplying, the left side is
$3^{\oexp S}\cdot3^{\bar u(S)}\cdot3^{k\tm r}=3^{\oexp S+(\bar u(S)+(k\tm r))}$.
\end{proof}

\begin{proposition}\label{prop:code-count}
For every $S\subseteq\Lfive$,
\[
\card{\{x\in\F_3^{\kC}:\PC(x)\text{ and }x\text{ vanishes on }\pre\pC S\}}=3^{\Eexp S}.
\]
\end{proposition}

\begin{proof}
By \cref{def:code-registers}(b), $x$ vanishes on $\pre\pC S$ if and only if
$x(\inl(c,\cdot))$ vanishes on $\pre{\bpl\emptyset}S$ for every $c\in\nset9$ and $x\circ\inr$
vanishes on $\pre{\bpl{\mathrm{id}}}S$. So $x$ satisfies the two conditions if and only if, for every
$c\in\nset9$, $\bcode{\Gb}(x(\inl(c,\cdot)))$ holds and $x(\inl(c,\cdot))$ vanishes on
$\pre{\bpl\emptyset}S$, and $\bcode{\Gl}(x\circ\inr)$ holds and $x\circ\inr$ vanishes on
$\pre{\bpl{\mathrm{id}}}S$. By \cref{lem:counting-general}(b) with $\nset9\times\breg\emptyset$
and $\breg{\Lfive}$ in place of $\alpha$ and $\beta$, and then \cref{lem:counting-general}(a) with
$\iota=\nset9$ and $\breg\emptyset$ in place of $\beta$, the left side is $N_{\mathrm b}^9\cdot N_{\mathrm l}$, where
\[
\begin{aligned}
N_{\mathrm b}&=\card{\{y\in\F_3^{\breg\emptyset}:\bcode{\Gb}(y)\text{ and }y\text{ vanishes on }
\pre{\bpl\emptyset}S\}},\\
N_{\mathrm l}&=\card{\{y\in\F_3^{\breg{\Lfive}}:\bcode{\Gl}(y)\text{ and }y\text{ vanishes on }
\pre{\bpl{\mathrm{id}}}S\}},
\end{aligned}
\]
the nine factors of the product over $c\in\nset9$ being equal to $N_{\mathrm b}$.

By \cref{lem:code-certificates}(c) and \cref{lem:row-code}(b), the maps $l\mapsto l\Gb$ on
$\F_3^{\nset5}$ and $l\mapsto l\Gl$ on $\F_3^{\nset8}$ are injective. By \cref{lem:code-block} with
$E=\emptyset$, $e_0$ the empty map, $k=5$, $G=\Gb$ and the certificate of
\cref{lem:code-certificates}(a), $N_{\mathrm b}=3^{\oexp S+(\bar u(S)+(5\tm\rb(S)))}$. By
\cref{lem:code-block} with $E=\Lfive$, $e_0=\mathrm{id}$, $k=8$, $G=\Gl$ and the certificate of
\cref{lem:code-certificates}(b), $N_{\mathrm l}=3^{\oexp S+(\bar u(S)+(8\tm\rl(S)))}$. Hence
\[
N_{\mathrm b}^9\cdot N_{\mathrm l}
=3^{9(\oexp S+(\bar u(S)+(5\tm\rb(S))))+(\oexp S+(\bar u(S)+(8\tm\rl(S))))}=3^{\Eexp S}.
\qedhere
\]
\end{proof}

\begin{lemma}\label{lem:code-size}
\begin{enumerate}[label=(\alph*)]
\item $\Eexp\emptyset=323$.
\item $\card\Ccode=3^{323}$.
\item $\dim\Ccode=323$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) This is a finite verification. To redo it by hand: $K_j(\emptyset)=\emptyset$ for every $j$, so
$\xi_0(\emptyset)=\eG\emptyset=1$ by \cref{def:expo}(a) and $\xi_j(\emptyset)=2$ for the eight
$j\ne0$, whence $\oexp\emptyset=17$; $\bar u(\emptyset)=10$; and $\rb(\emptyset)=\rl(\emptyset)=0$
(\cref{tab:code-ranks}, position $0$). Hence $\Eexp\emptyset=9\cdot(17+10+5)+(17+10+8)=288+35=323$.

(b) By \cref{prop:code-count} with $S=\emptyset$, in which $\pre\pC\emptyset=\emptyset$ and the
vanishing condition is void, $\card\Ccode=\card{\{x:\PC(x)\}}=3^{\Eexp\emptyset}=3^{323}$ by (a).

(c) By \cref{lem:code-linear}(d), $\Ccode$ is a vector space over the finite field $\F_3$, and it is
finite-dimensional, being a subspace of $\F_3^{\kC}$. A finite-dimensional vector space $W$ over
the field $\F_3$, which has $3$ elements, has $3^{\dim W}$ elements, so $3^{\dim\Ccode}=\card\Ccode=3^{323}$ by
(b). Since $n\mapsto3^n$ is injective on $\N$, $\dim\Ccode=323$.
\end{proof}

\subsection{The entropy table}\label{sec:code-entropy}

\begin{lemma}\label{lem:code-amplitude}
Let $\aC=(\sqrt{\card\Ccode})^{-1}\in\R$.
\begin{enumerate}[label=(\alph*)]
\item $\aC^2\,\card\Ccode=1$.
\item $\usp\Ccode=\cs\PC\aC$, where $\usp\Ccode$ is the uniform superposition over $\Ccode$ of
\cref{def:uniform} and $\cs\PC\aC$ is the code state of \cref{def:codestate}(a) with $q=3$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By \cref{lem:code-size}(b), $\card\Ccode=3^{323}>0$. Hence
$\aC^2=\bigl((\sqrt{\card\Ccode})^2\bigr)^{-1}=(\card\Ccode)^{-1}$, and
$\aC^2\,\card\Ccode=1$.

(b) Both functions take the value $\aC$ at the elements of $\Ccode=\{x:\PC(x)\}$ and the value $0$
elsewhere, by \cref{def:uniform} and \cref{def:codestate}(a).
\end{proof}

\begin{lemma}\label{lem:code-unit}
$\sum_{x\in\nset3^{\kC}}\abs{\usp\Ccode(x)}^2=1$.
\end{lemma}

\begin{proof}
By \cref{lem:code-amplitude}(b), $\usp\Ccode=\cs\PC\aC$, so by \cref{def:codestate}(a)
$\abs{\usp\Ccode(x)}^2=\aC^2\iv{x\in\Ccode}$ for every $x\in\nset3^{\kC}$, and the sum is
$\aC^2\card\Ccode$, which is $1$ by \cref{lem:code-amplitude}(a).
\end{proof}

\begin{proposition}\label{prop:code-entropy}
For every $S\subseteq\Lfive$,
\[
\frac{\ent{\pre\pC S}{\usp\Ccode}}{\log3}=\Eexp\emptyset-\Eexp{\Lfive\setminus S}-\Eexp S,
\]
the difference on the right being taken in $\R$.
\end{proposition}

\begin{proof}
We apply \cref{cor:integer-entropy} with $\kappa=\kC$, $q=3>1$, $P=\PC$, which satisfies the
hypotheses by \cref{lem:code-linear}(c), $C=\Ccode$, $\alpha=\aC$, which satisfies
$\aC^2\card\Ccode=1$ by \cref{lem:code-amplitude}(a), and $K=\pre\pC S$. By
\cref{lem:code-size}(a),(b), $\card\Ccode=3^{\Eexp\emptyset}$, so $E_N=\Eexp\emptyset$. The set
$\kC\setminus K$ is $\pre\pC{(\Lfive\setminus S)}$, so by \cref{prop:code-count} with
$\Lfive\setminus S$ in place of $S$ the number of $x\in\Ccode$ that vanish on $\kC\setminus K$ is
$3^{\Eexp{\Lfive\setminus S}}$, and $E_{\mathrm{in}}=\Eexp{\Lfive\setminus S}$. By
\cref{prop:code-count}, the number of $x\in\Ccode$ that vanish on $K$ is $3^{\Eexp S}$, and
$E_{\mathrm{out}}=\Eexp S$. \Cref{cor:integer-entropy} gives
$\ent K{\cs\PC\aC}/\log3=\Eexp\emptyset-\Eexp{\Lfive\setminus S}-\Eexp S$, and
$\cs\PC\aC=\usp\Ccode$ by \cref{lem:code-amplitude}(b).
\end{proof}

\begin{lemma}\label{lem:code-exponents}
For every $S\subseteq\Lfive$, $\Eexp\emptyset-\Eexp{\Lfive\setminus S}-\Eexp S=\bfive(S)$ in $\Z$.
\end{lemma}

\begin{proof}
This is a finite verification over the $64$ sets $S\subseteq\Lfive$. Both sides are integers
determined by the definitions: the left side by \cref{def:code-exponents}, with the words of
\cref{def:code-words} and the numbers $\rb$ and $\rl$ of \cref{tab:code-ranks}, and the right side
by \cref{def:b5}, as the least of the $128$ natural numbers $\cutl(\Efive,W\ds S)+10\,\hN(W)$,
$W\subseteq\Vfive$, which can be computed as in the proof of \cref{lem:b5-values}. Evaluating both
sides for every $S$ gives equality in all $64$ cases.
\end{proof}

\begin{proposition}\label{prop:code-table}
For every $S\subseteq\Lfive$,
\[
\frac{\ent{\pre\pC S}{\usp\Ccode}}{\log3}=10\,\Hfive(S).
\]
\end{proposition}

\begin{proof}
By \cref{lem:code-exponents}, read in $\R$, $\Eexp\emptyset-\Eexp{\Lfive\setminus S}-\Eexp S=\bfive(S)$.
By \cref{prop:code-entropy} the left side of the claim is therefore $\bfive(S)$, and by
\cref{lem:b5}(g), $10\,\Hfive(S)=10\cdot\bfive(S)/10=\bfive(S)$.
\end{proof}

\subsection{Proofs of the statements on the state}\label{sec:code-proofs}

\begin{proof}[Proof of \cref{thm:five-state}]
Part (a) is \cref{prop:ineq5-valid}. For (b) take $\kappa=\kC$, which is a finite set, $p=\pC$ and
$C=\Ccode$, which is a linear code over $\F_3$ on $\kC$ by \cref{lem:code-linear}(d). Then
$\card{\kC}=666$ by \cref{lem:code-linear}(d) and $\dim\Ccode=323$ by \cref{lem:code-size}(c). Let
$t(S)=\ent{\pre\pC S}{\usp\Ccode}/\log3$. By \cref{prop:code-table}, $t(S)=10\,\Hfive(S)$ for every
$S\subseteq\Lfive$, so $t$ is the table $10\,\Hfive$. By \cref{def:five}(g), $\lfive$ and $\rfive$
are sums of values of their argument with fixed coefficients, so $\lfive(10\,\Hfive)=10\,\lfive(\Hfive)$
and $\rfive(10\,\Hfive)=10\,\rfive(\Hfive)$. By \cref{cor:sides5},
$\lfive(t)=10\cdot982/5=1964$ and $\rfive(t)=10\cdot984/5=1968$.
\end{proof}

\begin{proof}[Proof of \cref{cor:five-state}]
Take $\kappa=\kC$, $p=\pC$ and $\psi=\usp\Ccode$. Then $\sum_x\abs{\psi(x)}^2=1$ by
\cref{lem:code-unit}, and $10\,\Hfive(S)=\ent{\pre\pC S}{\usp\Ccode}/\log3$ for every
$S\subseteq\Lfive$ by \cref{prop:code-table}.
\end{proof}

\subsection{Ranks, scale and number of registers}\label{sec:code-ranks}

For $S\subseteq\Lfive$ let $a(S)$ be the number of $i\in\nset{10}$ such that $\win(i,s)\in S$ for
at least two $s\in\nset3$, let $b(S)$ be the number of $i\in\nset{10}$ such that $\win(i,s)\in S$
for some $s\in\nset3$ and $\win(i,s')\notin S$ for some $s'\in\nset3$, and let
$\bar O(S)=\oexp\emptyset-\oexp{\Lfive\setminus S}-\oexp S$ (\cref{def:code-exponents}). For
$k\in\N$, a finite set $J$, $G\in\F_3^{\nset k\times J}$ and $X\subseteq J$, let $G_X\in\F_3^{\nset
k\times X}$ be the matrix of the columns of $G$ in $X$.

\begin{corollary}\label{cor:code-ranks}
Let $S\subseteq\Lfive$, $a=a(S)$ and $s=\card S$.
\begin{enumerate}[label=(\alph*)]
\item $\rb(S)=\min(a,5)$ and $\rl(S)=\min(a+s,8)$.
\item Let $k\in\N$, $J$ a finite set, $G\in\F_3^{\nset k\times J}$ and $X\subseteq J$, and let
$(U,V,r,\rho)$ be a row-reduction certificate for $(G,X)$. Then $r$ is the rank of $G_X$ over
$\F_3$.
\item $\rb(S)$ is the rank of $(\Gb)_X$ for $X=\vflat{(\pre{\winp\emptyset}S)}$, and $\rl(S)$ is
the rank of $(\Gl)_X$ for $X=\vflat{(\pre{\winp{\mathrm{id}}}S)}$.
\item $\Eexp\emptyset-\Eexp{\Lfive\setminus S}-\Eexp S=10(\bar O(S)+b(S))+9\min(a,10-a)+\min(a+s,16-a-s)$,
\[
9\min(a,10-a)+\min(a+s,16-a-s)=\min(10a+s,106-10a-s),
\]
and $10\,\Hfive(S)=10(\bar O(S)+b(S))+\min(10a+s,106-10a-s)$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) This is a finite verification over the $64$ sets $S$, from \cref{tab:code-ranks} and the words
of \cref{def:code-words}(b).

(b) The kernel of the transpose of $G_X$ is the set of $l\in\F_3^{\nset k}$ such that $lG$ vanishes
on $X$, which has $3^{k-r}$ elements by \cref{lem:certificate-count}. A subspace of $\F_3^{\nset k}$
of dimension $d$ has $3^d$ elements, so the kernel has dimension $k-r$, and by the rank-nullity
theorem the transpose of $G_X$, hence $G_X$, has rank $k-(k-r)=r$.

(c) This is (b) with the certificates of \cref{lem:code-certificates}(a),(b).

(d) The two identities are a finite verification over the $64$ sets $S$. To redo the first by hand,
note that each triple $\win(i,\cdot)$ has at least two positions in exactly one of $S$ and
$\Lfive\setminus S$, so $a(\Lfive\setminus S)=10-a$, that $\bar u(\emptyset)=10$ and
$10-\bar u(S)-\bar u(\Lfive\setminus S)=b(S)$, and that by \cref{def:code-exponents} and (a)
$\Eexp S=10\,\oexp S+10\,\bar u(S)+9(5-\min(a,5))+(8-\min(a+s,8))$; with
$\min(x,5)+\min(10-x,5)-5=\min(x,10-x)$ for $0\le x\le10$ and $\min(y,8)+\min(16-y,8)-8=\min(y,16-y)$
for $0\le y\le16$ this gives the first identity. The last statement follows from the first two,
\cref{lem:code-exponents} and \cref{lem:b5}(g).
\end{proof}

\begin{lemma}\label{lem:entropy-bound}
Let $\kappa$ be a finite set, $q\in\N$ with $q\ge1$, $\psi\colon\nset q^{\kappa}\to\C$ with
$\sum_x\abs{\psi(x)}^2=1$, and $K\subseteq\kappa$. Then $\ent K\psi\le\card K\log q$.
\end{lemma}

\begin{proof}
Let $\rho=\reshape_K(\psi)\reshape_K(\psi)^*$ and $N=q^{\card K}>0$, the number of its eigenvalues
$\lambda_j$. The matrix $\rho$ is positive semidefinite, so $\lambda_j\ge0$, and
$\sum_j\lambda_j=\operatorname{tr}\rho=\sum_x\abs{\psi(x)}^2=1$, by the bijection
$(u,v)\mapsto\glue_K(u,v)$ as in the fourth step of the proof of \cref{thm:subgroup-entropy}. The
function $\eta$ is concave on $[0,\infty)$, so by Jensen's inequality with the weights $1/N$,
$\frac1N\sum_j\eta(\lambda_j)\le\eta\bigl(\frac1N\sum_j\lambda_j\bigr)=\eta(1/N)=\frac1N\log N$.
Hence $\ent K\psi=\sum_j\eta(\lambda_j)\le\log N=\card K\log q$.
\end{proof}

\begin{corollary}\label{cor:scale}
\begin{enumerate}[label=(\alph*)]
\item For every $S\subseteq\Lfive$ there is $m\in\N$ with $10\,\Hfive(S)=m$, and
$\Hfive(A)=91/10$. For every $n\in\N$, $n\,\Hfive(S)\in\Z$ holds for every $S\subseteq\Lfive$ if
and only if $10$ divides $n$; in particular every $n\in\N$ with $n>0$ and $n\,\Hfive(S)\in\Z$ for
every $S\subseteq\Lfive$ satisfies $n\ge10$.
\item Let $\kappa$ be a finite set, $p\colon\kappa\to\Lfive$, $C$ a linear code over $\F_3$ on
$\kappa$ and $n\in\N$ such that $\ent{\pre pS}{\usp C}/\log3=n\,\Hfive(S)$ for every
$S\subseteq\Lfive$. Then $10$ divides $n$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) By \cref{lem:b5}(g), $10\,\Hfive=\bfive$, with values in $\N$, and $\bfive(A)=91$ is a finite
verification as in \cref{lem:b5-values}. If $n\,\Hfive(A)=z\in\Z$, then $10z=91n$, and since $10$
and $91$ are coprime, $10$ divides $n$. Conversely, if $n=10k$, then $n\,\Hfive(S)=k\,\bfive(S)$.
A positive multiple of $10$ is at least $10$.

(b) The code $C$ is a vector space over $\F_3$, so $\card C=3^{\dim C}$, and the elements of $C$
that vanish on a set $Z\subseteq\kappa$ form a subspace, with $3^{d}$ elements for its dimension
$d$. By \cref{cor:integer-entropy} with $P$ the membership in $C$ and
$\alpha=(\sqrt{\card C})^{-1}$, for which $\cs P\alpha=\usp C$ (\cref{def:uniform}), the number
$\ent K{\usp C}/\log3$ is an integer for every $K\subseteq\kappa$. With $K=\pre p{\{A\}}$ this gives
$n\,\Hfive(A)\in\Z$, and the argument of (a) shows that $10$ divides $n$.
\end{proof}

\begin{corollary}\label{cor:registers}
\begin{enumerate}[label=(\alph*)]
\item $10\,\Hfive(A)=91$, $10\,\Hfive(B)=91$, $10\,\Hfive(C)=101$, $10\,\Hfive(D)=121$,
$10\,\Hfive(E)=141$, $10\,\Hfive(F)=121$, and $\sum_{X\in\Lfive}10\,\Hfive(X)=666$.
\item For every $X\in\Lfive$ the number of registers $r\in\kC$ with $\pC(r)=X$ is $10\,\Hfive(X)$.
\item Let $\kappa$ be a finite set, $p\colon\kappa\to\Lfive$ and $\psi\colon\nset3^{\kappa}\to\C$
with $\sum_x\abs{\psi(x)}^2=1$ such that $\ent{\pre p{\{X\}}}\psi/\log3=10\,\Hfive(X)$ for every
$X\in\Lfive$. Then $\card\kappa\ge666$.
\item $\card{\kC}=666$, and $\ent{\pre\pC{\{X\}}}{\usp\Ccode}/\log3=10\,\Hfive(X)$ for every
$X\in\Lfive$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) By \cref{lem:b5}(g), $10\,\Hfive=\bfive$, and the six values are a finite verification as in
\cref{lem:b5-values}. (b) is a finite count over the $666$ registers of
\cref{def:code-registers}; for instance, $A$ occurs in seven of the nine outer words and in two of
the ten inner words of \cref{def:code-words}, so $10(7+2)+1=91$ registers are placed at $A$. (c) By
\cref{lem:entropy-bound} with $q=3$, $10\,\Hfive(X)\log3=\ent{\pre p{\{X\}}}\psi\le\card{\pre
p{\{X\}}}\log3$, so $\card{\pre p{\{X\}}}\ge10\,\Hfive(X)$ for every $X$, and summing over
$X\in\Lfive$ gives $\card\kappa\ge666$ by (a). (d) is \cref{lem:code-linear}(d) and
\cref{prop:code-table}.
\end{proof}

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

\appendix
\crefalias{section}{appendix}

\section{Data for the five-party example}\label{app:fivedata}

This appendix prints the finite data used in \cref{sec:contraction,sec:five}: the contraction
table of the proof of \cref{prop:ineq5-valid} with its boundary encodings, the $21$ pairs
$(D_{x,y},\mathcal C_{x,y})$ of \cref{def:starDecomp}, the values of $\bfive$ of
\cref{lem:b5-values}, and the eight inequalities of Hern\'andez-Cuenca used in
\cref{cor:five-facets}. With these data and the definitions, every finite verification of
\cref{lem:b5-values}, \cref{prop:merged-stars}(a), \cref{prop:ineq5-valid} and
\cref{cor:five-facets} can be redone.

\subsection{The contraction table}\label{app:fivedata-contraction}

Write $I_0,\dots,I_6$ for the sets $ABC$, $ABD$, $ABE$, $ACD$, $ADE$, $BCE$, $BDE$, the sets on the
side of $\lfive$ in \cref{def:five}(g), with the coefficients $c(0)=2$ and $c(1)=\dots=c(6)=1$, and
$I'_0,\dots,I'_8$ for the sets $AB$, $AC$, $AD$, $BC$, $BE$, $DE$, $ABCD$, $ABCE$, $ABDE$ on the side of
$\rfive$, each with coefficient $c'(j)=1$, as in the proof of \cref{prop:ineq5-valid}. For $m\in\nset{128}$ let
$x=(\mathrm{bit}_0(m),\dots,\mathrm{bit}_6(m))\in\{0,1\}^{\nset7}$; then $m=\enc(x)$ by
\cref{def:bits}(c) and fact (4) of the proof of \cref{lem:contraction-bits}, since $m$ and $\enc(x)$
are both less than $2^7$ and have the same binary digits $\mathrm{bit}_i$ for $i\in\nset7$. The
digit $\mathrm{bit}_i(m)$ refers to the set $I_i$. \Cref{tab:contraction} lists a number
$\theta(m)\in\nset{512}$ for every $m\in\nset{128}$; its digit $\mathrm{bit}_j(\theta(m))$,
$j\in\nset9$, refers to the set $I'_j$. These are the values for $m<128$ of the function $\theta$ of the proof of
\cref{prop:ineq5-valid}, which is $0$ for $m\ge128$.

\begin{table}[ht]
\centering
\small
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}rrrrrrrrrrrrrrrrr@{}}
\toprule
 & $0$ & $1$ & $2$ & $3$ & $4$ & $5$ & $6$ & $7$ & $8$ & $9$ & $10$ & $11$ & $12$ & $13$ & $14$ & $15$\\
\midrule
$0$ & $0$ & $192$ & $64$ & $448$ & $128$ & $448$ & $192$ & $449$ & $64$ & $194$ & $320$ & $450$ & $192$ & $450$ & $448$ & $451$ \\
$16$ & $256$ & $448$ & $320$ & $450$ & $384$ & $449$ & $448$ & $451$ & $320$ & $450$ & $324$ & $454$ & $448$ & $451$ & $452$ & $455$ \\
$32$ & $128$ & $200$ & $192$ & $456$ & $384$ & $456$ & $448$ & $457$ & $192$ & $202$ & $448$ & $458$ & $448$ & $458$ & $449$ & $459$ \\
$48$ & $384$ & $192$ & $448$ & $448$ & $400$ & $448$ & $464$ & $449$ & $448$ & $194$ & $320$ & $450$ & $384$ & $450$ & $448$ & $451$ \\
$64$ & $256$ & $448$ & $320$ & $449$ & $384$ & $456$ & $448$ & $457$ & $320$ & $192$ & $324$ & $448$ & $448$ & $448$ & $452$ & $449$ \\
$80$ & $288$ & $320$ & $352$ & $448$ & $416$ & $448$ & $480$ & $449$ & $352$ & $448$ & $356$ & $452$ & $480$ & $449$ & $484$ & $453$ \\
$96$ & $384$ & $456$ & $448$ & $457$ & $400$ & $472$ & $464$ & $473$ & $448$ & $200$ & $320$ & $456$ & $384$ & $456$ & $448$ & $457$ \\
$112$ & $416$ & $448$ & $480$ & $449$ & $432$ & $464$ & $496$ & $465$ & $480$ & $192$ & $352$ & $448$ & $416$ & $448$ & $480$ & $449$ \\
\bottomrule
\end{tabular}
\caption{The contraction table: the entry in the row marked $r$ and the column marked $k$ is
$\theta(r+k)$.}
\label{tab:contraction}
\end{table}

The table has the following two properties. They are hypotheses (i) and (ii) of
\cref{lem:contraction-bits} for the data of the proof of \cref{prop:ineq5-valid}, and each is a
finite verification.
\begin{enumerate}[label=(\roman*)]
\item Boundary condition. For every label $p\in\Lfive$ let $\chi(p)=(\iv{p\in I_i})_{i\in\nset7}$,
so that $\enc(\chi(p))=\sum_{i\in\nset7}\iv{p\in I_i}2^i$, since by fact (4) of the proof of
\cref{lem:contraction-bits} the number $\enc(\chi(p))$ is less than $2^7$ and has the digits
$\mathrm{bit}_i(\enc(\chi(p)))=\iv{p\in I_i}$ for $i\in\nset7$. Then $\mathrm{bit}_j(\theta(\enc(\chi(p))))=\iv{p\in I'_j}$ for every
$j\in\nset9$. Explicitly,
\[
\enc(\chi(A))=31,\ \theta(31)=455;\quad \enc(\chi(B))=103,\ \theta(103)=473;\quad
\enc(\chi(C))=41,\ \theta(41)=202;
\]
\[
\enc(\chi(D))=90,\ \theta(90)=356;\quad \enc(\chi(E))=116,\ \theta(116)=432;\quad
\enc(\chi(F))=0,\ \theta(0)=0,
\]
and, for instance, $455=1+2+4+64+128+256$ has the digits $j=0,1,2,6,7,8$, which are the indices of
the sets $I'_j$ that contain $A$.
\item Contraction condition. $\mathrm{allBelow}(\varphi,2^7)=1$, where for $m\in\N$,
$\varphi(m)=\mathrm{allBelow}(\varphi_m,2^7)$ and $\varphi_m(m')=\iv{\mathrm{wsum}_{c'}(\theta(m)
\oplus\theta(m'),9)\le\mathrm{wsum}_c(m\oplus m',7)}$. By fact (1) of the proof of
\cref{lem:contraction-bits}, applied twice, this gives $\mathrm{wsum}_{c'}(\theta(m)\oplus
\theta(m'),9)\le\mathrm{wsum}_c(m\oplus m',7)$ for all $m,m'\in\nset{128}$, which by fact (5) of
that proof is the inequality
\[
\sum_{j\in\nset9}\iv{\mathrm{bit}_j(\theta(m))\ne\mathrm{bit}_j(\theta(m'))}\le\sum_{i\in\nset7}c(i)
\iv{\mathrm{bit}_i(m)\ne\mathrm{bit}_i(m')}.
\]
In terms of the bitwise exclusive or $\oplus$, the left side is the number of digits $j\in\nset9$
of $\theta(m)\oplus\theta(m')$ equal to $1$, and the right side is the number of digits of $m\oplus m'$
equal to $1$, the digit $0$ counted twice. There are $128^2$ pairs $(m,m')$.
\end{enumerate}

\subsection{The star decompositions}\label{app:fivedata-stars}

\Cref{tab:stars,tab:stars2} give, for each of the $21$ pairs $(x,y)$ of sites with $\idx(x)<\idx(y)$, written
as the word $xy$, the number $D_{x,y}$ and the list $\mathcal C_{x,y}$ of \cref{def:starDecomp}.
An entry $n\cdot(w_0w_1w_2w_3w_4w_5)$ of the list is the pair $(n,w)\in\N\times\N^{\nset6}$, and
the entries are listed in the order of the list. The third column lists the classes
$\pre{\mrg xy}{\{k\}}$ for $k=0,\dots,5$ in this order: the six sites other than $y$ in the order
$a,\dots,g$, the class of $x$ being the two sites $x$ and $y$ (see the description after
\cref{lem:merge}). By \cref{prop:merged-stars}(a), for every $T\subseteq\nset6$,
\[
D_{x,y}\,\hN\bigl(\pre{\mrg xy}T\bigr)=\sum_{(n,w)}n\min\Bigl(\sum_{k\in T}w_k,\ \sum_{k\in\nset6
\setminus T}w_k\Bigr),
\]
the sum running over the entries $(n,w)$ of $\mathcal C_{x,y}$. For example, for the pair $cf$, with
classes $a,b,cf,d,e,g$ and $D_{c,f}=1$, the set $T=\{0\}$ gives $\pre{\mrg cf}T=\{a\}$, and both
sides equal $9$: the site $a$ is a letter of $J_0$ and of the eight words $J_1$, $J_2$, $J_3$,
$J_4$, $J_5$, $J_7$, $J_9$, $J_{10}$, each of which has exactly one letter in $\{a\}$, so
$\hN(\{a\})=1+8\cdot1$ by \cref{def:h5nat}, and the right side is
$\sum_{(n,w)}n\min(w_0,w_1+\dots+w_5)=0+0+0+0+1+1+2+1+2+2=9$, the terms taken in the order of the
list.

\begin{table}[p]
\centering
\footnotesize
\begin{tabular}{@{}lllp{0.66\textwidth}@{}}
\toprule
$xy$ & $D_{x,y}$ & classes $k=0,\dots,5$ & $\mathcal C_{x,y}$\\
\midrule
$ab$ & $2$ & $ab,c,d,e,f,g$ & $3\cdot(002222) + 1\cdot(022022) + 1\cdot(101222) + 1\cdot(102212) + 1\cdot(111120) + 1\cdot(122220) + 1\cdot(200120) + 1\cdot(200210) + 2\cdot(201001) + 2\cdot(201211) + 3\cdot(210100) + 2\cdot(212001) + 2\cdot(220010) + 2\cdot(220201) + 1\cdot(222120)$ \\\addlinespace
$ac$ & $2$ & $ac,b,d,e,f,g$ & $1\cdot(002222) + 2\cdot(011222) + 2\cdot(012212) + 2\cdot(102122) + 2\cdot(201001) + 2\cdot(202220) + 4\cdot(210010) + 2\cdot(210201) + 2\cdot(210220) + 2\cdot(211000) + 2\cdot(212100) + 1\cdot(220202)$ \\\addlinespace
$ad$ & $4$ & $ad,b,c,e,f,g$ & $4\cdot(021212) + 2\cdot(022220) + 4\cdot(200112) + 6\cdot(200121) + 2\cdot(200220) + 3\cdot(200222) + 2\cdot(202011) + 2\cdot(202020) + 4\cdot(202100) + 1\cdot(202220) + 2\cdot(210100) + 4\cdot(210201) + 2\cdot(212021) + 4\cdot(212100) + 4\cdot(220101) + 2\cdot(221010)$ \\\addlinespace
$ae$ & $2$ & $ae,b,c,d,f,g$ & $2\cdot(101222) + 2\cdot(200112) + 2\cdot(200121) + 4\cdot(201211) + 1\cdot(202020) + 1\cdot(202220) + 2\cdot(210100) + 2\cdot(212100) + 1\cdot(220202) + 4\cdot(221010) + 2\cdot(221012)$ \\\addlinespace
$af$ & $2$ & $af,b,c,d,e,g$ & $2\cdot(110121) + 2\cdot(121022) + 2\cdot(201100) + 4\cdot(201211) + 1\cdot(202020) + 1\cdot(202202) + 4\cdot(210222) + 2\cdot(211020) + 2\cdot(212100) + 2\cdot(221010)$ \\\addlinespace
$ag$ & $4$ & $ag,b,c,d,e,f$ & $1\cdot(022022) + 4\cdot(101222) + 2\cdot(102102) + 4\cdot(121011) + 2\cdot(200121) + 4\cdot(200122) + 5\cdot(200222) + 1\cdot(201100) + 2\cdot(202020) + 1\cdot(202202) + 3\cdot(210100) + 1\cdot(211000) + 2\cdot(212001) + 4\cdot(212201) + 2\cdot(220121) + 6\cdot(221120)$ \\\addlinespace
$bc$ & $4$ & $a,bc,d,e,f,g$ & $3\cdot(002222) + 2\cdot(011222) + 4\cdot(012222) + 6\cdot(020110) + 2\cdot(020220) + 3\cdot(021001) + 2\cdot(022122) + 2\cdot(022212) + 2\cdot(102221) + 4\cdot(112110) + 1\cdot(120102) + 4\cdot(120200) + 1\cdot(121000) + 4\cdot(220010) + 1\cdot(221001) + 2\cdot(221010) + 4\cdot(221101) + 1\cdot(221102)$ \\\addlinespace
$bd$ & $24$ & $a,bd,c,e,f,g$ & $12\cdot(002220) + 23\cdot(020112) + 21\cdot(020211) + 24\cdot(021122) + 24\cdot(021212) + 28\cdot(021221) + 2\cdot(120101) + 10\cdot(120200) + 4\cdot(120210) + 12\cdot(121000) + 32\cdot(121110) + 12\cdot(211020) + 10\cdot(220201) + 11\cdot(221001) + 13\cdot(221102) + 4\cdot(221200) + 12\cdot(222000) + 16\cdot(222120)$ \\\addlinespace
$be$ & $4$ & $a,be,c,d,f,g$ & $4\cdot(011222) + 4\cdot(020101) + 4\cdot(020110) + 12\cdot(020112) + 2\cdot(021020) + 1\cdot(022020) + 10\cdot(121000) + 2\cdot(122220) + 1\cdot(202202) + 2\cdot(212201) + 2\cdot(212220) + 2\cdot(220020) + 2\cdot(221220) + 2\cdot(222000) + 1\cdot(222220)$ \\\addlinespace
$bf$ & $4$ & $a,bf,c,d,e,g$ & $4\cdot(020112) + 1\cdot(020222) + 4\cdot(021122) + 4\cdot(021212) + 4\cdot(021221) + 4\cdot(022010) + 6\cdot(120120) + 2\cdot(120221) + 2\cdot(122000) + 4\cdot(212201) + 4\cdot(220021) + 2\cdot(221100) + 1\cdot(222000) + 2\cdot(222110)$ \\\addlinespace
$bg$ & $4$ & $a,bg,c,d,e,f$ & $4\cdot(011112) + 2\cdot(020022) + 4\cdot(020110) + 5\cdot(020222) + 4\cdot(021020) + 2\cdot(021122) + 2\cdot(021212) + 1\cdot(022002) + 4\cdot(101211) + 2\cdot(120120) + 4\cdot(121110) + 1\cdot(200222) + 2\cdot(212002) + 2\cdot(212201) + 1\cdot(220002) + 2\cdot(220020) + 1\cdot(222000) + 2\cdot(222101) + 2\cdot(222110)$ \\
\bottomrule
\end{tabular}
\caption{The pairs $(D_{x,y},\mathcal C_{x,y})$ of \cref{def:starDecomp} for the pairs $xy$ from
$ab$ to $bg$. The pairs from $cd$ to $fg$ follow in \cref{tab:stars2}.}
\label{tab:stars}
\end{table}

\begin{table}[p]
\centering
\footnotesize
\begin{tabular}{@{}lllp{0.66\textwidth}@{}}
\toprule
$xy$ & $D_{x,y}$ & classes $k=0,\dots,5$ & $\mathcal C_{x,y}$\\
\midrule
$cd$ & $12$ & $a,b,cd,e,f,g$ & $24\cdot(002112) + 12\cdot(002120) + 6\cdot(011222) + 12\cdot(012010) + 18\cdot(012212) + 6\cdot(021212) + 4\cdot(022220) + 6\cdot(102010) + 6\cdot(102100) + 4\cdot(112110) + 6\cdot(202020) + 5\cdot(202100) + 1\cdot(202220) + 13\cdot(212100) + 7\cdot(212200) + 6\cdot(220202) + 8\cdot(222120)$ \\\addlinespace
$ce$ & $6$ & $a,b,ce,d,f,g$ & $7\cdot(002222) + 6\cdot(012010) + 6\cdot(012012) + 6\cdot(012100) + 4\cdot(012212) + 6\cdot(102020) + 12\cdot(102221) + 4\cdot(122010) + 4\cdot(122101) + 2\cdot(212001) + 4\cdot(212100) + 6\cdot(212201) + 2\cdot(222011)$ \\\addlinespace
$cf$ & $1$ & $a,b,cf,d,e,g$ & $1\cdot(002222) + 1\cdot(011222) + 1\cdot(012012) + 2\cdot(012100) + 1\cdot(102010) + 1\cdot(102020) + 2\cdot(102211) + 1\cdot(121022) + 1\cdot(212100) + 1\cdot(221120)$ \\\addlinespace
$cg$ & $4$ & $a,b,cg,d,e,f$ & $2\cdot(002022) + 2\cdot(002211) + 3\cdot(002222) + 4\cdot(012100) + 8\cdot(012122) + 4\cdot(101211) + 2\cdot(101222) + 2\cdot(102020) + 2\cdot(102100) + 2\cdot(102102) + 6\cdot(121110) + 1\cdot(202020) + 4\cdot(212002) + 4\cdot(222120)$ \\\addlinespace
$de$ & $2$ & $a,b,c,de,f,g$ & $2\cdot(000211) + 1\cdot(001210) + 2\cdot(001220) + 1\cdot(010201) + 1\cdot(010210) + 4\cdot(010211) + 2\cdot(011220) + 2\cdot(012212) + 3\cdot(100201) + 1\cdot(101220) + 2\cdot(110202) + 1\cdot(200220) + 1\cdot(202201) + 1\cdot(212200) + 1\cdot(212201) + 2\cdot(222110)$ \\\addlinespace
$df$ & $4$ & $a,b,c,df,e,g$ & $6\cdot(000211) + 8\cdot(001201) + 2\cdot(001210) + 4\cdot(001220) + 8\cdot(010221) + 2\cdot(011220) + 6\cdot(100201) + 4\cdot(121022) + 4\cdot(121110) + 2\cdot(200220) + 1\cdot(202201) + 3\cdot(212200) + 3\cdot(212201) + 2\cdot(221120)$ \\\addlinespace
$dg$ & $4$ & $a,b,c,dg,e,f$ & $2\cdot(000212) + 2\cdot(000221) + 4\cdot(001201) + 4\cdot(001202) + 4\cdot(001220) + 1\cdot(002222) + 8\cdot(010211) + 2\cdot(011220) + 2\cdot(022022) + 2\cdot(100221) + 4\cdot(101211) + 4\cdot(121110) + 2\cdot(200202) + 4\cdot(210220) + 2\cdot(212001) + 2\cdot(212201) + 2\cdot(221120) + 1\cdot(222002)$ \\\addlinespace
$ef$ & $2$ & $a,b,c,d,ef,g$ & $10\cdot(000121) + 4\cdot(011020) + 2\cdot(011222) + 2\cdot(100120) + 2\cdot(121022) + 1\cdot(202220) + 2\cdot(212020) + 2\cdot(212201) + 2\cdot(221120)$ \\\addlinespace
$eg$ & $4$ & $a,b,c,d,eg,f$ & $12\cdot(000121) + 2\cdot(002022) + 3\cdot(002222) + 2\cdot(010021) + 8\cdot(010120) + 2\cdot(011020) + 4\cdot(100022) + 4\cdot(101211) + 4\cdot(120120) + 4\cdot(122012) + 2\cdot(200121) + 4\cdot(212020) + 2\cdot(212201) + 2\cdot(212210)$ \\\addlinespace
$fg$ & $20$ & $a,b,c,d,e,fg$ & $98\cdot(000112) + 5\cdot(002022) + 18\cdot(011222) + 2\cdot(012012) + 20\cdot(021012) + 2\cdot(100122) + 4\cdot(101212) + 18\cdot(102102) + 2\cdot(110121) + 20\cdot(121011) + 8\cdot(121022) + 10\cdot(200122) + 5\cdot(202020) + 4\cdot(210222) + 10\cdot(212002) + 20\cdot(212201) + 4\cdot(220220) + 10\cdot(221120)$ \\
\bottomrule
\end{tabular}
\caption{Continuation of \cref{tab:stars}: the pairs $xy$ from $cd$ to $fg$.}
\label{tab:stars2}
\end{table}

\subsection{The values of the integer boundary table}\label{app:fivedata-values}

\Cref{tab:b5} repeats the sixteen values of $\bfive$ of \cref{lem:b5-values}, arranged by the side
of the inequality on which the set occurs, together with the corresponding values
$\Hfive(S)=\bfive(S)/10$ of \cref{lem:b5}(g). The first block sums, with the coefficient $2$ of
$ABC$, to $1964$ and the second to $1968$; divided by $10$ these are the values
$\lfive(\Hfive)=982/5$ and $\rfive(\Hfive)=984/5$ of \cref{cor:sides5}.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}lrr@{\qquad}lrr@{}}
\toprule
$S$ in $\lfive$ & $\bfive(S)$ & $\Hfive(S)$ & $S$ in $\rfive$ & $\bfive(S)$ & $\Hfive(S)$\\
\midrule
$ABC$ & $213$ & $21.3$ & $AB$ & $182$ & $18.2$\\
$ABD$ & $263$ & $26.3$ & $AC$ & $182$ & $18.2$\\
$ABE$ & $253$ & $25.3$ & $AD$ & $212$ & $21.2$\\
$ACD$ & $243$ & $24.3$ & $BC$ & $192$ & $19.2$\\
$ADE$ & $263$ & $26.3$ & $BE$ & $232$ & $23.2$\\
$BCE$ & $263$ & $26.3$ & $DE$ & $262$ & $26.2$\\
$BDE$ & $253$ & $25.3$ & $ABCD$ & $252$ & $25.2$\\
 & & & $ABCE$ & $242$ & $24.2$\\
 & & & $ABDE$ & $212$ & $21.2$\\
\bottomrule
\end{tabular}
\caption{The values of $\bfive$ and of $\Hfive$ on the sets that occur in $\lfive$ and $\rfive$.}
\label{tab:b5}
\end{table}

\subsection{The eight inequalities of Hern\'andez-Cuenca}\label{app:fivedata-hc}

\Cref{tab:hc} prints the eight inequalities of Table~1 of Hern\'andez-Cuenca
\cite[p.~4]{HernandezCuenca2019} as printed there, $S_X$ denoting the entropy of the region $X$. He
states that they are representatives of the $8$ orbits of inequalities under the permutations of
the regions and the purifier, that the orbit lengths are $15$, $20$, $45$, $72$, $10$, $60$, $60$
and $90$, and that they define $372$ facets of the five-region cone \cite[Section~3.1, p.~3, and
Table~1, p.~4]{HernandezCuenca2019}.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}rp{0.86\textwidth}@{}}
\toprule
$i$ & inequality $i$\\
\midrule
$1$ & $S_A+S_B\ge S_{AB}$\\
$2$ & $S_{AB}+S_{AC}+S_{BC}\ge S_A+S_B+S_C+S_{ABC}$\\
$3$ & $S_{ABC}+S_{ADE}+S_{BCDE}\ge S_A+S_{BC}+S_{DE}+S_{ABCDE}$\\
$4$ & $S_{ABC}+S_{ABD}+S_{ACE}+S_{BDE}+S_{CDE}\ge S_{AB}+S_{AC}+S_{BD}+S_{CE}+S_{DE}+S_{ABCDE}$\\
$5$ & $S_{ABC}+S_{ABD}+S_{ABE}+S_{ACD}+S_{ACE}+S_{ADE}+S_{BCE}+S_{BDE}+S_{CDE}\ge S_{AB}+S_{AC}
+S_{AD}+S_{BE}+S_{CE}+S_{DE}+S_{BCD}+S_{ABCE}+S_{ABDE}+S_{ACDE}$\\
$6$ & $3S_{ABC}+3S_{ABD}+S_{ABE}+S_{ACD}+3S_{ACE}+S_{ADE}+S_{BCD}+S_{BCE}+S_{BDE}+S_{CDE}\ge
2S_{AB}+2S_{AC}+S_{AD}+S_{AE}+S_{BC}+2S_{BD}+2S_{CE}+S_{DE}+2S_{ABCD}+2S_{ABCE}+S_{ABDE}+S_{ACDE}$\\
$7$ & $2S_{ABC}+S_{ABD}+S_{ABE}+S_{ACD}+S_{ADE}+S_{BCE}+S_{BDE}\ge S_{AB}+S_{AC}+S_{AD}+S_{BC}
+S_{BE}+S_{DE}+S_{ABCD}+S_{ABCE}+S_{ABDE}$\\
$8$ & $S_{AD}+S_{BC}+S_{ABE}+S_{ACE}+S_{ADE}+S_{BDE}+S_{CDE}\ge S_A+S_B+S_C+S_D+S_{AE}+S_{DE}
+S_{BCE}+S_{ABDE}+S_{ACDE}$\\
\bottomrule
\end{tabular}
\caption{The eight inequalities of Table~1 of Hern\'andez-Cuenca \cite[p.~4]{HernandezCuenca2019}.}
\label{tab:hc}
\end{table}

\section{Value tables for the four-party example}\label{app:fourdata}

This appendix lists the values used in the finite verifications of \cref{sec:four}: the table
$\gbdy$ of \cref{def:g4}, which equals $\bfour$ by \cref{lem:b4-gbdy}, together with the data needed
to recompute $\bfour$ (\cref{tab:gbdy}), and the values of $\ineqL_{\Z}$ on the tables $\gtab Y$
(\cref{tab:ghz-values}). Sets of labels and of sites are written as words, and $\emptyset$ is the
empty set.

To recompute $\bfour(S)$ for $S\subseteq\Lfour$ from \cref{tab:gbdy}, note that by \cref{def:cutList}(c) and the definition of $\Efour$ in \cref{sec:four-boundary}, for $W\subseteq\Vfour$,
\[
\begin{aligned}
\cutl(\Efour,W\ds S)={}&13\,\iv{\text{exactly one of }a\in W\text{ and }A\in S\text{ holds}}\\
&+40\,\card{\{x\in bcde:\text{exactly one of }x\in W\text{ and }\sitefour(X)=x\text{ for some }X\in S\text{ holds}\}},
\end{aligned}
\]
and $\bfour(S)$ is the least of the $32$ numbers $\cutl(\Efour,W\ds S)+4\gfour(W)$. The values of
$\gfour(W)=5\,\spl{\regs{abcde}W}+3\,\spl{\regs{abc}W}$ are listed in the lower part of the table.

\begin{table}[ht]
\centering
\small
\begin{tabular}{lrrrr@{\qquad}lrrrr}
\toprule
$S$ & $s_1$ & $s_2$ & $s_3$ & $\gbdy(S)$ & $S$ & $s_1$ & $s_2$ & $s_3$ & $\gbdy(S)$\\
\midrule
$\emptyset$ & 0 & 0 & 0 & 0 & $ABC$ & 1 & 1 & 0 & 20 \\
$A$ & 1 & 0 & 1 & 13 & $ABD$ & 1 & 1 & 1 & 32 \\
$B$ & 1 & 1 & 1 & 32 & $ABE$ & 1 & 1 & 1 & 32 \\
$C$ & 1 & 1 & 1 & 32 & $ACD$ & 1 & 1 & 1 & 32 \\
$D$ & 1 & 1 & 0 & 20 & $ACE$ & 1 & 1 & 1 & 32 \\
$E$ & 1 & 1 & 0 & 20 & $ADE$ & 1 & 1 & 1 & 32 \\
$AB$ & 1 & 1 & 1 & 32 & $BCD$ & 1 & 1 & 1 & 32 \\
$AC$ & 1 & 1 & 1 & 32 & $BCE$ & 1 & 1 & 1 & 32 \\
$AD$ & 1 & 1 & 1 & 32 & $BDE$ & 1 & 1 & 1 & 32 \\
$AE$ & 1 & 1 & 1 & 32 & $CDE$ & 1 & 1 & 1 & 32 \\
$BC$ & 1 & 1 & 1 & 32 & $ABCD$ & 1 & 1 & 0 & 20 \\
$BD$ & 1 & 1 & 1 & 32 & $ABCE$ & 1 & 1 & 0 & 20 \\
$BE$ & 1 & 1 & 1 & 32 & $ABDE$ & 1 & 1 & 1 & 32 \\
$CD$ & 1 & 1 & 1 & 32 & $ACDE$ & 1 & 1 & 1 & 32 \\
$CE$ & 1 & 1 & 1 & 32 & $BCDE$ & 1 & 0 & 1 & 13 \\
$DE$ & 1 & 1 & 0 & 20 & $ABCDE$ & 0 & 0 & 0 & 0 \\
\bottomrule
\end{tabular}

\medskip

\begin{tabular}{lr@{\qquad}lr@{\qquad}lr@{\qquad}lr}
\toprule
$W$ & $\gfour(W)$ & $W$ & $\gfour(W)$ & $W$ & $\gfour(W)$ & $W$ & $\gfour(W)$\\
\midrule
$\emptyset$ & 0 & $ad$ & 8 & $abc$ & 5 & $bde$ & 8 \\
$a$ & 8 & $ae$ & 8 & $abd$ & 8 & $cde$ & 8 \\
$b$ & 8 & $bc$ & 8 & $abe$ & 8 & $abcd$ & 5 \\
$c$ & 8 & $bd$ & 8 & $acd$ & 8 & $abce$ & 5 \\
$d$ & 5 & $be$ & 8 & $ace$ & 8 & $abde$ & 8 \\
$e$ & 5 & $cd$ & 8 & $ade$ & 8 & $acde$ & 8 \\
$ab$ & 8 & $ce$ & 8 & $bcd$ & 8 & $bcde$ & 8 \\
$ac$ & 8 & $de$ & 5 & $bce$ & 8 & $abcde$ & 0 \\
\bottomrule
\end{tabular}
\caption{Upper part: for every $S\subseteq\Lfour$, the numbers $s_1=\spl{\regs{ABCDE}S}$,
$s_2=\spl{\regs{BCDE}S}$, $s_3=\spl{\regs{ABC}S}$ and $\gbdy(S)=s_1+19s_2+12s_3$, which equals
$\bfour(S)$ by \cref{lem:b4-gbdy}. Lower part: $\gfour(W)$ for every $W\subseteq\Vfour$.}
\label{tab:gbdy}
\end{table}

\begin{table}[ht]
\centering
\small
\begin{tabular}{lrrrr@{\qquad}lrrrr}
\toprule
$Y$ & $\Sigma_1$ & $\Sigma_2$ & $\Sigma_3$ & $\gval Y$ & $Y$ & $\Sigma_1$ & $\Sigma_2$ & $\Sigma_3$ & $\gval Y$\\
\midrule
$\emptyset$ & 0 & 0 & 0 & $0$ & $ABC$ & 1 & 2 & 0 & $6$ \\
$A$ & 0 & 0 & 0 & $0$ & $ABD$ & 1 & 2 & 0 & $6$ \\
$B$ & 0 & 0 & 0 & $0$ & $ABE$ & 1 & 2 & 0 & $6$ \\
$C$ & 0 & 0 & 0 & $0$ & $ACD$ & 1 & 2 & 0 & $6$ \\
$D$ & 0 & 0 & 0 & $0$ & $ACE$ & 1 & 2 & 0 & $6$ \\
$E$ & 0 & 0 & 0 & $0$ & $ADE$ & 1 & 2 & 0 & $6$ \\
$AB$ & 0 & 2 & 0 & $2$ & $BCD$ & 3 & 0 & 0 & $12$ \\
$AC$ & 0 & 2 & 0 & $2$ & $BCE$ & 3 & 0 & 0 & $12$ \\
$AD$ & 0 & 2 & 0 & $2$ & $BDE$ & 3 & 0 & 0 & $12$ \\
$AE$ & 0 & 2 & 0 & $2$ & $CDE$ & 3 & 0 & 0 & $12$ \\
$BC$ & 2 & 0 & 0 & $8$ & $ABCD$ & 3 & 3 & 1 & $8$ \\
$BD$ & 2 & 0 & 0 & $8$ & $ABCE$ & 3 & 3 & 1 & $8$ \\
$BE$ & 2 & 0 & 0 & $8$ & $ABDE$ & 3 & 3 & 1 & $8$ \\
$CD$ & 2 & 0 & 0 & $8$ & $ACDE$ & 3 & 3 & 1 & $8$ \\
$CE$ & 2 & 0 & 0 & $8$ & $BCDE$ & 6 & 0 & 4 & $-4$ \\
$DE$ & 2 & 0 & 0 & $8$ & $ABCDE$ & 6 & 4 & 4 & $0$ \\
\bottomrule
\end{tabular}
\caption{For every $Y\subseteq\Lfour$, the three sums $\Sigma_1(\gtab Y)$, $\Sigma_2(\gtab Y)$,
$\Sigma_3(\gtab Y)$ of \cref{sec:four} and the value
$\ineqL_{\Z}(\gtab Y)=4\Sigma_1(\gtab Y)+\Sigma_2(\gtab Y)-7\Sigma_3(\gtab Y)$, which equals $\gval
Y$ by \cref{lem:ghz-values}(b).}
\label{tab:ghz-values}
\end{table}

\clearpage

\section{Data for the linear code of the five-party boundary table}\label{app:codedata}

This appendix prints the data of the linear code $\Ccode$ of \cref{sec:code}: the words of
\cref{def:code-words} (\cref{tab:code-words}), the two matrices $\Gb$ and $\Gl$ of
\cref{def:code-matrices} (\cref{tab:code-matrices}), the numbers $\rb(S)$ and $\rl(S)$ of
\cref{def:code-certificates} (\cref{tab:code-ranks}) and the two lists of certificate entries of
\cref{def:code-certificates}(c)
(\cref{tab:code-cert-b1,tab:code-cert-b2,tab:code-cert-l1,tab:code-cert-l2,tab:code-cert-l3,tab:code-cert-l4}).
With these data and the definitions, every finite verification of
\cref{lem:tetracode}, \cref{lem:code-certificates}, \cref{lem:code-size}(a) and
\cref{lem:code-exponents} can be redone. The values of the entropy table of \cref{prop:code-table}
rest on these finite verifications, combined with \cref{prop:code-entropy}.

The code is specified as follows (\cref{def:code-registers}). The set of registers is
$\kC=(\nset9\times\breg\emptyset)\ds\breg{\Lfive}$, with
$\breg E=(\nset9\times\nset4)\ds\bigl((\nset{10}\times\nset3)\ds E\bigr)$, so that it consists of
nine blocks of $66$ registers and a last block of $72$ registers, $666$ in all
(\cref{lem:code-linear}(d)). In every block the outer register $(j,s)$, $j\in\nset9$, $s\in\nset4$,
is assigned to the label $\wout(j,s)$ and the inner register $(i,s)$, $i\in\nset{10}$, $s\in\nset3$,
to the label $\win(i,s)$; the six further registers of the last block are indexed by the labels,
and the register indexed by $X$ is assigned to $X$. By \cref{def:code-registers}(c),(d), a function
$x$ on $\kC$ with values in $\F_3$ lies in $\Ccode$ if and only if in every block the nine outer quadruples satisfy $O_0,\dots,O_8$,
the ten inner triples lie in the punctured tetracode $\ptc$ of \cref{def:tetracode}, and the vector
formed by their deleted coordinates, followed in the last block by the six further entries, lies
in the row code of $\Gb$ in the first nine blocks and of $\Gl$ in the last block
(\cref{def:glued,def:certificate}). The code has length $666$ by \cref{lem:code-linear}(d) and dimension $323$ by
\cref{lem:code-size}(c).

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}l*{10}{c}@{}}
\toprule
$j$ or $i$ & $0$ & $1$ & $2$ & $3$ & $4$ & $5$ & $6$ & $7$ & $8$ & $9$\\
\midrule
$\wout(j,\cdot)$ & $ACEF$ & $ABCD$ & $ABCE$ & $ABDE$ & $ABCF$ & $ACDF$ & $BCEF$ & $ADEF$ & $CDEF$ & \\
$\win(i,\cdot)$ & $ACD$ & $ABE$ & $BCE$ & $BDE$ & $CDF$ & $BEF$ & $DEF$ & $DEF$ & $DEF$ & $DEF$\\
\bottomrule
\end{tabular}
\caption{The outer words $\wout(j,\cdot)$, $j\in\nset9$, and the inner words $\win(i,\cdot)$,
$i\in\nset{10}$, of \cref{def:code-words}; the letter in position $s$ of a word is its value at $s$.}
\label{tab:code-words}
\end{table}

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}rl@{\qquad}rl@{}}
\toprule
$a$ & row $a$ of $\Gb$ & $a$ & row $a$ of $\Gl$\\
\midrule
$0$ & \texttt{0210101011} & $0$ & \texttt{2020120010\,121012}\\
$1$ & \texttt{2221000122} & $1$ & \texttt{0122020021\,202122}\\
$2$ & \texttt{0021000212} & $2$ & \texttt{1120002102\,112020}\\
$3$ & \texttt{1202020010} & $3$ & \texttt{1120212121\,002100}\\
$4$ & \texttt{2211102100} & $4$ & \texttt{1102121022\,212211}\\
 & & $5$ & \texttt{1220110002\,122011}\\
 & & $6$ & \texttt{0001221210\,222021}\\
 & & $7$ & \texttt{2120200002\,212112}\\
\bottomrule
\end{tabular}
\caption{The rows of the matrices $\Gb$ and $\Gl$ of \cref{def:code-matrices}, written as strings of
digits in positions $0,1,\dots$ from the left. The ten digits of a row of $\Gb$ are its entries in
the columns $\inl0,\dots,\inl9$; the first ten digits of a row of $\Gl$ are its entries in the
columns $\inl0,\dots,\inl9$, and the last six its entries in the columns $\inr A,\dots,\inr F$.}
\label{tab:code-matrices}
\end{table}

\begin{table}[ht]
\centering
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}rlrr@{\qquad}rlrr@{\qquad}rlrr@{\qquad}rlrr@{}}
\toprule
$\sidx$ & $S$ & $\rb$ & $\rl$ & $\sidx$ & $S$ & $\rb$ & $\rl$ & $\sidx$ & $S$ & $\rb$ & $\rl$ &
$\sidx$ & $S$ & $\rb$ & $\rl$\\
\midrule
$0$ & $\emptyset$ & $0$ & $0$ & $16$ & $E$ & $0$ & $1$ & $32$ & $F$ & $0$ & $1$ & $48$ & $EF$ & $5$ & $7$\\
$1$ & $A$ & $0$ & $1$ & $17$ & $AE$ & $1$ & $3$ & $33$ & $AF$ & $0$ & $2$ & $49$ & $AEF$ & $5$ & $8$\\
$2$ & $B$ & $0$ & $1$ & $18$ & $BE$ & $4$ & $6$ & $34$ & $BF$ & $1$ & $3$ & $50$ & $BEF$ & $5$ & $8$\\
$3$ & $AB$ & $1$ & $3$ & $19$ & $ABE$ & $4$ & $7$ & $35$ & $ABF$ & $2$ & $5$ & $51$ & $ABEF$ & $5$ & $8$\\
$4$ & $C$ & $0$ & $1$ & $20$ & $CE$ & $1$ & $3$ & $36$ & $CF$ & $1$ & $3$ & $52$ & $CEF$ & $5$ & $8$\\
$5$ & $AC$ & $1$ & $3$ & $21$ & $ACE$ & $3$ & $6$ & $37$ & $ACF$ & $2$ & $5$ & $53$ & $ACEF$ & $5$ & $8$\\
$6$ & $BC$ & $1$ & $3$ & $22$ & $BCE$ & $4$ & $7$ & $38$ & $BCF$ & $3$ & $6$ & $54$ & $BCEF$ & $5$ & $8$\\
$7$ & $ABC$ & $3$ & $6$ & $23$ & $ABCE$ & $5$ & $8$ & $39$ & $ABCF$ & $5$ & $8$ & $55$ & $ABCEF$ & $5$ & $8$\\
$8$ & $D$ & $0$ & $1$ & $24$ & $DE$ & $5$ & $7$ & $40$ & $DF$ & $5$ & $7$ & $56$ & $DEF$ & $5$ & $8$\\
$9$ & $AD$ & $1$ & $3$ & $25$ & $ADE$ & $5$ & $8$ & $41$ & $ADF$ & $5$ & $8$ & $57$ & $ADEF$ & $5$ & $8$\\
$10$ & $BD$ & $1$ & $3$ & $26$ & $BDE$ & $5$ & $8$ & $42$ & $BDF$ & $5$ & $8$ & $58$ & $BDEF$ & $5$ & $8$\\
$11$ & $ABD$ & $3$ & $6$ & $27$ & $ABDE$ & $5$ & $8$ & $43$ & $ABDF$ & $5$ & $8$ & $59$ & $ABDEF$ & $5$ & $8$\\
$12$ & $CD$ & $2$ & $4$ & $28$ & $CDE$ & $5$ & $8$ & $44$ & $CDF$ & $5$ & $8$ & $60$ & $CDEF$ & $5$ & $8$\\
$13$ & $ACD$ & $2$ & $5$ & $29$ & $ACDE$ & $5$ & $8$ & $45$ & $ACDF$ & $5$ & $8$ & $61$ & $ACDEF$ & $5$ & $8$\\
$14$ & $BCD$ & $4$ & $7$ & $30$ & $BCDE$ & $5$ & $8$ & $46$ & $BCDF$ & $5$ & $8$ & $62$ & $BCDEF$ & $5$ & $8$\\
$15$ & $ABCD$ & $5$ & $8$ & $31$ & $ABCDE$ & $5$ & $8$ & $47$ & $ABCDF$ & $5$ & $8$ & $63$ & $ABCDEF$ & $5$ & $8$\\
\bottomrule
\end{tabular}
\caption{For each set $S\subseteq\Lfive$, its index $\sidx(S)$ and the numbers $\rb(S)$ and
$\rl(S)$ of \cref{def:code-certificates}(d),(e), the rank fields of the entries in position
$\sidx(S)$ of the lists $\mathcal L_{\mathrm b}$ and $\mathcal L_{\mathrm l}$.}
\label{tab:code-ranks}
\end{table}

\Cref{tab:code-cert-b1,tab:code-cert-b2} print the list $\mathcal L_{\mathrm b}$ and
\cref{tab:code-cert-l1,tab:code-cert-l2,tab:code-cert-l3,tab:code-cert-l4} the list
$\mathcal L_{\mathrm l}$ of \cref{def:code-certificates}(c). For each $S$, the six clauses of
\cref{def:certificate}(b) for the entries at $\sidx(S)$ can be checked by multiplying matrices over
$\F_3$, with the sets $\vflat{(\pre{\winp\emptyset}S)}$ and $\vflat{(\pre{\winp{\mathrm{id}}}S)}$
described in the proof of \cref{lem:code-certificates}. The values of the right side of
\cref{lem:code-exponents} on the sixteen sets that occur in $\lfive$ and $\rfive$ are those of
\cref{lem:b5-values}.

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}rlrlll@{}}
\toprule
$m$ & $S$ & $r$ & entries of $\tau$ & entries of $\tau'$ & $\sigma$\\
\midrule
$0$ & $\emptyset$ & $0$ & \texttt{10000 01000 00100 00010 00001} & \texttt{10000 01000 00100 00010 00001} & $()$\\
$1$ & $A$ & $0$ & \texttt{10000 01000 00100 00010 00001} & \texttt{10000 01000 00100 00010 00001} & $()$\\
$2$ & $B$ & $0$ & \texttt{10000 01000 00100 00010 00001} & \texttt{10000 01000 00100 00010 00001} & $()$\\
$3$ & $AB$ & $1$ & \texttt{20000 21000 00100 20010 20001} & \texttt{20000 21000 00100 20010 20001} & $1$\\
$4$ & $C$ & $0$ & \texttt{10000 01000 00100 00010 00001} & \texttt{10000 01000 00100 00010 00001} & $()$\\
$5$ & $AC$ & $1$ & \texttt{02000 10000 00100 01010 02001} & \texttt{01000 20000 00100 10010 20001} & $0$\\
$6$ & $BC$ & $1$ & \texttt{10000 11000 10100 00010 20001} & \texttt{10000 21000 20100 00010 10001} & $2$\\
$7$ & $ABC$ & $3$ & \texttt{12200 20200 00200 11010 02201} & \texttt{02100 22200 00200 12010 22101} & $0,1,2$\\
$8$ & $D$ & $0$ & \texttt{10000 01000 00100 00010 00001} & \texttt{10000 01000 00100 00010 00001} & $()$\\
$9$ & $AD$ & $1$ & \texttt{02000 10000 00100 01010 02001} & \texttt{01000 20000 00100 10010 20001} & $0$\\
$10$ & $BD$ & $1$ & \texttt{01000 10000 02100 01010 02001} & \texttt{01000 10000 10100 20010 10001} & $3$\\
$11$ & $ABD$ & $3$ & \texttt{12100 20000 00100 11010 02001} & \texttt{02000 22100 00100 12210 22101} & $0,1,3$\\
$12$ & $CD$ & $2$ & \texttt{02000 10000 00100 01010 22001} & \texttt{01000 20000 00100 10010 21001} & $0,4$\\
$13$ & $ACD$ & $2$ & \texttt{02000 10000 00100 01010 22001} & \texttt{01000 20000 00100 10010 21001} & $0,4$\\
$14$ & $BCD$ & $4$ & \texttt{02100 02020 02120 11010 20011} & \texttt{01010 22100 02100 10200 21111} & $0,2,3,4$\\
$15$ & $ABCD$ & $5$ & \texttt{22111 10022 12012 12112 11010} & \texttt{02101 22210 00210 12020 22111} & $0,1,2,3,4$\\
$16$ & $E$ & $0$ & \texttt{10000 01000 00100 00010 00001} & \texttt{10000 01000 00100 00010 00001} & $()$\\
$17$ & $AE$ & $1$ & \texttt{20000 21000 00100 20010 20001} & \texttt{20000 21000 00100 20010 20001} & $1$\\
$18$ & $BE$ & $4$ & \texttt{02100 12100 12200 22020 11101} & \texttt{21000 22100 02100 20220 21101} & $1,2,3,5$\\
$19$ & $ABE$ & $4$ & \texttt{02100 12100 12200 22020 11101} & \texttt{21000 22100 02100 20220 21101} & $1,2,3,5$\\
$20$ & $CE$ & $1$ & \texttt{10000 11000 10100 00010 20001} & \texttt{10000 21000 20100 00010 10001} & $2$\\
$21$ & $ACE$ & $3$ & \texttt{12200 20200 00200 11010 02201} & \texttt{02100 22200 00200 12010 22101} & $0,1,2$\\
$22$ & $BCE$ & $4$ & \texttt{02100 12100 12200 22020 11101} & \texttt{21000 22100 02100 20220 21101} & $1,2,3,5$\\
$23$ & $ABCE$ & $5$ & \texttt{11101 21002 01002 01102 22020} & \texttt{02100 22210 00210 12022 22110} & $0,1,2,3,5$\\
$24$ & $DE$ & $5$ & \texttt{10111 22001 12221 10121 11211} & \texttt{01011 10122 10212 20010 12100} & $3,6,7,8,9$\\
$25$ & $ADE$ & $5$ & \texttt{01120 21002 10111 01002 10011} & \texttt{02010 22101 00102 12200 22121} & $0,1,3,6,7$\\
$26$ & $BDE$ & $5$ & \texttt{21002 01002 12200 00121 11101} & \texttt{21000 22101 02102 20220 21101} & $1,2,3,5,7$\\
$27$ & $ABDE$ & $5$ & \texttt{11101 21002 01002 01102 22020} & \texttt{02100 22210 00210 12022 22110} & $0,1,2,3,5$\\
$28$ & $CDE$ & $5$ & \texttt{02100 02020 02120 21002 20011} & \texttt{01011 22100 02100 10200 21112} & $0,2,3,4,6$\\
$29$ & $ACDE$ & $5$ & \texttt{22111 10022 12012 12112 11010} & \texttt{02101 22210 00210 12020 22111} & $0,1,2,3,4$\\
$30$ & $BCDE$ & $5$ & \texttt{22111 10022 12012 12112 11010} & \texttt{02101 22210 00210 12020 22111} & $0,1,2,3,4$\\
$31$ & $ABCDE$ & $5$ & \texttt{22111 10022 12012 12112 11010} & \texttt{02101 22210 00210 12020 22111} & $0,1,2,3,4$\\
\bottomrule
\end{tabular}
\caption{The entries $(r,\tau,\tau',\sigma)$ in positions $m=0,\dots,31$ of the list $\mathcal L_{\mathrm b}$ of \cref{def:code-certificates}(c), with the set $S$ for which $\sidx(S)=m$; each entry of $\tau$ and $\tau'$ is written with $5$ decimal digits, leading zeros included.}
\label{tab:code-cert-b1}
\end{table}

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}rlrlll@{}}
\toprule
$m$ & $S$ & $r$ & entries of $\tau$ & entries of $\tau'$ & $\sigma$\\
\midrule
$32$ & $F$ & $0$ & \texttt{10000 01000 00100 00010 00001} & \texttt{10000 01000 00100 00010 00001} & $()$\\
$33$ & $AF$ & $0$ & \texttt{10000 01000 00100 00010 00001} & \texttt{10000 01000 00100 00010 00001} & $()$\\
$34$ & $BF$ & $1$ & \texttt{00020 01000 00100 10000 00001} & \texttt{00010 01000 00100 20000 00001} & $5$\\
$35$ & $ABF$ & $2$ & \texttt{20000 10020 00100 21000 20001} & \texttt{20000 20010 00100 22000 20001} & $1,5$\\
$36$ & $CF$ & $1$ & \texttt{10000 01000 00100 00010 20001} & \texttt{10000 01000 00100 00010 10001} & $4$\\
$37$ & $ACF$ & $2$ & \texttt{02000 10000 00100 01010 22001} & \texttt{01000 20000 00100 10010 21001} & $0,4$\\
$38$ & $BCF$ & $3$ & \texttt{02000 11000 00020 02100 20001} & \texttt{11000 20000 20010 00200 11001} & $2,4,5$\\
$39$ & $ABCF$ & $5$ & \texttt{10002 22101 00200 02201 21221} & \texttt{02110 22200 00200 12002 22110} & $0,1,2,4,5$\\
$40$ & $DF$ & $5$ & \texttt{20222 22001 02110 00010 01100} & \texttt{11011 00122 00212 00010 12100} & $4,6,7,8,9$\\
$41$ & $ADF$ & $5$ & \texttt{02200 20222 22001 01010 01110} & \texttt{01101 20012 00021 10001 21210} & $0,4,6,7,8$\\
$42$ & $BDF$ & $5$ & \texttt{02200 21002 01120 22001 02100} & \texttt{01010 10001 10002 20200 11021} & $3,4,5,6,7$\\
$43$ & $ABDF$ & $5$ & \texttt{10102 22001 00100 02001 21021} & \texttt{02010 22100 00100 12202 22110} & $0,1,3,4,5$\\
$44$ & $CDF$ & $5$ & \texttt{02200 20222 22001 01010 01110} & \texttt{01101 20012 00021 10001 21210} & $0,4,6,7,8$\\
$45$ & $ACDF$ & $5$ & \texttt{02200 20222 22001 01010 01110} & \texttt{01101 20012 00021 10001 21210} & $0,4,6,7,8$\\
$46$ & $BCDF$ & $5$ & \texttt{02100 22001 22101 21002 10022} & \texttt{01010 22100 02100 10202 21110} & $0,2,3,4,5$\\
$47$ & $ABCDF$ & $5$ & \texttt{22111 10022 12012 12112 11010} & \texttt{02101 22210 00210 12020 22111} & $0,1,2,3,4$\\
$48$ & $EF$ & $5$ & \texttt{20222 22001 22002 20202 01100} & \texttt{01011 00122 00212 20010 02100} & $5,6,7,8,9$\\
$49$ & $AEF$ & $5$ & \texttt{02200 20222 20101 22002 22102} & \texttt{20101 20012 00021 22001 20210} & $1,5,6,7,8$\\
$50$ & $BEF$ & $5$ & \texttt{21002 01002 12200 00121 11101} & \texttt{21000 22101 02102 20220 21101} & $1,2,3,5,7$\\
$51$ & $ABEF$ & $5$ & \texttt{21002 01002 12200 00121 11101} & \texttt{21000 22101 02102 20220 21101} & $1,2,3,5,7$\\
$52$ & $CEF$ & $5$ & \texttt{01100 21002 00020 21201 02100} & \texttt{11010 20001 20002 00200 11021} & $2,4,5,6,7$\\
$53$ & $ACEF$ & $5$ & \texttt{10002 22101 00200 02201 21221} & \texttt{02110 22200 00200 12002 22110} & $0,1,2,4,5$\\
$54$ & $BCEF$ & $5$ & \texttt{02100 20201 20001 22202 11222} & \texttt{21010 22100 02100 20202 21110} & $1,2,3,4,5$\\
$55$ & $ABCEF$ & $5$ & \texttt{22111 10022 12012 12112 11010} & \texttt{02101 22210 00210 12020 22111} & $0,1,2,3,4$\\
$56$ & $DEF$ & $5$ & \texttt{02200 21002 01120 22001 02100} & \texttt{01010 10001 10002 20200 11021} & $3,4,5,6,7$\\
$57$ & $ADEF$ & $5$ & \texttt{10102 22001 00100 02001 21021} & \texttt{02010 22100 00100 12202 22110} & $0,1,3,4,5$\\
$58$ & $BDEF$ & $5$ & \texttt{02100 20201 20001 22202 11222} & \texttt{21010 22100 02100 20202 21110} & $1,2,3,4,5$\\
$59$ & $ABDEF$ & $5$ & \texttt{22111 10022 12012 12112 11010} & \texttt{02101 22210 00210 12020 22111} & $0,1,2,3,4$\\
$60$ & $CDEF$ & $5$ & \texttt{02100 22001 22101 21002 10022} & \texttt{01010 22100 02100 10202 21110} & $0,2,3,4,5$\\
$61$ & $ACDEF$ & $5$ & \texttt{22111 10022 12012 12112 11010} & \texttt{02101 22210 00210 12020 22111} & $0,1,2,3,4$\\
$62$ & $BCDEF$ & $5$ & \texttt{22111 10022 12012 12112 11010} & \texttt{02101 22210 00210 12020 22111} & $0,1,2,3,4$\\
$63$ & $ABCDEF$ & $5$ & \texttt{22111 10022 12012 12112 11010} & \texttt{02101 22210 00210 12020 22111} & $0,1,2,3,4$\\
\bottomrule
\end{tabular}
\caption{The entries $(r,\tau,\tau',\sigma)$ in positions $m=32,\dots,63$ of the list $\mathcal L_{\mathrm b}$ of \cref{def:code-certificates}(c), with the set $S$ for which $\sidx(S)=m$; each entry of $\tau$ and $\tau'$ is written with $5$ decimal digits, leading zeros included.}
\label{tab:code-cert-b2}
\end{table}

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}rlrll@{}}
\toprule
$m$ & $S$ & $r$ & entries of $\tau$, then entries of $\tau'$ & $\sigma$\\
\midrule
$0$ & $\emptyset$ & $0$ & \texttt{10000000 01000000 00100000 00010000 00001000 00000100 00000010 00000001} & $()$\\
 & & & \texttt{10000000 01000000 00100000 00010000 00001000 00000100 00000010 00000001} & \\
$1$ & $A$ & $1$ & \texttt{10000000 11000000 20100000 00010000 10001000 20000100 10000010 10000001} & $10$\\
 & & & \texttt{10000000 21000000 10100000 00010000 20001000 10000100 20000010 20000001} & \\
$2$ & $B$ & $1$ & \texttt{20000000 01000000 10100000 00010000 10001000 20000100 20000010 10000001} & $11$\\
 & & & \texttt{20000000 01000000 10100000 00010000 10001000 20000100 20000010 10000001} & \\
$3$ & $AB$ & $3$ & \texttt{00010000 02010000 22010000 12100000 10021000 20010100 21020010 10020001} & $1,10,11$\\
 & & & \texttt{01200000 12000000 11110000 10000000 12101000 21200100 02200010 12100001} & \\
$4$ & $C$ & $1$ & \texttt{10000000 11000000 10100000 10010000 10001000 10000100 10000010 10000001} & $12$\\
 & & & \texttt{10000000 21000000 20100000 20010000 20001000 20000100 20000010 20000001} & \\
$5$ & $AC$ & $3$ & \texttt{22000000 20200000 12100000 20110000 10001000 00200100 02000010 21000001} & $0,10,12$\\
 & & & \texttt{21100000 02200000 11200000 10210000 12201000 11200100 02200010 22200001} & \\
$6$ & $BC$ & $3$ & \texttt{10100000 02100000 22200000 02010000 20101000 01100100 21000010 00200001} & $2,11,12$\\
 & & & \texttt{22100000 20200000 21200000 20210000 01201000 22200100 02200010 21200001} & \\
$7$ & $ABC$ & $6$ & \texttt{12102200 20021200 10020200 20211100 10212200 22120200 22210210 01220001} & $0,1,2,10,11,12$\\
 & & & \texttt{20212100 01220200 11211200 11200200 11021200 12212200 00022210 21221201} & \\
$8$ & $D$ & $1$ & \texttt{01000000 10000000 00100000 02010000 01001000 00000100 00000010 02000001} & $13$\\
 & & & \texttt{01000000 10000000 00100000 10010000 20001000 00000100 00000010 10000001} & \\
$9$ & $AD$ & $3$ & \texttt{10200000 20200000 21200000 02210000 01201000 00200100 20200010 12200001} & $0,10,13$\\
 & & & \texttt{21000000 02100000 11000000 10110000 12201000 11000100 02000010 22100001} & \\
$10$ & $BD$ & $3$ & \texttt{02010000 20000000 00010000 10100000 12021000 20000100 21020010 10020001} & $3,11,13$\\
 & & & \texttt{02000000 20100000 01010000 00100000 21201000 02000100 12000010 01100001} & \\
$11$ & $ABD$ & $6$ & \texttt{11212000 02121200 02110100 22021200 01112200 20010100 21020010 10020001} & $0,1,3,10,11,13$\\
 & & & \texttt{20012000 01220100 11011000 11000100 11221200 12012000 00122010 21021101} & \\
$12$ & $CD$ & $4$ & \texttt{12110000 10100000 12010000 10010000 00111000 20100100 22110010 21210001} & $0,4,12,13$\\
 & & & \texttt{21100000 00210000 10200000 12210000 11221000 11200100 02200010 22210001} & \\
$13$ & $ACD$ & $5$ & \texttt{12110000 00200100 20100100 02110100 20210200 00111000 22110010 11010101} & $0,4,10,12,13$\\
 & & & \texttt{21110000 00221000 10120000 12021000 11222100 11120000 02220010 22221001} & \\
$14$ & $BCD$ & $7$ & \texttt{20222020 12102110 10122200 01001220 02202210 10222120 00110100 11202101} & $0,2,3,4,11,12,13$\\
 & & & \texttt{22012100 02200210 12001200 12020210 10211220 12012200 00122200 22021211} & \\
$15$ & $ABCD$ & $8$ & \texttt{20222020 22101202 01010112 02110002 12010121 22021102 02122110 02020022} & $0,1,2,3,4,10,11,12$\\
 & & & \texttt{20201121 01220202 11200112 11202002 11021212 12201122 00012222 21202212} & \\
\bottomrule
\end{tabular}
\caption{The entries $(r,\tau,\tau',\sigma)$ in positions $m=0,\dots,15$ of the list $\mathcal L_{\mathrm l}$ of \cref{def:code-certificates}(c), with the set $S$ for which $\sidx(S)=m$; each entry of $\tau$ and $\tau'$ is written with $8$ decimal digits, leading zeros included.}
\label{tab:code-cert-l1}
\end{table}

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}rlrll@{}}
\toprule
$m$ & $S$ & $r$ & entries of $\tau$, then entries of $\tau'$ & $\sigma$\\
\midrule
$16$ & $E$ & $1$ & \texttt{10000000 11000000 10100000 00010000 20001000 20000100 10000010 20000001} & $14$\\
 & & & \texttt{10000000 21000000 20100000 00010000 10001000 10000100 20000010 10000001} & \\
$17$ & $AE$ & $3$ & \texttt{11000000 01200000 12100000 22010000 11101000 01000100 10000010 11100001} & $1,10,14$\\
 & & & \texttt{01100000 12200000 11200000 10010000 12101000 21100100 02200010 12100001} & \\
$18$ & $BE$ & $6$ & \texttt{20220000 11212000 20212001 21002000 21222002 00100002 22112010 01222100} & $1,2,3,5,11,14$\\
 & & & \texttt{02022100 12220200 12001200 12010000 10221100 22012101 00122210 12001100} & \\
$19$ & $ABE$ & $7$ & \texttt{02000120 10020200 01100021 11000110 21220210 11220112 21020212 02111200} & $1,2,3,5,10,11,14$\\
 & & & \texttt{02021210 12222020 12001120 12010000 10222111 22011210 00122220 12002110} & \\
$20$ & $CE$ & $3$ & \texttt{11000000 22020000 02010000 02100000 20011000 01010100 21000010 01010001} & $2,12,14$\\
 & & & \texttt{21100000 22200000 22210000 22000000 02101000 22100100 02200010 22100001} & \\
$21$ & $ACE$ & $6$ & \texttt{20222020 01111020 00111000 21122020 21212010 21002020 20121100 10221011} & $0,1,2,10,12,14$\\
 & & & \texttt{20211100 01222200 11212200 11202000 11022100 12212110 00022200 21222101} & \\
$22$ & $BCE$ & $7$ & \texttt{22001200 10020200 21101101 22221100 22111102 01222100 00100002 21220210} & $1,2,3,5,11,12,14$\\
 & & & \texttt{02022110 12220220 12001220 12010200 10221210 22012210 00122221 12001210} & \\
$23$ & $ABCE$ & $8$ & \texttt{01222100 01111020 10020200 01100021 11000110 20001110 12112212 21020212} & $0,1,2,3,5,10,11,14$\\
 & & & \texttt{20202121 01222202 11200112 11201000 11022211 12201121 00012222 21200211} & \\
$24$ & $DE$ & $7$ & \texttt{02210100 01201120 22221100 01220110 12110120 01100010 12110220 02200221} & $3,6,7,8,9,13,14$\\
 & & & \texttt{00010010 20021120 02102020 02121100 21022210 00002010 11210020 00002111} & \\
$25$ & $ADE$ & $8$ & \texttt{20120202 21220110 20100012 12211000 00201010 02020120 00000101 01100112} & $0,1,3,6,7,8,9,10$\\
 & & & \texttt{20000101 01200212 11021021 11021210 11210222 12000021 00112102 21000022} & \\
$26$ & $BDE$ & $8$ & \texttt{20120001 11010210 12120102 10210101 12211000 12011002 01220011 12110120} & $1,2,3,5,6,7,8,9$\\
 & & & \texttt{02020010 12220021 12002102 12012121 10221022 22010002 00121210 12000002} & \\
$27$ & $ABDE$ & $8$ & \texttt{21220210 20120001 02200120 21200222 01100011 12211000 00201212 01220011} & $0,1,2,3,5,6,7,8$\\
 & & & \texttt{20202001 01222002 11200210 11201212 11022102 12201000 00012121 21200000} & \\
$28$ & $CDE$ & $8$ & \texttt{20120202 21220110 12120201 10210002 02001001 12011200 11100010 12110021} & $0,2,3,4,6,7,8,9$\\
 & & & \texttt{22010010 02200021 12002102 12022121 10211022 12010002 00121210 22020002} & \\
$29$ & $ACDE$ & $8$ & \texttt{20120202 21220012 00000101 21200222 01100011 11111022 00201212 02020022} & $0,1,2,3,4,6,7,8$\\
 & & & \texttt{20201001 01220002 11200210 11202212 11021102 12201000 00012121 21202000} & \\
$30$ & $BCDE$ & $8$ & \texttt{22110221 22200020 01010112 21200222 02110022 02020022 10101011 00201212} & $0,1,2,3,4,5,6,7$\\
 & & & \texttt{20201200 01220200 11200021 11202121 11021210 12201100 00012212 21202000} & \\
$31$ & $ABCDE$ & $8$ & \texttt{22110221 22200020 01010112 21200222 02110022 02020022 10101011 00201212} & $0,1,2,3,4,5,6,7$\\
 & & & \texttt{20201200 01220200 11200021 11202121 11021210 12201100 00012212 21202000} & \\
\bottomrule
\end{tabular}
\caption{The entries $(r,\tau,\tau',\sigma)$ in positions $m=16,\dots,31$ of the list $\mathcal L_{\mathrm l}$ of \cref{def:code-certificates}(c), with the set $S$ for which $\sidx(S)=m$; each entry of $\tau$ and $\tau'$ is written with $8$ decimal digits, leading zeros included.}
\label{tab:code-cert-l2}
\end{table}

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}rlrll@{}}
\toprule
$m$ & $S$ & $r$ & entries of $\tau$, then entries of $\tau'$ & $\sigma$\\
\midrule
$32$ & $F$ & $1$ & \texttt{20000000 21000000 00100000 00010000 10001000 10000100 10000010 20000001} & $15$\\
 & & & \texttt{20000000 21000000 00100000 00010000 10001000 10000100 10000010 20000001} & \\
$33$ & $AF$ & $2$ & \texttt{21000000 11000000 12100000 00010000 10001000 01000100 10000010 02000001} & $10,15$\\
 & & & \texttt{12000000 22000000 10100000 00010000 21001000 11000100 21000010 22000001} & \\
$34$ & $BF$ & $3$ & \texttt{00010000 21000000 02020000 12100000 10021000 22000100 22020010 11020001} & $5,11,15$\\
 & & & \texttt{22200000 20200000 01010000 10000000 21101000 12100100 22100010 01200001} & \\
$35$ & $ABF$ & $5$ & \texttt{22010220 11000110 00020210 02000200 10020200 10021000 12100000 22000021} & $1,5,10,11,15$\\
 & & & \texttt{02122000 12202000 10110010 11000000 12211100 21121000 02221000 10212001} & \\
$36$ & $CF$ & $3$ & \texttt{12200000 00200000 02100000 12110000 22201000 22200100 10000010 11200001} & $4,12,15$\\
 & & & \texttt{11200000 02200000 02000000 22010000 12101000 12100100 22100010 22200001} & \\
$37$ & $ACF$ & $5$ & \texttt{12110000 20002000 10121000 22101000 00111000 10120100 22110010 01112001} & $0,4,10,12,15$\\
 & & & \texttt{21112000 00222000 10120000 12020000 11221000 11121100 02221010 22222001} & \\
$38$ & $BCF$ & $6$ & \texttt{02021100 01100100 10122200 12112100 10021000 10202000 20120110 11202101} & $2,4,5,11,12,15$\\
 & & & \texttt{21221200 20202200 20012000 22102000 01212100 21122100 02222110 22012201} & \\
$39$ & $ABCF$ & $8$ & \texttt{21112021 22101202 01010112 12010121 01220001 21101101 01202112 01100021} & $0,1,2,4,5,10,11,12$\\
 & & & \texttt{20212121 01202202 11200112 11221002 11012212 12211122 00022222 21220212} & \\
$40$ & $DF$ & $7$ & \texttt{10210002 20211100 01011202 01210201 11000102 22000002 01120200 22010010} & $4,6,7,8,9,13,15$\\
 & & & \texttt{10010020 00021120 02102000 22121100 11022210 10002010 21210011 20002120} & \\
$41$ & $ADF$ & $8$ & \texttt{11010012 10200021 20201122 12011200 20210200 00000101 00010011 12110220} & $0,4,6,7,8,9,10,15$\\
 & & & \texttt{21001012 00002122 10210210 12212100 11102221 11000211 02121021 22000222} & \\
$42$ & $BDF$ & $8$ & \texttt{00010011 10210002 11010012 01201120 21121120 10000102 22020122 02200122} & $3,4,5,6,7,8,9,11$\\
 & & & \texttt{01200102 20200210 00021021 02121210 21210221 01100022 12212102 02000021} & \\
$43$ & $ABDF$ & $8$ & \texttt{20120000 21220211 21200222 01100210 00000101 11111120 00201212 02020221} & $0,1,3,4,5,6,7,8$\\
 & & & \texttt{20012001 01202002 11000210 11021212 11212102 12011000 00122121 21020000} & \\
$44$ & $CDF$ & $8$ & \texttt{02210100 01100112 20211100 21111112 20220211 12120002 21220110 00020022} & $0,4,6,7,8,9,12,13$\\
 & & & \texttt{21001010 00002121 10210220 12212121 11102222 11000220 02121020 22000221} & \\
$45$ & $ACDF$ & $8$ & \texttt{02200122 01120101 20201122 21121120 20210200 12110021 00010011 21220110} & $0,4,6,7,8,9,10,12$\\
 & & & \texttt{21001011 00002122 10210212 12212102 11102222 11000212 02121022 22000222} & \\
$46$ & $BCDF$ & $8$ & \texttt{11010211 12110122 21200222 10210002 21220012 02001001 00201212 11100010} & $0,2,3,4,5,6,7,8$\\
 & & & \texttt{22012001 02202002 12000210 12021212 10212102 12011000 00122121 22020000} & \\
$47$ & $ABCDF$ & $8$ & \texttt{22110221 22200020 01010112 21200222 02110022 02020022 10101011 00201212} & $0,1,2,3,4,5,6,7$\\
 & & & \texttt{20201200 01220200 11200021 11202121 11021210 12201100 00012212 21202000} & \\
\bottomrule
\end{tabular}
\caption{The entries $(r,\tau,\tau',\sigma)$ in positions $m=32,\dots,47$ of the list $\mathcal L_{\mathrm l}$ of \cref{def:code-certificates}(c), with the set $S$ for which $\sidx(S)=m$; each entry of $\tau$ and $\tau'$ is written with $8$ decimal digits, leading zeros included.}
\label{tab:code-cert-l3}
\end{table}

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}rlrll@{}}
\toprule
$m$ & $S$ & $r$ & entries of $\tau$, then entries of $\tau'$ & $\sigma$\\
\midrule
$48$ & $EF$ & $7$ & \texttt{01100010 01201120 20001220 02000200 12110120 10220010 01120200 00010011} & $5,6,7,8,9,14,15$\\
 & & & \texttt{20010120 20021220 02102200 12121000 21022110 10002110 21210210 00002121} & \\
$49$ & $AEF$ & $8$ & \texttt{01100211 00010110 02011012 20021212 02000200 10220012 01110222 10200021} & $1,5,6,7,8,9,10,14$\\
 & & & \texttt{02001011 12002122 10210212 11212100 12102221 21000211 02121022 10000221} & \\
$50$ & $BEF$ & $8$ & \texttt{20120001 11010210 12120102 10210101 12211000 12011002 01220011 12110120} & $1,2,3,5,6,7,8,9$\\
 & & & \texttt{02020010 12220021 12002102 12012121 10221022 22010002 00121210 12000002} & \\
$51$ & $ABEF$ & $8$ & \texttt{20120001 11010210 12120102 10210101 12211000 12011002 01220011 12110120} & $1,2,3,5,6,7,8,9$\\
 & & & \texttt{02020010 12220021 12002102 12012121 10221022 22010002 00121210 12000002} & \\
$52$ & $CEF$ & $8$ & \texttt{00010011 10210002 11000001 01211101 20011201 12220210 22020122 01120200} & $2,4,5,6,7,8,9,15$\\
 & & & \texttt{21200102 20200212 20021020 22121210 01210221 21100021 02212101 22000022} & \\
$53$ & $ACEF$ & $8$ & \texttt{10010110 22200020 22210001 02110022 20220211 10101011 21101101 21200222} & $0,1,2,4,5,6,7,9$\\
 & & & \texttt{20212000 01202001 11200212 11221211 11012102 12211002 00022120 21220002} & \\
$54$ & $BCEF$ & $8$ & \texttt{11010211 20120000 21200222 21220210 10210101 21021120 00201212 22110221} & $1,2,3,4,5,6,7,8$\\
 & & & \texttt{02012001 12202002 12000210 12021212 10212102 22011000 00122121 12020000} & \\
$55$ & $ABCEF$ & $8$ & \texttt{22110221 22200020 01010112 21200222 02110022 02020022 10101011 00201212} & $0,1,2,3,4,5,6,7$\\
 & & & \texttt{20201200 01220200 11200021 11202121 11021210 12201100 00012212 21202000} & \\
$56$ & $DEF$ & $8$ & \texttt{02210100 10210002 12110220 01201120 20021212 12200221 22020122 02200122} & $3,4,5,6,7,8,9,13$\\
 & & & \texttt{01200100 20200211 00021020 02121211 21210222 01100020 12212100 02000021} & \\
$57$ & $ADEF$ & $8$ & \texttt{20120000 21220211 21200222 01100210 00000101 11111120 00201212 02020221} & $0,1,3,4,5,6,7,8$\\
 & & & \texttt{20012001 01202002 11000210 11021212 11212102 12011000 00122121 21020000} & \\
$58$ & $BDEF$ & $8$ & \texttt{11010211 20120000 21200222 21220210 10210101 21021120 00201212 22110221} & $1,2,3,4,5,6,7,8$\\
 & & & \texttt{02012001 12202002 12000210 12021212 10212102 22011000 00122121 12020000} & \\
$59$ & $ABDEF$ & $8$ & \texttt{22110221 22200020 01010112 21200222 02110022 02020022 10101011 00201212} & $0,1,2,3,4,5,6,7$\\
 & & & \texttt{20201200 01220200 11200021 11202121 11021210 12201100 00012212 21202000} & \\
$60$ & $CDEF$ & $8$ & \texttt{11010211 12110122 21200222 10210002 21220012 02001001 00201212 11100010} & $0,2,3,4,5,6,7,8$\\
 & & & \texttt{22012001 02202002 12000210 12021212 10212102 12011000 00122121 22020000} & \\
$61$ & $ACDEF$ & $8$ & \texttt{22110221 22200020 01010112 21200222 02110022 02020022 10101011 00201212} & $0,1,2,3,4,5,6,7$\\
 & & & \texttt{20201200 01220200 11200021 11202121 11021210 12201100 00012212 21202000} & \\
$62$ & $BCDEF$ & $8$ & \texttt{22110221 22200020 01010112 21200222 02110022 02020022 10101011 00201212} & $0,1,2,3,4,5,6,7$\\
 & & & \texttt{20201200 01220200 11200021 11202121 11021210 12201100 00012212 21202000} & \\
$63$ & $ABCDEF$ & $8$ & \texttt{22110221 22200020 01010112 21200222 02110022 02020022 10101011 00201212} & $0,1,2,3,4,5,6,7$\\
 & & & \texttt{20201200 01220200 11200021 11202121 11021210 12201100 00012212 21202000} & \\
\bottomrule
\end{tabular}
\caption{The entries $(r,\tau,\tau',\sigma)$ in positions $m=48,\dots,63$ of the list $\mathcal L_{\mathrm l}$ of \cref{def:code-certificates}(c), with the set $S$ for which $\sidx(S)=m$; each entry of $\tau$ and $\tau'$ is written with $8$ decimal digits, leading zeros included.}
\label{tab:code-cert-l4}
\end{table}

\section{Correspondence with the Lean development}\label{app:lean}

Each row lists, for one numbered statement, the declarations corresponding to it, including
definitions and auxiliary declarations where the printed statement combines several facts, and the
files that contain them. They are declarations of the batches \texttt{B0047} and \texttt{B0067} of
\cite{clarelab2026math} at the commits \texttt{\StrLeft{\rev}{8}} and \texttt{\StrLeft{\revB}{8}}
and of the Lake projects \texttt{papers/P0014/lean} and \texttt{papers/P0014/lean-code} of
\cite{li2026math}. A path such as \texttt{B0047/Statements/Main.lean} denotes the file
\texttt{batches/B0047/B0047/Statements/Main.lean} of \cite{clarelab2026math} at commit
\texttt{\rev}, the commit of the tag \texttt{B0047}, and the names in it are relative to the
namespace \texttt{B0047}. The paths \texttt{P0014/Theorems.lean}, \texttt{P0014/Corollaries.lean} and
\texttt{P0014/Additions.lean} denote the files \path{papers/P0014/lean/P0014/Theorems.lean},
\path{papers/P0014/lean/P0014/Corollaries.lean} and \path{papers/P0014/lean/P0014/Additions.lean} of
\cite{li2026math}, and the names in these files are relative to the namespace \texttt{P0014}. The
Lake project \texttt{papers/P0014/lean} requires Mathlib and batch \texttt{B0047}; its module \texttt{P0014/Theorems.lean} restates
\cref{thm:five,thm:four} from the results \texttt{R0104} and \texttt{R0105} of the batch, and its
modules \texttt{P0014/Corollaries.lean} and \texttt{P0014/Additions.lean} derive from the batch the
numbered statements whose rows name them.

Files under \texttt{B0067/} belong to batch \texttt{B0067} of \cite{clarelab2026math} at commit
\texttt{\StrLeft{\revB}{8}}: a path such as \texttt{B0067/Statements/Main.lean} denotes the file
\texttt{batches/B0067/B0067/Statements/Main.lean} of \cite{clarelab2026math} at commit
\texttt{\revB}, the commit of the tag \texttt{B0067}, and the names in it are relative to the
namespace \texttt{B0067}. The paths \texttt{P0014Code/Theorems.lean} and
\texttt{P0014Code/Additions.lean} denote the files
\path{papers/P0014/lean-code/P0014Code/Theorems.lean} and
\path{papers/P0014/lean-code/P0014Code/Additions.lean} of \cite{li2026math}, and the names in them
are relative to the namespace \texttt{P0014Code}. The Lake project \texttt{papers/P0014/lean-code}
requires Mathlib and batch \texttt{B0067}. Batch \texttt{B0067} supplies in
\texttt{batches/B0067/B0047} its own copies, under the module names of batch
\texttt{B0047}, of the eleven modules of batch \texttt{B0047} that it imports; six of them agree
word for word with those of batch \texttt{B0047}, four differ only by the removal of declarations,
and in \texttt{Quantum/Product.lean} declarations are removed and three counting lemmas are stated
in greater generality, two of them for arbitrary finite sets. A path such as
\texttt{batches/B0067/B0047/Five/Boundary.lean} denotes the file of that name of
\cite{clarelab2026math} at commit \texttt{\revB}, and the names in it are relative to the namespace
\texttt{B0047}. Since the two
batches supply modules of the same names with different contents, the two paper projects are
separate Lake projects, so that each proof imports the intended versions. Every definition of batch
\texttt{B0047} used in the statement of \cref{thm:five-state} is word for word that of
\texttt{B0047/Statements/Main.lean}, from which \texttt{batches/B0067/B0047/Statements/Main.lean}
differs only by the removal of declarations; the two counting lemmas stated for arbitrary finite
sets are \texttt{card\_filter\_curry} and \texttt{card\_filter\_sum}. The module \texttt{P0014Code/Theorems.lean} restates \cref{thm:five-state}
from the result \texttt{R0143} of the batch and proves
\cref{lem:counting-general,lem:code-unit,cor:five-state}, the first by restating these two lemmas,
and the module \texttt{P0014Code/Additions.lean} derives from the batch the numbered statements
whose rows name it.

\input{leanmap}

\end{document}